\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\M}{\mathcal M}
\newcommand{\Gnew}{0.4334035}
\newcommand{\Gfrac}{\frac{866807}{2000000}}
\title{Critical edges in labelled complete graphs}
\author{Andr\'as Pongr\'acz\\[2pt]
\small University of Debrecen, Institute of Mathematics\\
\small ORCID: \href{https://orcid.org/0000-0002-2771-8974}{0000-0002-2771-8974}}
\date{9 November 2026}
\begin{document}
\maketitle
\begin{abstract}
In a complete graph whose edges have labels $1,\ldots,\ell$, an edge
is critical for a matching if its label is smaller than that of a
matching edge sharing an endpoint. The parameter $\gamma(\ell)$
is the asymptotic worst-case, over labelings, of the smallest critical-edge
count obtainable by choosing the matching, normalized by the number
of pairs of covered vertices; $\gamma'(\ell)$ is its perfect-matching version. These
parameters arise in bounds for finding cliques in random graphs by
edge queries in a prescribed number of rounds.
We prove
\[
0.419772820486\ldots\le\gamma'(4)\le\gamma(4)\le0.4334035.
\]
For every $\ell\ge2$ we give an explicit construction proving
$\gamma'(\ell)\ge1/2-1/[4(\ell-1)]$. 
We also improve the state-of-the-art upper bounds for general $\ell$, obtaining
\[
\gamma(\ell)\le\frac12-\frac{4}{5\cdot2^\ell}
+O(2^{-3\ell/2})\qquad(\ell\to\infty),
\]
together with explicit finite bounds. The proofs of upper bounds compare
matchings obtained by local exchanges. The proofs of lower bounds use
labelings that are constant on pairs of vertex parts; the stronger
four-label construction has six parts and an algebraic value of
degree six. Exact-arithmetic verification programs and their data
are included for the computer-assisted parts of the proofs.
\end{abstract}
\tableofcontents
\section{Introduction}\label{sec:introduction}
A matching in an edge-labelled complete graph assigns a label to each
vertex it covers: the label of its matching edge. We ask how to choose
a matching so that few graph edges have a smaller label than at least one of
the matching edges incident to them, that is, smaller than at least one of its endpoints. 
This extremal problem was introduced by Cs\'oka and Pongr\'acz~\cite{CP} in their study of
algorithms that find cliques and dense subgraphs by querying edges
of a random graph. We improve both upper bounds for arbitrary
labelings and lower bounds obtained from explicit constructions.

\subsection{The extremal parameters}
Let $K_N$ be a complete graph on $N$ vertices. 
Let $\lambda:E(K_N)\to\{1,\ldots,\ell\}$ be an edge labeling and
let $\M$ be a matching of size $M$. For a covered vertex $v$, define
$b_\M(v)$ to be the label of the unique matching edge incident to
$v$, and put $b_\M(v)=0$ for an uncovered vertex. We call this
number the \emph{birth label} of $v$. An edge $uv$ is \emph{critical}
for $\M$ when
\[
 \lambda(uv)<\max\{b_\M(u),b_\M(v)\}.
\]
For example, if $u$ is matched by an edge of label $3$, then every
edge of label $1$ or $2$ incident to $u$ is critical. A matching edge
itself is never critical. An edge from a covered vertex to an
uncovered vertex can be critical; such an edge is called
\emph{outward critical}.

Write $C_\lambda(\M)$ for the total number of critical edges,
including outward critical edges. Following~\cite{CP}, define
\begin{equation}\label{eq:gamma-definition}
 \gamma(\ell)=\limsup_{M\to\infty}\sup_{N\ge2M}\max_{\lambda}
       \min_{|\M|=M}\frac{C_\lambda(\M)}{\binom{2M}{2}}.
\end{equation}
Thus the labeling is chosen first and the matching second. The
normalizing denominator counts pairs among the $2M$ covered
vertices, even though the numerator also counts outward critical
edges. The perfect-matching version is
\[
 \gamma'(\ell)=\limsup_{M\to\infty}\max_{\lambda:E(K_{2M})\to[\ell]}
       \min_{\M\text{ perfect}}\frac{C_\lambda(\M)}{\binom{2M}{2}},
 \qquad [\ell]=\{1,\ldots,\ell\}.
\]
In particular $\gamma'(\ell)\le\gamma(\ell)$. An upper bound for
$\gamma(\ell)$ must work for arbitrarily many uncovered vertices;
a lower construction on $2M$ vertices already bounds both parameters
from below.

Cs\'oka and Pongr\'acz~\cite{CP} proved
$\gamma'(2)=\gamma(2)=1/4$ and $\gamma'(3)=\gamma(3)=3/8$.
For four labels their estimates were
\[
 \frac5{12}\le\gamma'(4)\le\gamma(4)\le\frac7{16}.
\]
For every $\ell\ge4$ they established
\begin{equation}\label{eq:CP-general-bound}
 \gamma(\ell)\le\frac12-\frac1{3\cdot2^{\ell-1}-4\ell+8}.
\end{equation}
They also showed that the corresponding parameter with arbitrarily
many labels equals $1/2$.

\subsection{Results}
\begin{theorem}\label{thm:main-bounds}
Let $\alpha_L$ be the algebraic number specified in
Section~\ref{sec:lower-exact}. Then
\[
 0.41977282048624007772\ldots=\alpha_L
 \le\gamma'(4)\le\gamma(4)\le\Gfrac=\Gnew.
\]
The lower bound is realized by a labeling on six vertex parts whose
proportions belong to a number field of degree six.
\end{theorem}

The lower bound extends the search for explicit extremal labelings,
whereas the upper bound asserts that every four-label instance has
an appropriate matching. The two estimates leave a gap; no equality
between $\gamma'(4)$ and $\gamma(4)$ is assumed.

\begin{theorem}\label{thm:main-general}
For every integer $\ell\ge2$,
\[
 \gamma'(\ell)\ge\frac12-\frac1{4(\ell-1)}.
\]
For $\ell\ge5$, put $k=2^{\ell-2}$ and $S=3k-2\ell+4$. Then
\[
 \gamma(\ell)\le\frac12-\frac1{2S}-\frac1{648k}.
\]
In addition,
\[
 \gamma(\ell)\le\frac12-\frac1{5k}
 +\frac{2\sqrt2}{25k^{3/2}}
 +O\!\left(\frac{\log k}{k^2}\right)
 \qquad(\ell\to\infty).
\]
\end{theorem}

The general lower construction has $\ell$ vertex parts. Its exact
finite matching minimum and the optimality of its part proportions
are proved in Section~\ref{sec:general-lower}. The optimality is
within the specified labeling family, with one part of mass at least
$1/2$. For $\ell=4$ it recovers $5/12$; the six-part construction
of Theorem~\ref{thm:main-bounds} gives the stronger value above.

The finite general upper bound improves
\eqref{eq:CP-general-bound} by $1/(162\cdot2^\ell)$. The asymptotic
upper bound increases the leading gap below $1/2$ from $1/(6k)$
to $1/(5k)$, a factor of $6/5$. The error term in that statement is
necessary. For finite $\ell$, Theorem~\ref{thm:general-full-budget}
gives a rational two-variable quadratic formula; it is this finite
formula, and the bound in Section~\ref{sec:general-shortened}, that
produce the following certified estimates.

\begin{center}
\begin{tabular}{ccc}
\toprule
$\ell$ & Lower bound & Upper bound\\\midrule
4 & $0.419772820486$ & $0.4334035$\\
5 & $7/16$ & $0.471876610486$\\
6 & $9/20$ & $0.487382111461$\\
7 & $11/24$ & $0.494116218018$\\
8 & $13/28$ & $0.497175259512$\\
9 & $15/32$ & $0.498622167790$\\
10 & $17/36$ & $0.499299501525$\\
11 & $19/40$ & $0.499630626700$\\
12 & $21/44$ & $0.499810572146$\\
\bottomrule
\end{tabular}
\end{center}
The lower bounds apply to $\gamma'$ and hence to $\gamma$. The
upper bounds apply to $\gamma$ and hence to $\gamma'$. Displayed
decimal lower bounds are rounded downward, and upper bounds upward.
The general-label upper entries are verified rational choices of
the parameters in the finite formulas; they are not claims of
optimality over all possible matching arguments.

\subsection{Proof strategy and organization}
The general lower construction in Section~\ref{sec:general-lower}
provides an elementary example of the problem. Its proof counts
critical edges for an arbitrary perfect matching, without a
computer calculation.

For the upper bounds, we start with a matching chosen by the order of~\cite{CP}. 
This order prevents several small exchanges that would reduce its weight. 
Those restrictions bound the number of critical edges inside and between the sets of vertices
covered by matching edges of each label. 
The original estimate is sharp only if several of these counts are simultaneously large.
We show that such a configuration permits other matchings with smaller critical-edge counts.

The four-label argument begins in Section~\ref{sec:foundations}.
We describe the exchanges explicitly and keep track of the edges
that prevent each exchange. This leads to a finite family of
quadratic inequalities. Section~\ref{sec:certificates} combines
these inequalities to prove the numerical bound. Each combination
has rational coefficients, and its validity is checked by an exact
matrix factorization. The combinatorial derivations are given in
the text; the supplied programs check the resulting identities,
signs, and coverage of the parameter ranges.

For general $\ell$, alternating paths provide a systematic family
of exchanges. Sections~\ref{sec:general-path-packing}--\ref{sec:general-path-full-budget}
derive the corresponding finite and asymptotic upper bounds.
The estimates account for outward critical edges, so the number of
uncovered vertices does not enter the error terms.

Section~\ref{sec:lower-exact} proves the six-part lower bound.
For a labeling constant on pairs of vertex parts, a matching is
described by the amount it matches between each pair of parts. These
amounts satisfy linear constraints, and the noncritical-edge count
is a quadratic function of them. We bound this function over the
entire feasible set using exact algebraic arithmetic. The algebraic
number and the part proportions are specified explicitly. Appendix~\ref{sec:lower-local-stability} examine
small perturbations of this construction. Section~\ref{sec:reproducibility}
gives the verification commands and identifies the data needed for
each computational claim.

Two normalizations occur in the proofs. Upper-bound counts are
divided by $M^2$, so their conversion to $\gamma$ includes a factor
of $1/2$, since $\binom{2M}{2}=2M^2-M$. Lower constructions use
vertex masses summing to one and the density of ordered critical
pairs; this is already on the $\gamma'$ scale. The convention is
stated again at the start of each argument.

\subsection{Application to clique queries}
Consider an Erd\H{o}s--R\'enyi graph $G(n,1/2)$ whose edges are
initially unknown. An algorithm may query at most $n^\delta$ pairs
in $\ell$ rounds, choosing all queries of a round before receiving
the answers to that round. Let $\alpha_*(\delta,\ell)$ be the
supremum of the constants $\alpha$ for which such an algorithm
finds a clique of size $(\alpha+o(1))\log_2 n$ with probability
tending to one. Computational time is unrestricted.

Feige, Gamarnik, Neeman, R\'acz, and Tetali~\cite{FGNRT} obtained
upper bounds in this query model, and Feige and Ferster~\cite{FF}
sharpened the analysis for two and three rounds. The clique-query
theorem of Cs\'oka and Pongr\'acz~\cite{CP} gives, for
$1\le\delta\le2$ and $\ell\ge3$,
\[
 \alpha_*(\delta,\ell)
 \le1+\sqrt{1-\frac{(2-\delta)^2}{4\gamma(\ell)}}.
\]
Consequently any upper bound $G_\ell$ for $\gamma(\ell)$ proved
here can replace $\gamma(\ell)$ on the right. In particular one
may use $G_4=\Gnew$. Our lower constructions bound the
combinatorial parameters; they do not assert the existence of
clique-query algorithms attaining the corresponding expression.

\section{A lower bound for every number of labels}
\label{sec:general-lower}

The following construction extends the four-part labeling of
Cs\'oka and Pongr\'acz~\cite{CP}, which gives the lower bound $5/12$
for four labels. Its advantage is that the minimum over all perfect
matchings can be calculated exactly for every number of labels.

\begin{theorem}\label{thm:general-lower}
For every integer $\ell\ge2$,
\[
 \gamma(\ell)\ge\gamma'(\ell)\ge
 \frac12-\frac1{4(\ell-1)}.
\]
In particular these lower bounds tend to $1/2$ as $\ell\to\infty$.
\end{theorem}

Put $m=\ell-1$. The construction has parts
$A_1,\ldots,A_m,R$ with vertex proportions
\begin{equation}\label{eq:general-lower-masses}
 a_1=\frac1{4m},\qquad
 a_i=\frac1{2m}\quad(2\le i\le m),\qquad
 r=\frac{2m+1}{4m}.
\end{equation}
The part $R$ provides a reservoir of possible matching partners for
the other parts, which we call satellites. Labels are constant on
each pair of parts and are given by
\begin{equation}\label{eq:general-lower-labels}
 \lambda(A_i,A_j)=\max\{1,\min(i,j)-1\},\qquad
 \lambda(A_i,R)=i,\qquad \lambda(R,R)=m+1.
\end{equation}
The first rule includes $i=j$ and hence specifies all internal
labels. When $\ell=4$, the proportions are $(1,2,2,7)/12$, and the
label matrix is exactly the one in~\cite{CP}.

\begin{proof}[Proof of Theorem~\ref{thm:general-lower}]
We prove an exact finite statement. For any positive integer $q$, take
$N=4mq$ vertices and parts of sizes
\[
 |A_1|=q,\qquad |A_i|=2q\ (2\le i\le m),\qquad
 |R|=(2m+1)q.
\]
Write $A=\bigcup_{i=1}^m A_i$, $s=|A|=(2m-1)q$, and
$r_N=|R|$. We claim that the minimum number of critical edges over
all perfect matchings is
\begin{equation}\label{eq:general-lower-finite}
 (4m^2-2m)q^2-(m-1)q.
\end{equation}

Fix a perfect matching. Let $x_i$ count its edges between $A_i$ and
$R$, and put
\[
 X=\sum_{i=2}^m x_i,\qquad
 p_i=\sum_{j<i}|A_j|.
\]
Thus $p_1=0$ and $p_i=(2i-3)q$ for $i\ge2$.
Every vertex in $A_i$ has birth at most $i$, because every edge
incident to $A_i$ has label at most $i$. An edge between $A_i$ and
$R$, whose label is $i$, is therefore critical if and only if its
endpoint in $R$ has birth greater than $i$. Exactly
$r_N-\sum_{j\le i}x_j$ vertices of $R$ have this property.
Consequently the number of critical edges between $A$ and $R$ is
\begin{equation}\label{eq:general-lower-cross-count}
 \sum_i |A_i|\left(r_N-\sum_{j\le i}x_j\right)
 =sr_N-\sum_i x_i(s-p_i).
\end{equation}

Let $U$ consist of those vertices in $A_i$, $i\ge2$, that are
matched to $R$. Every edge within $A$ incident to $U$ is critical:
the vertex in $A_i\cap U$ has birth $i$, whereas its edge to any
satellite has label smaller than $i$. Since $|U|=X$, these edges
number
\[
 \binom{s}{2}-\binom{s-X}{2}
 =sX-\frac{X^2+X}{2}.
\]
Adding this to \eqref{eq:general-lower-cross-count} yields
\begin{equation}\label{eq:general-lower-count-bound}
 C_\lambda(\M)\ge
 s(r_N-x_1)+\sum_{i=2}^m p_ix_i-\frac{X^2+X}{2}.
\end{equation}
All $0\le x_i\le2q$ for $i\ge2$. The identity
\[
 2\sum_{i=2}^m p_ix_i-X^2
 =\sum_{i=2}^m x_i(2q-x_i)
  +2\sum_{2\le i<j\le m}x_j(2q-x_i)
 \ge0
\]
therefore applies. Moreover $x_1\le q$ and $X\le2(m-1)q$.
Equation~\eqref{eq:general-lower-count-bound} now gives
\[
 C_\lambda(\M)\ge s(r_N-q)-(m-1)q
 =(4m^2-2m)q^2-(m-1)q.
\]
Empty sums are interpreted as zero, so the argument includes $m=1$.

Equality is attained by matching every vertex of $A$ to a distinct
vertex of $R$, and matching the remaining $2q$ vertices of $R$
internally. Indeed $x_1=q$, $x_i=2q$ for $i\ge2$, and the only
critical edges within $A$ are precisely those incident to $U$.
No edge inside $R$ is critical. This proves
\eqref{eq:general-lower-finite}. Dividing by $\binom{4mq}{2}$ and
letting $q\to\infty$ gives
\[
 \lim_{q\to\infty}
 \frac{(4m^2-2m)q^2-(m-1)q}{\binom{4mq}{2}}
 =\frac{2m-1}{4m},
\]
which proves the theorem by the definition of $\gamma'(\ell)$.
\end{proof}

The theorem gives $1/4,3/8,5/12,7/16,9/20$ for
$\ell=2,3,4,5,6$, respectively. For four labels the six-part
construction of Theorem~\ref{thm:lower-exact} gives a stronger
bound. The present family supplies a simple bound for every $\ell$.

\begin{proposition}\label{prop:general-lower-weights}
Keep the labels in \eqref{eq:general-lower-labels}, and allow
arbitrary nonnegative satellite proportions $a_1,\ldots,a_m$ and
reservoir proportion $r=1-\sum_i a_i\ge1/2$. Among these choices,
the largest possible minimum asymptotic critical density is
$(2m-1)/(4m)$. It is attained only at the proportions
\eqref{eq:general-lower-masses}.
\end{proposition}

\begin{proof}
Put $S=\sum_i a_i\le1/2$. There is a matching sending every
satellite vertex into the reservoir, with the remaining reservoir
vertices matched internally. Counting ordered pairs, its critical
density is
\[
 G(a)=2S-2S^2-\left(2a_1^2+\sum_{i=2}^m a_i^2\right).
\]
For clarity, its satellite contribution is $S^2-a_1^2$ and its
satellite--reservoir contribution is
$2\sum_i a_i(r-\sum_{j\le i}a_j)$; their sum is the displayed
expression. The minimum critical density over all matchings cannot
exceed $G(a)$.

Weighted Cauchy--Schwarz gives
\[
 2a_1^2+\sum_{i=2}^m a_i^2\ge\frac{2S^2}{2m-1}.
\]
It follows that
\[
 G(a)\le2S-\frac{4m}{2m-1}S^2
 =\frac{2m-1}{4m}
  -\frac{4m}{2m-1}\left(S-\frac{2m-1}{4m}\right)^2.
\]
Equality requires $S=(2m-1)/(4m)$ and
$a_2=\cdots=a_m=2a_1$, giving exactly
\eqref{eq:general-lower-masses}. For $m=1$ the same conclusion
follows directly from $S=a_1$. The finite construction already
proved attains this value. Approximation by rational proportions
justifies the count for arbitrary real masses.
\end{proof}

This optimality statement concerns the specified labels and the
condition $r\ge1/2$. It makes no assertion about other labelings or
about the same labeling with a reservoir of mass less than $1/2$.

\section{The initial matching and its structural properties}\label{sec:foundations}
In the four-label problem, fix a labeling of $K_N$ and an integer
$M\le N/2$. Among all $M$-edge matchings choose $\M_0$ minimizing
lexicographically
\[
 (n_2+2n_3+4n_4,\ n_3+2n_4,\ n_4),
\]
where $n_i$ is the number of its edges of label $i$. This is the
matching order of Cs\'oka and Pongr\'acz~\cite{CP}. Formal weights
\[
 w_1=0,\quad w_2=1,\quad w_3=2+\varepsilon,
 \quad w_4=4+2\varepsilon+\varepsilon^2
\]
give an equivalent notation for this order. We
compare polynomials at their first differing coefficient. Alternatively
one may choose a sufficiently small positive $\varepsilon$ for the
given finite instance. The formal order avoids any need for a uniform
choice of $\varepsilon$ as $M$ grows.

The coefficients of $1,\varepsilon,\varepsilon^2$ are called the
primary, secondary, and tertiary weights, respectively. A replacement
that decreases the first coefficient where they differ contradicts
the choice of $\M_0$.

Let $X_i$ be the endpoints of the initial label-$i$ matching edges.
An \emph{outward} edge joins a covered vertex to an uncovered vertex.
An outward critical edge could replace its incident matching edge and
strictly decrease the weight, so none exists. Between two differently
labeled matching edges, the four cross edges form two complementary
pairs. Both edges of a complementary pair cannot be critical: if
the larger original label is $j$, their labels would both be below
$j$, and $2w_{j-1}<w_j$ shows that the replacement has smaller
formal weight.
Thus each such rectangle has at most two critical edges. Its deficit
from two is nonnegative, even before summing over rectangles. There
are no internal critical edges in $X_1$. There are none in $X_4$
either, since an edge of label at most three and its complementary
edge would replace two label-4 matching edges at smaller primary weight.

\subsection{\texorpdfstring{Decomposing the label-1 graph inside $X_2$}{Decomposing the label-1 graph inside X2}}
Color the original $X_2$ matching red and its label-1 edges blue.
An alternating path or cycle has edges alternating between red and
blue; the paths used here begin and end with a red edge.
There is no alternating cycle. There is also no alternating path with
four blue edges: completing such a path by the edge between its ends
would replace five red edges of primary cost five by four blue edges
and an edge of primary cost at most four.

The following special case of the peeling argument in~\cite{CP}
gives the decomposition we need. We include the proof.

\begin{lemma}\label{lem:two-stage-peeling}
Let a graph consist of a red perfect matching and a disjoint set of
blue edges. Suppose there is no alternating cycle and no alternating
path with four blue edges. Remove every red pair having an endpoint
of blue degree at most three. The remaining graph has no alternating
path with two blue edges, and each of its red pairs has an endpoint
of residual blue degree at most one.
\end{lemma}
\begin{proof}
For a longest red-ended alternating path with $p$ blue edges, each
endpoint has blue degree at most $p$. Indeed, a blue neighbor outside
the path and its red mate would extend the path. Among the $p$ other
red pairs on the path, at most one endpoint of each pair can be a
blue neighbor: the other choice closes an alternating cycle.

Let $G'$ be the remaining graph. If it is empty there is nothing to
prove. Otherwise let $P$ be a longest red-ended
alternating path in $G'$, with endpoints $u,v$ and $p$ blue edges.
We have $p\le3$, while every vertex of $G'$ has blue degree at least
four in the original graph. If $p=3$, $u$ has a blue neighbor in a
deleted pair. Adding that blue edge and its neighbor's red edge
extends $P$ to a path with four blue edges, a contradiction.
If $p=2$, both $u$ and $v$ have at least two blue neighbors among
the deleted vertices. Choose distinct such neighbors $u',v'$.
They cannot be red mates: the two blue edges, the path $P$, and
the red edge $u'v'$ would form an alternating cycle. Thus their red
pairs are distinct and outside $P$. Extending at both ends by the two blue edges and
these red pairs again gives four blue edges. Hence $p\le1$.

Finally, if both ends of a residual red edge had blue degree at
least two, choose distinct blue neighbors of its endpoints. The
two neighbors cannot be red mates, by the alternating-cycle
condition, so adding their red mates gives a red-ended alternating
path with two blue edges. This contradiction proves the last claim.
\end{proof}

Apply the lemma by removing
every red pair having an endpoint of blue degree at most three in the
original blue graph. Call the low-degree endpoints $B$ and their mates
$A$. The remaining graph has no alternating path with two blue edges.
In each remaining red
pair select an endpoint of residual blue degree at most one, call it
$D$, and call its mate $C$. Deleting at most $O(M)$ blue incidences
therefore leaves blue edges only in
\[
 AA,\quad AC,\quad AD,\quad CC.
\]
The $AB$ and $CD$ pairs have masses $d$ and $q$ after division by $M$.
Here $d+q=x=|X_2|/(2M)$. The number of possible blue template pairs is
\[
 \frac{d^2}{2}+2dq+\frac{q^2}{2}
 =\frac{3x^2}{4}-\frac{(d-q)^2}{4}
\]
in units of $M^2$, up to $O(1/M)$. Write
$E_{AA},E_{AC},E_{AD},E_{CC}$ for their missing-blue densities.
We call these four permitted regions the \emph{template}. A missing
blue pair in a region is a vertex pair whose edge has label at least
two. At most a constant times $M$ blue edges have been discarded,
independently of the number of uncovered vertices.

Inside $X_3$, the graph of labels at most two has no alternating
cycle or alternating path with two low-label edges. In the path case,
three old label-3 edges have primary cost six; the two low-label edges
and a closing label-4 edge have primary cost at most six, and in the
tie case secondary cost at most two instead of three. The last
paragraph of the preceding proof shows that each original label-3
pair has an endpoint of degree at most one in the low-label graph.
Discard all edges incident to one such endpoint from each pair; this
removes at most $zM$ edges, where $z=|X_3|/(2M)$. All remaining
low-label edges lie on the other $zM$ endpoints, giving the bound
$z^2M^2/2+O(M)$.

\subsection{Matching facts used below}
We use three classical results with their finite forms. K\H{o}nig's
theorem~\cite{Konig} identifies the maximum matching size with the
minimum vertex-cover size in a bipartite graph. In a bipartite graph
with sides of sizes $m\le D$ and $a$ missing edges, it implies a
matching of size at least $m-a/D$: a cover of size $t$ covers at most
$tD$ edges.

If an $n$-vertex graph has matching number $k$, the
Erd\H{o}s--Gallai bound~\cite{EG} is
\[
 e(G)\le\max\left\{\binom{2k+1}{2},\ kn-\binom{k+1}{2}\right\}.
\]
In particular $e(G)\le kn+O(n)$. Finally the Tutte--Berge formula
\cite{Tutte,Berge,Schrijver} gives
\[
 2\nu(G)=\min_{S\subseteq V(G)}
       \bigl(|V(G)|+|S|-o(G-S)\bigr),
\]
where $o(G-S)$ counts odd components. We explicitly derive the
additional stability estimate needed here, rather than assume a
stability theorem from the literature.

We will also use the following dense-graph consequence of the
Erd\H{o}s--Gallai inequality. Suppose a graph has $tM$ vertices and
at most $cM^2+O(M)$ missing edges, where $c\le9t^2/50$. If a maximum
matching covers $RM$ vertices, then
\begin{equation}\label{eq:dense-matching-corollary}
 R^2\ge t^2-2c-o(1),\qquad R\ge4t/5-o(1).
\end{equation}
Indeed the two asymptotic branches of the edge bound are $R^2/2$
and $Rt/2-R^2/8$. For $R\le4t/5$, both are at most $8t^2/25$,
whereas the edge density is at least $t^2/2-c\ge8t^2/25$.
For $R\ge4t/5$ the first branch is the larger one, which gives
\eqref{eq:dense-matching-corollary}. Equality at the branch boundary
and the $O(M)$ terms are accommodated by the stated $o(1)$ errors.

We repeatedly augment a matching while preserving all vertices it
already covers. This is possible because an augmenting path changes
only the matching status of its two previously uncovered endpoints;
the internal vertices stay covered~\cite{Berge}. A related elementary
count will be useful. If $U$ is the unmatched set of a maximum matching,
then the endpoints of any matched edge have at most $|U|+1$ neighbors
in $U$ in total. Otherwise there are two distinct unmatched neighbors,
one at each end, giving an augmenting path of three edges. The possible
extra one contributes only $O(M)$ in the applications below.

\section{A matching replacement on alternating paths}\label{sec:neutral-core}
We construct several $M$-edge matchings and bound the smallest of their
critical-edge counts. Throughout the four-label upper-bound proof,
vertex-set sizes are divided by $M$ and edge counts by $M^2$. In
particular, write $C_0=C_\lambda(\M_0)/M^2$, and use analogous
subscripts for the other matchings. A bound $C\le2G+o(1)$ therefore
implies $\gamma(4)\le G$. An expression such as $UV=3$ means
$\lambda(UV)=3$, and $UV\le3$ means $\lambda(UV)\le3$.
All $o(1)$ terms tend to zero uniformly in $N\ge2M$; only $O(M)$
covered vertices enter the auxiliary graphs.

Write $y,x,z,w$ for the normalized numbers of edges of labels
$1,2,3,4$ in $\M_0$, respectively; their sum is one. Thus $|X_1|/M=2y$,
and similarly for the other three classes. We call vertices of $X_4$
\emph{top vertices}. The decomposition in
Section~\ref{sec:foundations} gives label-2 pairs $AB$ and $CD$, of
masses $d,q$, where $d+q=x$. Set
\[
 b=|d-q|/2,\quad m=\min(d,q)=x/2-b,\quad
 B=1-y^2-x^2/4-z^2/2-w^2,\qquad B_0=B-b^2.
\]
We write $h=|d-q|=2b$ when specifying the imbalance between the
two families of label-2 pairs.
Let $E_{AA},E_{AC},E_{AD},E_{CC}$ count missing blue pairs in the
four permitted blue regions, and let $E$ be their sum. Let $C_{ij}$
be the normalized original critical count between $X_i$ and $X_j$
when $i\ne j$, and within $X_i$ when $i=j$. For $i<j$,
define the cross-class deficit $e_{ij}$ as the difference between
the two-critical-edges-per-matching-pair bound and the actual critical
count between $X_i$ and $X_j$. For example, if this count is
$C_{12}M^2$, then $e_{12}=2xy-C_{12}\ge0$.
We also use the abbreviations
\[
 a=E_{AD},\qquad c=E_{CC},\qquad j=E_{AC}.
\]
The original count satisfies
\begin{equation}\label{eq:original}
 C_0\le B-b^2-E-\sum_{i<j}e_{ij}+o(1).
\end{equation}
Here the $X_2$ count is at most $3x^2/4-b^2-E+o(1)$,
the $X_3$ count is at most $z^2/2+o(1)$, and the other internal
counts vanish. Summing these and the cross-class bounds proves
\eqref{eq:original}.

\subsection{The retained alternating paths}
Choose a blue matching from some $A$ vertices to some $D$ vertices,
and a blue perfect matching on the original $C$ mates of those $D$
vertices. These two matchings, together with the original red edges,
form vertex-disjoint alternating paths of the form
\[
 B_1A_1D_1C_1C_2D_2A_2B_2.
\]
The edges $B_1A_1,D_1C_1,C_2D_2,A_2B_2$ are original label-2
edges, and $A_1D_1,C_1C_2,D_2A_2$ are blue. Replace the four
original edges by those three blue edges and $B_1B_2$.
Minimality forces $B_1B_2$ to have label 4, so the primary weight
remains four. We call a union of these paths a \emph{neutral core}.
The four sets of vertices retained in it each have the same mass $r$,
where $0\le r\le\min(d,q)$.

Fix a neutral core with maximum possible $r$ among all such joint
choices of blue $AD$ and $CC$ matchings. Its replacement matching
uses $AD$ and $CC$ edges at label 1 and $BB$ edges at label 4,
and agrees with $\M_0$ elsewhere. Subsequent references to retained
or omitted vertices are relative to this choice, unless a different
core is explicitly constructed. Its normalized critical count is $C_r$.

Let $H_3M^2$ count the label-3 edges from retained $B$ to $X_3$,
and put $h_3=rz-H_3$. We call an original label-3 pair \emph{good}
if it can be oriented $PQ$ with $P$ having at least four label-3
neighbors in retained $B$; the remaining pairs are \emph{exceptional}.
The switching argument below shows that $h_3\ge-o(1)$ and that
the exceptional pair mass is at most $h_3/r+o(1)$ when $r$ is
bounded away from zero. This condition, and other parameter
conditions used below, are established in
Sections~\ref{sec:base-certificate} and~\ref{sec:certificates} before
the corresponding inequalities are used in the final optimization.
For brevity write $f_R=r(x+z-3y)-3r^2$.

For $z,w>0$, the core comparison derived in
Section~\ref{sec:core-derivation} gives
\begin{align}
 C_r\le{}&B-b^2+r(x+z-3y)-3r^2
 -(1-y/z)h_3-e_{13}-e_{34}\notag\\
 &+(r/(2w)-1)e_{14}+(y/z-1)e_{23}
 +(y/w-1)e_{24}+o(1).\label{eq:rawcore}
\end{align}
\subsection{Derivation of the core comparison}\label{sec:core-derivation}
We derive \eqref{eq:rawcore} by counting the changes on disjoint edge
classes. The retained
sets $A,B,C,D$ each have mass $r$. The new matching uses blue $AD$
and $CC$ edges and label-4 $BB$ edges, whereas the original matching
used $AB(2)$ and $CD(2)$. Every alternating four-red, three-blue path
has a label-4 edge between its two $B$ ends: an edge of label at most
three would replace primary cost four by cost at most two. Thus the
rematching is primary-minimal. Its entire new label-4 class is a
label-4 clique, and its $B$ vertices may be paired arbitrarily.

For each original label-3 edge $PQ$, its two endpoints cannot have
distinct label-3 neighbors $B,B'$ in the retained set: re-pairing the
$B$ vertices would permit $BB'(4),PQ(3)\to BP(3),B'Q(3)$, which
decreases the primary weight. Thus its total label-3 degree into
retained $B$ is at most $rM+O(1)$. If the pair is exceptional, that
degree is at most six. Summing proves $H_3\le rz+o(1)$ and
the exceptional-mass bound $h_3/r+o(1)$ used in
Section~\ref{sec:neutral-core}.

For each retained $D$, write $A$ for its new mate and $B$ for the old
mate of $A$. For every other retained $B'$, the switch
\[
 BB'(4),AD(1)\longrightarrow B'D(\le3),AB(2)
\]
would reduce primary weight. Hence there are at most $rM$ exceptional
$BD$ contacts. The analogous switch including an original top edge
shows $DT=4$ for every old top vertex $T$.

Let $PQ(3)$ be good, with $P$ having at least four retained $B$
neighbors of label three. Switching $PQ$ with a suitably re-paired
$BB'$ shows $QB=4$. Choosing a neighbor $B'$ distinct from the old
mate $B$ of the $A$ paired with a given $D$, the switch
\[
 BB'(4),AD(1),PQ(3)
 \longrightarrow PB'(3),QD(\le3),AB(2)
\]
shows $QD=4$. If $CC'$ is a core edge and $D$ is the old mate of
$C'$, adding $CC'$ to this switch and replacing it by
$QC(\le2),C'D(2)$ proves $QC\ge3$. These arguments use only strict
primary improvements. The secondary order will be used separately
for the internal label-3 deficit.

Put $h_1=2ry-H_1$, where $H_1$ counts contacts of labels at most
three between retained $B$ and old $X_1$. The changes from the old
matching to the core satisfy the following count table:
\[
\begin{array}{c|c}
 \text{Pairs affected}&\text{Upper bound for the change}/M^2\\\hline
 \text{inside the four retained sets}&-r^2+E+o(1)\\
 \text{retained versus omitted }X_2&r(x-2r)+o(1)\\
 \text{retained versus }X_1&-2ry-h_1+e_{12}+o(1)\\
 \text{retained versus }X_3&rz-h_3\\
 \text{retained versus }X_4&0
\end{array}
\]
For the first row, at least $3r^2-E-o(1)$ old blue contacts were
critical; afterwards only $BA,BC$ and $O(M)$ exceptional $BD$
contacts can be critical, giving at most $2r^2+o(1)$. For the second
row, only $B$ promotions can increase the count. Pairwise minimality
between a new $BB(4)$ edge and an omitted label-2 matching edge bounds
its critical cross contacts by two.

For the third row, the old selected $AB,CD$ pairs have at least
$4ry-e_{12}$ blue contacts with $X_1$, since the cross-rectangle
deficits are individually nonnegative. The change is their removal
plus the $H_1$ contacts made critical by $B$. Against $X_3$, only
the newly critical label-3 contacts from $B$ contribute; all other
birth changes are below the old birth three. Against $X_4$ no maximum
endpoint birth changes. Both matchings have no outward critical edges.
Adding these changes to \eqref{eq:original} gives
\[
 C_r\le B-b^2+r(x+z-2y)-3r^2-h_1-h_3
 -\sum_{(i,j)\ne(1,2)}e_{ij}+o(1).
\]

It remains to relate $h_1$ and $h_3$. For a good $PQ$ let $g_P$ be
its retained-$B$ label-3 degree, and let $b_Q,d_P$ count, respectively,
the retained $A,D$ contacts that fail to have label at most two.
The original half bounds and the exclusions $QB=QD=4,QC\ge3$ imply
$b_Q+d_P\le e_P+r-g_P$, where $e_P$ is its share of $e_{23}$.
For $V\in X_1$ and $T\in X_4$, let $a_V,c_T$ count the failures of
$VB\le3$ and $TC\le3$ in the aligned core slots. Then
$\sum_Va_V=h_1$ and $\sum_Tc_T\le e_{24}$.

For original matching edges $UV(1),TT'(4),AB(2),CD(2),PQ(3)$,
the replacement
\[
 UT(\le3),\ T'C(\le3),\ DP(\le2),\ QA(\le2),\ BV(\le3)
\]
has weight at most $8+3\varepsilon$, whereas the old weight is
$8+3\varepsilon+\varepsilon^2$. Thus whenever $UT$ is critical,
the four failures cover the aligned core indices, yielding
$a_V+c_{T'}\ge g_P-e_P$.
Sum first over good pairs. A nongood pair has only $O(1)$ retained
$B$ contacts of label three, so the omitted contribution is $o(1)$
after normalization. Sum next over the $2yw-e_{14}$ critical
$X_1$--$X_4$ edges. The endpoint degree bounds $2w$ and $2y$ give
\[
 (2yw-e_{14})(rz-h_3-e_{23})
 \le2z(wh_1+ye_{24})+o(1).
\]
On the localized domain $z,w>0$, expanding and discarding favorable
products proves
\[
 h_1\ge ry-\frac yz h_3-\frac r{2w}e_{14}
              -\frac yz e_{23}-\frac yw e_{24}-o(1).
\]
Substituting in the count table proves \eqref{eq:rawcore}. The same proof
retains $-I_3$ if the old internal-$X_3$ count is written as
$z^2/2-I_3$.

In particular, on $2y\le z$, $y\le w$, $r\le2w$,
\begin{equation}\label{eq:core}
 C_r\le B-b^2+r(x+z-3y)-3r^2-h_3/2-e_{13}-e_{34}+o(1).
\end{equation}
If $y\le3z/8$, the coefficient $1/2$ of $h_3$ in
\eqref{eq:core} can be replaced by $5/8$, directly from
$1-y/z\ge5/8$ in \eqref{eq:rawcore}.

\section{Bounds on the size of the neutral core}\label{sec:core-size}
Let $a=E_{AD}$ and $c=E_{CC}$ be the missing blue-edge densities in
the indicated rectangles, let $m=\min(d,q)$, and let $D=\max(d,q)$.
All densities are normalized by $M^2$, while vertex-set sizes are
normalized by $M$. The inequalities below have uniform $o(1)$ errors
in the finite problem. We suppress these errors in the displayed
asymptotic formulas.
The formulas involving $1/m$ or $1/D$ concern $m>0$; this is
guaranteed on the parameter domain retained in
Section~\ref{sec:base-certificate}.

First find a maximum blue $AD$ matching, of size $tM$ with
$t\ge m-a/D$, by the bipartite matching bound in
Section~\ref{sec:foundations}. Then find a maximum blue $CC$ matching
on the corresponding $C$ endpoints. Its endpoints and their assigned
$AD$ edges form a neutral core. In the dense regime $E\le9m^2/50$,
\eqref{eq:dense-matching-corollary} gives
\[
 r^2\ge t^2-2c\ge(m-a/D)^2-2c.
\]
Indeed $c\le9m^2/50-a\le(9/50)(m-a/D)^2$, so the density
hypothesis of that corollary holds. Consequently
\begin{equation}\label{eq:split-packing}
 \frac mD a+c\ge\frac{m^2-r^2}{2}+\frac{a^2}{2D^2}.
\end{equation}
Missing $AA$ and $AC$ edges have no role in this packing obstruction.
Keeping $a$ and $c$ separate will allow the later count bounds to
use the constraints on each edge class.

In the larger-$CD$ branch, write $d=m$ and $q=d+h$. If
$h\ge3d/10$ and $E\le9d^2/50$, first find a maximum blue matching
in the \emph{entire} $C$ graph. Its covered vertex mass is at least
\[
 \sqrt{q^2-2c}\ge\sqrt{(13d/10)^2-9d^2/25}
 =\sqrt{133/100}\,d>d.
\]
Here \eqref{eq:dense-matching-corollary} is applicable since
$c\le9d^2/50\le9q^2/50$.
Select $dM+O(1)$ endpoints that are paired by this blue matching.
Between their old $D$ mates and $A$, a maximum blue matching misses
at most $(a/d)M+O(1)$ vertices, by the bipartite vertex-cover bound.
Delete every selected $CC$ matching edge that meets one of these
unmatched $D$ mates. At most twice as many endpoints are deleted.
The surviving $AD$ and $CC$ edges give disjoint alternating paths,
and hence an actual neutral core satisfying
\begin{equation}\label{eq:reverse-packing}
 r\ge d-\frac{2a}{d},\qquad
 a\ge\frac{d(d-r)}2.
\end{equation}
Choose a core of maximum size among all joint blue $AD$ and $CC$
packings in the peeled template. Such a core is at least as large as
each of the preceding constructions. Increasing its size preserves
the lower bounds in both
\eqref{eq:split-packing} and \eqref{eq:reverse-packing}. All switching
and counting statements used subsequently apply to this actual core.

In particular, if $r<d$ in this branch, \eqref{eq:reverse-packing}
forces a positive number of missing $AD$ edges, regardless of the
number of missing $CC$ edges.

\subsection{Averaging the reverse construction}
We can also average the choice of the $dM$ endpoints in this
construction. Suppose a blue $CC$ matching covers $LM$ endpoints,
where $L\ge\sqrt{q^2-2c}-o(1)$. Choose $dM/2$ of its matching edges
uniformly. The expected number of missing $AD$ edges on the chosen
$D$ mates is at most $(d/L)aM^2$. Some choice attains this bound.
Its balanced $AD$ matching therefore misses at most $(a/L)M+O(1)$
vertices. Deleting whole $CC$ edges again costs at most twice this
number. Choosing the largest actual core among all constructions gives
\begin{equation}\label{eq:averaged-reverse}
 2a\ge\sqrt{q^2-2c}\,(d-r)-o(1).
\end{equation}

For a ratio interval $v_0\le h/d\le v_1$ with $v_0\ge3/10$, set
\[
 \alpha=\frac1{1+v_0},\qquad \beta=\frac1{9(1+v_0)},\qquad
 K=\frac{d^2-r^2}{2},\quad J=\frac{q(d-r)}2.
\]
The elementary inequality
$\sqrt{1-2t}\ge1-10t/9$ for $0\le t\le9/50$ follows by squaring.
Since $(d-r)/q\le1/[5(1+v_0)]$, the two packing inequalities imply
\begin{equation}\label{eq:bin-packing}
 \alpha a+c\ge K,\qquad a+\beta c\ge J.
\end{equation}
These inequalities apply to the fixed maximum core of
Section~\ref{sec:neutral-core}. A core constructed later on a
restricted set of vertices will have its own size parameter.

\section{Restrictions on labels near the retained vertices}\label{sec:resources}
The count bounds will depend on missing edges both inside and outside
the retained sets. This section relates those quantities and proves
label restrictions that permit later matching replacements without
creating critical edges to uncovered vertices.

\subsection{\texorpdfstring{Edges incident to the $Q$ endpoint of a good pair}{Edges incident to the Q endpoint of a good pair}}\label{sec:global-Q}
The core replacements imply
\begin{equation}\label{eq:Q-no-blue-X2}
 Qv\ne1\qquad\text{for every good $PQ$ and every old }v\in X_2.
\end{equation}
Indeed the neutral core is a union of disjoint alternating paths,
each consisting of four original red label-2 edges and three blue
links, with two $B$ endpoints. Four retained $B$ neighbors of $P$
belong to at least two such paths. Given an old red edge $uv$, choose
one of these paths disjoint from $uv$, and name its endpoints $B,B'$
so that $PB=3$. If $Qu=1$, replace the four red edges of the path,
$uv(2)$, and $PQ(3)$ by its three blue links and
$PB(3),Qu(1),vB'(\le4)$. The primary weight decreases from seven
to at most six. This proves \eqref{eq:Q-no-blue-X2} using the original
matching, with no assumption that $u$ belongs to the retained core.

A good $Q$ also has label four to every originally uncovered vertex.
Re-pair a core edge $BB'(4)$ with $PB=3$; then
$BB'(4),PQ(3)\to PB(3),Qu(\le3)$ would reduce primary weight,
leaving $B'$ uncovered instead of $u$. Including an original top
edge gives the analogous conclusion $QT=4$. These label restrictions
justify the later increases in the matching labels of good $Q$
vertices, including when arbitrarily many vertices remain uncovered.
\subsection{A Tutte--Berge packing stability inequality}
Let $c_*$ be the missing-blue density inside the actual retained $C$
set, and put $K=(q^2-r^2)/2$. The following relation holds when
$d\ge q$:
\begin{equation}\label{eq:TB-core}
 \left(5-\frac{4q}{r}\right)c_*
 \le c-K+\frac{2r}{d}a+\frac{2a^2}{d^2}+o(1)
 \le c-K+\frac{59}{25}a+o(1).
\end{equation}
Its left coefficient is nonnegative on $r\ge4q/5$.

Here is the argument. Extend the retained blue $CC$ matching to a
maximum matching covering mass $R$, without uncovering its initial
vertices. Then $R\ge r$. Match the original $D$ mates of its covered
vertices to $A$ using blue edges. The bipartite matching bound leaves
at most $aM/d+O(1)$ of these $D$ vertices unmatched. Deleting every
$CC$ edge meeting such a vertex's mate removes at most
$2aM/d+O(1)$ endpoints and produces a neutral core. Maximality of
the fixed core therefore gives $R\le r+2a/d+o(1)$.
Let $c_R$ count missing pairs
within the covered set, and let $\delta=q-R$. A Tutte--Berge equality
set $S$, of mass $s$, is fully matched to distinct odd components of
the graph outside $S$; each remaining odd component has one unmatched
vertex. Thus unmatched-to-covered blue edges have density at most
$\delta s+o(1)$: edges to $S$ give this term, while contacts within
components total only $O(M)$. The covered vertices outside $S$ occupy
at least $sM$ distinct components. Concentrating all remaining vertices
in one component minimizes their missing pairs, giving
\[
 c_R\ge s(R-3s/2)-o(1)\ge sR/4-o(1),\qquad s\le R/2.
\]
Since the unmatched set is independent,
\[
 c\ge\frac{q^2-R^2}{2}+c_R-\delta s-o(1)
 \ge\frac{q^2-R^2}{2}+\left(5-\frac{4q}{R}\right)c_R-o(1).
\]
Use $c_*\le c_R$, the bounds on $R$, and $a\le9d^2/50$ to obtain
\eqref{eq:TB-core}. The only standard input is the
Tutte--Berge formula~\cite{Tutte,Berge,Schrijver}; the displayed stability estimate follows from
the component count above.

In particular, at $a=0$, $c=K$, and $r>4q/5$, this forces $c_*=o(1)$.
The same missing-$CC$ allowance cannot both reduce the core size and
make its retained graph substantially incomplete.

\subsection{A stronger bound when the retained graph is dense}
\label{sec:dense-tutte}
In the proof of \eqref{eq:TB-core}, the barrier set $S$ has normalized
size $s\le R/2$. A density hypothesis forces $s$ to be smaller and
therefore strengthens both the internal missing-edge estimate and
the bound on blue edges from retained to omitted vertices.

\begin{lemma}\label{lem:dense-tutte}
Suppose $r\ge7q/8$ and $c\le q^2/8$. Then
\begin{align}
 \frac{7-4q/r}{3}\,c_*
   &\le c-K+\frac{2r}{d}a+\frac{2a^2}{d^2}+o(1),
       \label{eq:dense-tutte-core}\\
 U&\le\frac{2r}{d}a+
 \frac{4(q-r)}{7r-4q}
       \left(c-K+\frac{2r}{d}a+\frac{2a^2}{d^2}\right)+o(1).
       \label{eq:dense-tutte-out}
\end{align}
Here $c_*$ is the missing-blue density inside the retained $C$ set,
$K=(q^2-r^2)/2$, and $U$ is its cross-blue density to omitted $C$.
\end{lemma}
\begin{proof}
Extend the retained blue matching to a maximum one covering mass $R$,
where $r\le R\le r+2a/d+o(1)$, and let $c_R$ be the missing density
inside its covered set. The barrier calculation proving
\eqref{eq:TB-core} gives
\[
 c\ge\frac{q^2-R^2}{2}+
       \left(5-\frac{4q}{R}\right)c_R-o(1).
\]
If $c_R\ge R^2/8$, its right side is at least
\[
 \frac{q^2}{8}+\frac{(q-R)(3q-R)}8-o(1).
\]
Consequently, in the limiting region $R<q$ and $c\le q^2/8$, we
have $c_R<R^2/8$. The concave function $s(R-3s/2)$ is at least
$R^2/8$ throughout $s\in[R/6,R/2]$. Hence the barrier mass satisfies
$s<R/6$, and therefore
\[
 c_R\ge\frac{3R}{4}s-o(1).
\]
Its unmatched-to-covered blue density is at most
$(q-R)s+o(1)\le4(q-R)c_R/(3R)+o(1)$. Thus
\[
 c\ge\frac{q^2-R^2}{2}+
       \frac{7-4q/R}{3}c_R-o(1).
\]
Use $c_*\le c_R$ and
$(R^2-r^2)/2\le2ra/d+2a^2/d^2+o(1)$ to obtain
\eqref{eq:dense-tutte-core}.

To obtain the cross-blue bound, contacts with the newly covered
vertices cost at most $r(R-r)\le2ra/d+o(1)$. The remaining contacts
are at most $4(q-R)c_R/(3R)$; substitute the last inequality and
use the monotonicity of $4(q-R)/(7R-4q)$ in $R$.
This proves \eqref{eq:dense-tutte-out}.

For completeness the boundary and finite errors do not require a
strict hypothesis $c<q^2/8$. Given any sequence of finite instances,
pass to a subsequence on which the bounded normalized parameters
converge. If $R<q$ in the limit, the preceding argument applies.
If $R=q$, the unmatched mass of the full maximum matching tends to zero, so
its unmatched-to-covered blue density is $o(1)$ (the separate
newly-covered contribution $r(R-r)$ to $U$ remains), and the
coefficient in the internal inequality tends to
one. These alternatives prove the displayed inequalities with uniform
$o(1)$ on the compact localized domain. The original finite errors
are $O(M)$ and involve only the $O(M)$ covered vertices, so this
uniformity is independent of $N$.
\end{proof}

The complementary region $c\ge q^2/8$ is easy to exclude separately.
There the original and core bounds give
\[
 C_0\le B_0-q^2/8+o(1),\qquad C_r\le B_0+f_R+o(1).
\]
A rational positive-definite certificate on $7q/8\le r\le q$
proves $\gamma(4)\le0.43321$ in this region. Its checker reconstructs
the weighted quadratic form and subtracts only nonnegative multiples
of $(x+y+z+w)(r-7q/8)$ and $(r-7q/8)(q-r)$.
Thus the stronger resource estimates apply throughout the remaining
region. On a ratio box $h/q\in[v_0,v_1]$, $r/q\in[\rho_0,\rho_1]$,
we may take
\[
 L=\frac{4(1-\rho_0)}{7\rho_0-4},\qquad
 \beta=\frac{2\rho_1}{1+v_0}+\frac{9/25}{(1+v_0)^2}.
\]

\subsection{Using maximality of the joint choice of matchings}\label{sec:joint-maximality}
The core was chosen to have maximum size among all feasible joint
blue $AD$ and blue $CC$ matchings. Its maximality gives a second
relation between missing edges and blue edges leaving the retained set.
Write its retained mass as $r$,
let $a$ be the missing-blue $AD$ density, and let $c$ be the
missing-blue $CC$ density. Assume $d\ge q$ and $r>4q/5$. Define
\[
 u_0=a/d,\qquad K=(q^2-r^2)/2,
 \qquad E_{\rm pack}=c-K+qu_0-u_0^2/2.
\]
\begin{lemma}\label{lem:joint-packing-resource}
With uniform vanishing finite errors,
\begin{equation}\label{eq:joint-packing-resource}
 E_{\rm pack}\ge0,\qquad
 c_*\le \frac{E_{\rm pack}}{5-4q/r}+o(1),\qquad
 U\le ru_0+\frac{4(q-r)}{5r-4q}E_{\rm pack}+o(1).
\end{equation}
\end{lemma}
Here $c_*$ is the missing-blue density in the retained $C$ set and
$U$ its blue contact density to all omitted $C$.

\begin{proof}
Augment the core's blue $AD$ matching to a maximum
blue $AD$ matching. Its covered $D$ set contains the initial retained
set and has mass $t\ge q-a/d-o(1)$. Let $T$ be its original $C$ mates.
The initial retained $CC$ matching is maximum in $G[T]$: a larger
blue matching in $T$ would, together with the distinct $AD$ mates
already assigned to every member of $T$, give a larger feasible core.
Let $c_T$ count missing blue pairs in $T$, and let $s$ be a
Tutte--Berge barrier mass for this graph. The usual component argument
applied inside $T$ gives
\[
 0\le s\le r/2+o(1),\quad
 c_*\ge s(r-3s/2)-o(1)\ge rs/4-o(1),
\]
and the blue density from its unmatched set to its covered set is
at most $(t-r)s+o(1)$. Consequently
\[
 c_T\ge\frac{t^2-r^2}{2}+c_*-(t-r)s-o(1)
 \ge\frac{t^2-r^2}{2}+(5-4t/r)c_*-o(1).
\]
Since $c_T\le c$, $t\le q$, and $t\ge q-u_0-o(1)$, this proves
the claimed internal resource. The omitted $C$ outside $T$ have mass
at most $u_0+o(1)$ and give at most $ru_0+o(1)$ blue contacts.
The remaining omitted contacts are at most
$4(t-r)c_*/r+o(1)$. Substitution proves the external resource.

The maximum-core choice preserves all label restrictions and count
inequalities proved for arbitrary neutral cores, as well as the lower
bounds on $r$ in Section~\ref{sec:core-size}.
All auxiliary graphs have $O(M)$ vertices, so their finite errors are
uniform in the total number of original vertices.
\end{proof}

The same argument also gives inequalities retaining the barrier size.
For this purpose retain
an actual $u=q-t\in[0,u_0]$ and barrier mass $s\in[0,r/2]$ satisfying
\[
 c_*\ge s(r-3s/2),\qquad
 c_*\le c-K+qu-u^2/2+(q-u-r)s,
\]
\[
 U\le ru+(q-u-r)s.
\]
Thus
\[
 c-K+qu-u^2/2\ge s(2r-q+u-3s/2).
\]
In particular, at equality in the packing constraint,
$E_{\rm pack}=0$, the retained graph is blue complete and
$U\le ra/d$. Thus equality in this constraint restricts the blue
edges leaving the retained set as well as the edges inside it.

\subsection{The internal count on the label-3 class}
Write $Z$ for the mass of good original pairs $P_iQ_i$ and
$\beta=z-Z$ for the remaining label-3 pair mass. Set
$I_3=z^2/2-C_{33}\ge0$, and let $E_{PP}$ count good-$P$ pairs with
label at least 3. Then
\begin{equation}\label{eq:PP-deficit}
 E_{PP}\le I_3+o(1).
\end{equation}
First, a good $Q_i$ has no label-at-most-2 edge to any endpoint $R$
of another original pair $RS(3)$. In the neutral core, the replacement
\[
 BB'(4),P_iQ_i(3),RS(3)
 \longrightarrow P_iB(3),Q_iR(\le2),B'S(\le4)
\]
would reduce primary cost from 8 to at most 7.
Second, if $RP_i\le2$ and $SP_j\le2$ for distinct good indices,
replace the three \emph{original} label-3 matching edges by
\[
 RP_i(\le2),\quad SP_j(\le2),\quad Q_iQ_j(\le4).
\]
Primary cost is at most 6; if it equals 6, the secondary cost decreases
from 3 to 2. This contradicts the choice of $\M_0$.
Each remaining pair therefore has at most $ZM+O(1)$ critical contacts
to the good pairs. Summing the good, mixed, and remaining internal
counts gives
\[
 C_{33}\le Z^2/2-E_{PP}+Z\beta+\beta^2/2+o(1)
          =z^2/2-E_{PP}+o(1),
\]
which proves \eqref{eq:PP-deficit}.

\section{Rematching through the label-4 class}\label{sec:reservoir-comparison}
We next construct a matching by pairing retained $C$ vertices with
vertices of $X_4$. Their original $D$ mates are then available for a
separate matching using labels at most three. We call this the
\emph{reservoir comparison}; the auxiliary set of $D$ vertices can
later be enlarged.

Every retained $D$ has label 4 to every originally uncovered vertex.
Indeed, if its new mate is $A$, whose old mate is $B$, then
\[
 BB'(4),AD(1)\longrightarrow Du(\le3),AB(2)
\]
would reduce primary weight from 4 to at most 3. The matching size
is unchanged; $B'$ becomes uncovered in place of $u$. Similarly,
using $C'$ as the new mate of a retained $C$ and $D$ as the old mate
of $C'$, the switch
\[
 BB'(4),AD(1),CC'(1)\longrightarrow Cu(\le2),C'D(2),AB(2)
\]
proves that retained $C$ has outward labels at least 3.
The corresponding switches with an original top edge $TT'(4)$
give $DT=4$ and $CT\ge3$. Thus at most $e_{24}M^2$ of the
retained-$C$/top contacts fail to have label 3.

Choose a label-3 matching from retained $C$ to original top vertices,
using $tM$ vertices on each side, with $tM$ even after discarding at
most one edge. Thus we match mass $t$ of retained $C$ to top vertices at
label 3. The top matching supplies
$t\ge[r-e_{24}/(2w)]_+-o(1)$ when $r\le2w$.
Choose this matching first. On its selected old $D$ mates, take a
maximum matching of labels at most 3; suppose its covered mass is
$s$. The remaining $u_D=t-s$ vertices form a label-4 clique and
can be paired internally. Keep all original $AB$ edges and all
original $CD$ edges outside the selected target, and pair the
remaining top vertices internally. The latter is possible because
$X_4$ is a label-4 clique and an even number of its vertices remain.
All original label-1 and label-3 matching edges are unchanged. This
specifies an $M$-edge matching on exactly the original covered set;
write its normalized critical count as $C_T$.

A matched edge has at most $u_D+o(1)$ label-at-most-3 contacts from
its two endpoints to these unmatched vertices: two contacts with
distinct unmatched endpoints would give a three-edge augmenting path.
Only the unmatched $D$ have birth 4. Hence new critical label-3 $DD$
contacts number at most
\[
 u_Ds/2+u_D(q-t)
 =u_D(q-t/2)-u_D^2/2\le(q-t/2)^2/2.
\]
Every new label-2 $DD$ contact is charged to a nonblue mate $CC$
edge, since blue $CC$ together with $DD(2)$ would improve the two
old $CD(2)$ edges. Label-1 $DD$ contacts were already critical.
Thus the $DD$ contribution is at most $(q-t/2)^2/2+E_{CC}$.

The remaining direct contact count, with $a=E_{AD}$, $c=E_{CC}$,
$j=E_{AC}$, is
\begin{align*}
 C_T-C_0\le{}&t(\tfrac32q-r-z+2y+3h_3/r)
              -\tfrac78t^2+q^2/2\\
 &+2c+j+(2+t/r)a+e_{12}+e_{23}+e_{24}+e_{34}+o(1).
\end{align*}
Indeed $CD$ gains cost at most $tq+t(q-t)$; demoted top vertices
lose at least $tr-e_{24}$ contacts to retained $C$ and
$t(z-h_3/r)-e_{34}$ to good $P$. Bad old label-3 pairs cost at most
$2th_3/r$. The original half bounds supply the $X_1$ term and the
cross-deficit charges. For omitted $B$ contacts, two insertions into
the initial core force label 4 unless the omitted $A$ row misses
almost all initial retained $D$; those rows cost at most $(t/r)a$.
The separate $c$ charges for $C$ promotion and $DD(2)$ gains are
retained, since both may occur on the same mate pair.

The derivative of the displayed $t$ polynomial is at least
$-(5r/4+z)$ for $0\le t\le r\le q$. Substituting the top-matching
deficiency and \eqref{eq:original} gives
\begin{equation}\label{eq:reservoir-aug}
 \begin{split}
 C_T\le{}&B-b^2+\tfrac32qr-\tfrac{15}{8}r^2-rz+2ry+q^2/2
       +3h_3\\
 &-E_{AA}+2a+c-e_{13}-e_{14}
       +\frac{5r/4+z}{2w}e_{24}+o(1).
 \end{split}
\end{equation}
All selected $C,D$ retain their exact outward caps, including when
some $D$ edges have label less than 4.

\subsection{Missing edges wholly outside the retained set}
Here $q=m\le d$. The maximum-core choice includes the following
construction: first take a maximum blue matching on all
$C$, then match its old $D$ mates to $A$, deleting whole $CC$ edges
when an endpoint cannot be matched. The rectangular vertex-cover
bound loses at most $a/d$ $D$ vertices, and deletion costs at most
twice this many endpoints. If the full $CC$ matching covers $r_C$,
maximality of the chosen core therefore gives $r_C\le r+2a/d$.

Outside the actual core's $C$ vertices, a blue matching consequently
has at most $aM/d+o(M)$ edges. A graph with matching number $k$ has
at most $k|V|+O(|V|)$ edges, by the matching extremal bound. Its
missing $CC$ density outside the core is thus at least
\[
 c_{\rm out}\ge(q-r)^2/2-a(q-r)/d-o(1).
\]
Both positive $c$ charges in the reservoir comparison must touch a
selected $C$ index, so both exclude $c_{\rm out}$. Subtracting
$2c_{\rm out}$ from \eqref{eq:reservoir-aug} is valid. Since
$q-r\le q/5\le d/5$, the resulting count has missing-edge terms at
most $12a/5+c-E_{AA}$, and main polynomial
\begin{equation}\label{eq:AB-polynomial}
 f_T=\tfrac72qr-\tfrac{23}{8}r^2-rz+2ry-q^2/2.
\end{equation}
On $r+z\le6w$ and $r\le2w$, the positive $e_{24}$ coefficient
in \eqref{eq:reservoir-aug} is at most $13/4$.

\subsection{Averaging the choice of top vertices}
Select uniformly a subset $T_0$ of even mass $r$ from the original top
class of mass $2w$. Match retained $C$ to $T_0$ at label 3 as far as
possible; let the used mass be $t=r-\delta$, after harmless parity
rounding. The expected number of missing label-3 pairs in this balanced
bipartite graph is at most $re_{24}/(2w)$. A vertex cover for a matching
of size $tM$ forces at least $r\delta M^2$ missing pairs. Therefore
\[
 \mathbb E\delta\le e_{24}/(2w)+o(1).
\]
Now choose the maximum low-label matching on the corresponding $D$
vertices, as in the reservoir construction. Its count bounds hold for
every choice of $T_0$ and the subsequent $CT$ matching.

Every old $X_3$--top edge has label at least 3: a label at most 2
would, together with an arbitrary complementary edge, replace an old
label-3 and label-4 matching edge at strictly smaller primary cost.
Consequently the total label-3 density between these classes is
$2zw-e_{34}$. Uniform sampling, followed by deletion of at most
$\delta M$ unused top vertices, gives expected losses
\[
 L_{TC}\ge r^2-r\mathbb E\delta-\frac r{2w}e_{24}-o(1),
 \qquad
 L_{T3}\ge rz-2z\mathbb E\delta-\frac r{2w}e_{34}-o(1).
\]
This counts contacts with \emph{all} original label-3 pairs, so there
is no exceptional-pair allowance for these top-vertex losses. The remaining
$D$ promotion allowance is at most $2th_3/r\le2h_3$.

After these losses are separated, the $t$ polynomial is
$F(t)=t(3q/2+2y)-7t^2/8$. Since $F'(t)\ge-r/4$ for
$0\le t\le r\le q$, replacing $t$ by $r$ costs at most
$r\mathbb E\delta/4$. Combining all terms with the old count gives
the same main reservoir polynomial, but replaces its $3h_3$ by
$2h_3$. The $e_{24},e_{34}$ coefficients become respectively
\[
 \frac{9r/4+2z}{2w}-1\le\frac{21}{4},
 \qquad \frac r{2w}-1\le0.
\]
The first bound uses $r+z\le6w$ and $r\le2w$. Including the
outside-$CC$ correction, some actual matching therefore satisfies
\begin{equation}\label{eq:random-top}
 C_T\le B-b^2+f_T+2h_3+\frac{12}{5}a+c-E_{AA}
           -e_{13}-e_{14}+\frac{21}{4}e_{24}+o(1).
\end{equation}
The averaging selects among valid finite matchings. Its error terms
are uniform in the number of originally uncovered vertices.

\subsection{\texorpdfstring{Separating the two labels in the $DD$ count}{Separating the two labels in the DD count}}
We can bound together two types of newly critical $DD$ edges: those
of label 2, and those of label 3 whose other endpoint is outside the
target. When either is charged to its missing $CC$ mate, the same
$DD$ edge cannot contribute to both types. We therefore count their
shared set of missing $CC$ mates only once.
Let $U_{\rm out}$ count blue pairs between the initial retained $C$
set and its omitted complement. For an actual target $I$ of mass
$t\le r$, let $c_I$ count nonblue $CC$ pairs touching $I$, and let
$u$ be the unmatched target-$D$ mass in the low-label matching.

Every newly critical label-2 $DD$ pair has a nonblue $CC$ mate.
Charge these pairs together with outside-target label-3 $DD$ pairs
whose $CC$ mates are nonblue. Their combined density is at most
$c_I$, because a $DD$ pair cannot have both labels 2 and 3.
Unmatched-to-matched target contacts contribute at most $u(t-u)/2$.
The remaining outside-target contacts have blue $CC$ mates and
contribute at most $u(r-t)+U_{\rm out}$. Hence the whole $DD$ gain is
\[
 c_I+u(r-t/2)-u^2/2+U_{\rm out}
 \le c_I+(r-t/2)^2/2+U_{\rm out}+o(1).
\]
The corresponding bound used in \eqref{eq:random-top} was
$c_I+(q-t/2)^2/2$. For every $t\le r$,
\[
 \frac{(r-t/2)^2-(q-t/2)^2}{2}
 =-\frac{(q-r)(q+r-t)}2\le-\frac{q(q-r)}2.
\]
This inequality holds before averaging, so it incurs no additional
$e_{24}$ or sampling error. The separate $C$-promotion charge is
unchanged, as is the correction for pairs entirely outside the core.

The blue resource $U_{\rm out}$ is itself controlled. Extend the
retained $CC$ matching to a maximum one covering mass $R$, with
$r\le R\le r+2a/d+o(1)$, and let $c_R$ count missing pairs inside its
covered set. The Tutte--Berge calculation in
\eqref{eq:TB-core} gives
\[
 \operatorname{blue}(\text{unmatched},\text{covered})
 \le\frac{4(q-R)}R c_R+o(1),\qquad
 \left(5-\frac{4q}R\right)c_R\le c-\frac{q^2-R^2}2+o(1).
\]
Contacts with the newly covered vertices cost at most $r(R-r)$.
Consequently, for $r>4q/5$, put
\[
 K=\frac{q^2-r^2}2,\quad
 L=\frac{4(q-r)}{5r-4q},\quad
 \beta=\frac{2r}{d}+\frac{2a}{d^2}.
\]
Then
\begin{equation}\label{eq:blue-out-resource}
 U_{\rm out}\le\frac{2r}{d}a+L(c-K+\beta a)+o(1).
\end{equation}
Here $K(r)-K(R)\le2ra/d+2a^2/d^2\le\beta a$;
all expressions being multiplied by $L\ge0$ are nonnegative up to
$o(1)$. The same conclusion holds at $r=q$ with $L=0$.

Before rounding its coefficient to $12/5$, the random-top comparison
has $a$ coefficient $2+2(q-r)/d$. Combining it with
\eqref{eq:blue-out-resource} therefore gives
\begin{equation}\label{eq:disjoint-reservoir}
 \begin{split}
 C_T\le{}&B-b^2+f_T-\frac{q(q-r)}2-LK+2h_3\\
 &+\left(2+\frac{2q}{d}+L\beta\right)a+(1+L)c-E_{AA}
 -e_{13}-e_{14}+\frac{21}{4}e_{24}+o(1).
 \end{split}
\end{equation}
On a ratio box $h/q\ge v_0$, $r/q\ge\rho_0>4/5$, one may replace
$L$ by $4(1-\rho_0)/(5\rho_0-4)$ and
$\beta$ by $2/(1+v_0)+(9/25)/(1+v_0)^2$.
This uses $a\le9q^2/50$. Replacing $L$ by an upper bound is valid
for its entire nonnegative resource $c-K+\beta a$.

\subsection{Including the exceptional label-3 pairs}
Write $b_3$ for the mass of old label-3 pairs outside the good subset;
thus $b_3\le h_3/r+o(1)$. For a selected $CT$ target of mass $t$,
form the graph of labels at most 3 on the target $D$ vertices together
with all $2b_3$ endpoints of these exceptional pairs. Start with their
old label-3 matching edges and augment to a maximum matching.
Every exceptional endpoint stays covered, so the unmatched set lies
entirely in $D$. Write $u$ for its mass and pair it internally at
label 4. Exceptional vertices now have birth at most 3; all their
other count changes are nonpositive. The existing outward caps
therefore remain valid.

The low-label matching covers mass $t+2b_3-u$. The three-edge
augmentation obstruction bounds its contacts with unmatched $D$ by
$u(t+2b_3-u)/2+o(1)$. In particular this jointly bounds the new
internal $DD(3)$ contacts and the new label-3 contacts with exceptional
vertices. Adding the same outside-target and disjoint missing-$CC$
charges as before gives
\[
 c_I+u(r-t/2+b_3)-u^2/2+U_{\rm out}
 \le c_I+(r-t/2+b_3)^2/2+U_{\rm out}+o(1).
\]
There is no separate $2tb_3$ allowance.

Before top-demotion losses, the target-dependent polynomial is
\[
 g(t)=t(2q+2y)-t^2+(r-t/2+b_3)^2/2,
 \qquad g'(t)\ge-r/4-b_3/2.
\]
The same random sampling therefore adds at most $b_3e_{24}/(4w)$
to the former deficiency error. At $t=r$, the square is
$r^2/8+rb_3/2+b_3^2/2$. Consequently
\eqref{eq:disjoint-reservoir} strengthens to
\begin{equation}\label{eq:joint-bad-reservoir}
 \begin{split}
 C_T\le{}&B-b^2+f_T-\frac{q(q-r)}2-LK
       +\frac{h_3}{2}+\frac{h_3^2}{2r^2}\\
 &+\left(2+\frac{2q}{d}+L\beta\right)a+(1+L)c-E_{AA}
 -e_{13}-e_{14}+\frac{13}{2}e_{24}+o(1).
 \end{split}
\end{equation}
The last coefficient follows from $b_3\le z$ and $r+z\le6w$:
$(9r/4+2z+b_3/2)/(2w)-1\le13/2$.
This inequality holds throughout its stated parameter domain. The exact certificates in
Section~\ref{sec:certificates} use its complete defect terms.

On the additional low-$c$ domain, \eqref{eq:dense-tutte-out} improves
\eqref{eq:joint-bad-reservoir} by replacing $L$ with
$4(q-r)/(7r-4q)$. On a box with $h/q\ge v_0$ and
$r/q\in[\rho_0,\rho_1]$, we use
\[
 L\le\frac{4(1-\rho_0)}{7\rho_0-4},\qquad
 \beta\le\frac{2\rho_1}{1+v_0}+\frac{9/25}{(1+v_0)^2}.
\]
As before, the coefficient $L$ multiplies the complete nonnegative
resource $c-K+\beta a$; its negative $-LK$ term is retained.

For the final bound we use maximality of the joint $AD$ and $CC$
choice in the fixed core.
Lemma~\ref{lem:joint-packing-resource}, applied before substituting for
$U_{\rm out}$, gives the sharper joint-reservoir inequality
\begin{equation}\label{eq:joint-max-reservoir}
\begin{split}
 C_T\le{}&B-b^2+f_T-\frac{q(q-r)}2-LK
       +\frac{h_3}{2}+\frac{h_3^2}{2r^2}\\
 &+\left(2+\frac{2q-r}{d}+L\frac qd\right)a+(1+L)c-E_{AA}
 -e_{13}-e_{14}+\frac{13}{2}e_{24}-I_3+o(1),\\
 &L=\frac{4(q-r)}{5r-4q},\qquad K=\frac{q^2-r^2}{2}.
\end{split}
\end{equation}
The favorable quadratic packing term $-a^2/(2d^2)$ was discarded.
The same substitution is used for the deterministic profile reservoir.
It is valid throughout $r>4q/5$ and requires no additional dense-$C$
case distinction.

\section{A preliminary bound and restriction of the parameter domain}
\label{sec:base-certificate}
We first combine only the original and neutral-core counts. Their
quadratic bounds give both the preliminary estimate $23/53$ and a
quantitative restriction on the parameters of any instance that could
exceed the final bound. All parameter restrictions in this section
therefore use inequalities valid before the additional matching
constructions are invoked.
Write
\[
 f=y^2+x^2/4+z^2/2+w^2,\quad B_0=1-f-b^2,
 \quad m=x/2-b,
\]
where $x+y+z+w=1$ and all coordinates are nonnegative.

\subsection{Entry into the dense region}
If $E\ge9m^2/50$, completing the square gives
\[
 \frac{x^2}{4}+b^2+\frac9{50}(x/2-b)^2
 =\frac{17x^2}{59}+\frac{59}{50}(b-9x/118)^2.
\]
Weighted Cauchy--Schwarz consequently bounds the original count by
\[
 C_0\le1-y^2-\frac{17x^2}{59}-\frac{z^2}{2}-w^2+o(1)
 \le\frac{110}{127}+o(1).
\]
Indeed the reciprocals of the four coefficients sum to $127/17$.
This handles the entire nondense region.

Otherwise the packing construction gives an actual core with
\[
 r^2\ge m^2-2E-o(1)\ge\frac{16}{25}m^2-o(1),
 \qquad E\ge\frac{m^2-r^2}{2}-o(1).
\]
The maximum core fixed in Section~\ref{sec:neutral-core} is at least
as large as the core used to establish these inequalities, so both
remain valid for its size $r$.
For a positive working count threshold $2G$, the original inequality
also gives a fixed positive lower bound for $m$ whenever $C_0>2G$.
In fact
\[
 1-f=\frac78-Q,\quad
 Q=(y-1/8)^2+(x-1/2)^2/4+(z-1/4)^2/2+(w-1/8)^2,
\]
and
\[
 \frac{(m-1/4)^2}{2}\le Q+b^2<7/8-2G+o(1).
\]
Thus
\begin{equation}\label{eq:base-m-entry}
 m\ge\frac14-\sqrt{2(7/8-2G)}-o(1).
\end{equation}
For every final threshold used below the right side exceeds $1/9$.
In particular $r\ge4m/5-o(1)$, and $m/2\le r\le m$ for all
sufficiently large $M$. A fixed positive bound such as $1/9$ suffices;
no stronger lower bound for $m$ is assumed.

The other initial absorption conditions follow just as directly.
Minimizing $f$ on the indicated halfspaces gives
\[
 y\ge4w\ \Longrightarrow\ f\ge17/127,
 \qquad
 x\ge16w\ \Longrightarrow\ f\ge65/484.
\]
For the first calculation the active boundary is $y=4w$, and the
remaining $x,z$ contribution is at least $(1-5w)^2/6$; minimizing
$17w^2+(1-5w)^2/6$ gives $17/127$.
For the second boundary $x=16w$, minimize
$65w^2+(1-17w)^2/3$, obtaining $65/484$.
Hence $y<4w$ and $x<16w$ whenever the original count exceeds a
threshold satisfying
\begin{equation}\label{eq:base-entry-thresholds}
 2G>\max\{110/127,\ 1-17/127,\ 1-65/484\}.
\end{equation}
These inequalities are checked exactly for the final value of $G$.
They also hold for $G=23/53$.

\subsection{The two comparison quadratics}
Let $S=e_{14}+e_{23}+e_{24}$. The five-edge replacement at the end of
Section~\ref{sec:core-derivation}, retaining the terms $h_1,h_3$, gives
\[
 h_1+h_3\ge
 \frac{[(2yw-e_{14})(rz-e_{23})-2zy e_{24}]_+}
      {\max(2zw,2yw-e_{14})}-o(1).
\]
Put $D_*=\max(2zw,2yw)$. Increasing the denominator and discarding
the favorable product $e_{14}e_{23}$ shows that this is at least
\[
 r\min(y,z)-\frac{rz}{D_*}e_{14}
       -\frac{2yw}{D_*}e_{23}-\frac{2zy}{D_*}e_{24}-o(1).
\]
The inequality remains valid if its untruncated right side is negative.
The entry conditions give
\[
 \frac{rz}{D_*}\le\frac{r}{2w}\le\frac{x}{4w}<4,
 \qquad\frac{2yw}{D_*}\le1,\qquad
 \frac{2zy}{D_*}\le\frac yw<4.
\]
Zero-denominator cases are either excluded by the original-count
threshold or handled by assigning penalty zero. Consequently
$h_1+h_3\ge r\min(y,z)-4S-o(1)$.

Define
\[
 A=B_0-\frac{m^2-r^2}{2},\qquad
 B_*=B_0+r(x+z-2y)-3r^2-r\min(y,z).
\]
The original and core counts obey
\[
 C_0\le A-S+o(1),\qquad C_r\le B_*+3S+o(1).
\]
Here unused nonpositive deficits have simply been discarded. Taking
weights $4/5,1/5$ leaves the nonpositive term $-S/5$.

For $V=(x,y,z,w,b,r)^T$ and $\ell=(1,1,1,1,0,0)^T$, define symmetric
matrices by their diagonal and upper-triangular nonzero off-diagonal
entries; all unspecified entries are zero:
\[
\begin{array}{c|c|l}
 &\text{diagonal}&\text{off-diagonal entries}\\ \hline
 H_0&(3/8,1,1/2,1,3/2,-1/2)&(H_0)_{xb}=-1/4\\
 H_y&(1/4,1,1/2,1,1,3)&
 (H_y)_{xr}=-1/2,\ (H_y)_{yr}=3/2,\ (H_y)_{zr}=-1/2\\
 H_z&(1/4,1,1/2,1,1,3)&
 (H_z)_{xr}=-1/2,\ (H_z)_{yr}=1
\end{array}
\]
Then $A=1-V^TH_0V$, while $B_*=1-V^TH_yV$ on $y\le z$ and
$B_*=1-V^TH_zV$ on $z\le y$.
Let
\[
 c_0=(1/2,0,0,0,-1,-1)^T,\qquad
 s_0=(-1/2,0,0,0,1,2)^T,\qquad
 N_0=(c_0s_0^T+s_0c_0^T)/2.
\]
Its quadratic form is $(m-r)(2r-m)\ge0$. The exact identities needed
for the bound are
\begin{align}
 \mathcal A&=\tfrac45H_0+\tfrac15H_y
       -\tfrac7{53}\ell\ell^T-\tfrac15N_0\succeq0,
       \label{eq:base-matrix-y}\\
 \mathcal Z&=\tfrac45H_0+\tfrac15H_z
       -\tfrac7{53}\ell\ell^T\succ0.
       \label{eq:base-matrix-z}
\end{align}
Their exact rational $LDL^T$ pivots are respectively
\[
 \left(\frac{71}{265},\frac{57}{71},\frac{29}{114},
 \frac{15}{29},\frac{17}{20},0\right),\qquad
 \left(\frac{231}{1060},\frac{26}{33},\frac3{13},
 \frac5{12},\frac{29}{35},\frac{74}{725}\right).
\]
The zero pivot has zero remaining Schur-complement column. Thus no
numerical eigenvalue test is involved. These identities prove
\[
 \min(C_0,C_r)\le46/53+o(1),\qquad \gamma(4)\le23/53.
\]
All matrix entries and decompositions are reconstructed by
\path{previous_certificate.py}.

\subsection{Coercivity and exact halfspace losses}
The matrix $\mathcal A$ has rank five and kernel spanned by
\[
 V_*=(26,4,16,7,3,10)^T/53,
 \qquad \ell^TV_*=1.
\]
The kernel claim follows either by multiplication or from the displayed
pivots and $\mathcal AV_*=0$. On the mass hyperplane we therefore have
\begin{equation}\label{eq:base-coercivity}
 \min(C_0,C_r)\le\frac{46}{53}
 -(V-V_*)^T\mathcal A(V-V_*)
 -\frac15(m-r)(2r-m)+o(1).
\end{equation}
The quadratic form is strictly positive away from $V_*$ on that
hyperplane. An explicit coordinate matrix makes every localization
check reproducible. Let $W$ have columns
$e_x-e_w,e_y-e_w,e_z-e_w,e_b,e_r$. Then
\[
 K_0=W^T\mathcal AW=
 \begin{pmatrix}
 7/5&1&1&-3/10&-1/4\\
 1&2&1&0&3/10\\
 1&1&3/2&0&-1/10\\
 -3/10&0&0&8/5&3/10\\
 -1/4&3/10&-1/10&3/10&3/5
 \end{pmatrix}\succ0.
\]
For a retained linear condition $f(V)=f(V_*)+a_f^T\eta\ge0$,
where $V-V_*=W\eta$ and $f(V_*)>0$, Cauchy--Schwarz in the $K_0$
inner product gives
\[
 f(V)\le0\quad\Longrightarrow\quad
 \eta^TK_0\eta\ge
 \frac{f(V_*)^2}{a_f^TK_0^{-1}a_f}.
\]
This is the exact count loss used for each halfspace exclusion.
The checker \path{localize.py} evaluates it with rational arithmetic.

The other branch has a convenient uniform loss: even
$\mathcal Z-(1/1000)\ell\ell^T$ is positive definite. Its exact
pivots are
\[
 \left(\frac{11497}{53000},\frac{180569}{229940},
 \frac{81827}{361138},\frac{32456}{81827},
 \frac{3201}{4057},\frac{62923}{640200}\right).
\]
Thus $z\le y$ gives count at most $46/53-1/1000+o(1)$.

Finally, when using \eqref{eq:base-coercivity} below at a target
$G<23/53$, repeat the original-count entry tests
\eqref{eq:base-m-entry}--\eqref{eq:base-entry-thresholds} with that
$G$. They justify density, $r\ge m/2$, and all absorption coefficients
without using the additional matching comparisons. The exact checker
then verifies that every excluded halfspace loss exceeds
$2(23/53-G)$, or replaces it by an explicitly stronger certificate.
This is the complete logical order of the localization.

\section{\texorpdfstring{Rematching when the $CD$ family is larger}{Rematching when the CD family is larger}}\label{sec:larger-CD}
Suppose $q\ge d$, and put $h=q-d$, $a=E_{AD}$, $c=E_{CC}$,
and $j=E_{AC}$. We use the surplus $h$ of $CD$ pairs to construct
a matching different from the reservoir matching of
Section~\ref{sec:reservoir-comparison}. Throughout this section we
assume the following normalized parameter conditions:
\[
 3d/10\le h\le5d/4,\quad4d/5\le r\le d,\quad E\le9d^2/50,
\]
\[
 y\le13d/20,\quad y\le3z/8,\quad z\le3d,\quad
 y\le w,\quad d\le2w.
\]
Section~\ref{sec:certificates} shows that all instances in this
orientation outside these conditions already satisfy the asserted
upper bound. No additional condition $h\le r$ or $h\le d$ is used.

\subsection{Which omitted pairs can replace a retained pair}
Index the initial retained $AD$ links as $A_iD_i$, write $C_i$ for
the original mate of $D_i$, and let $\sigma$ be the fixed-point-free
involution defined by the retained blue edges $C_iC_{\sigma(i)}$.
An omitted $C_0D_0$ inserts into the initial core at index $i$ if
$A_iD_0$ and $C_0C_{\sigma(i)}$ are both blue: replace $A_iD_i$ and
$C_iC_{\sigma(i)}$ by those two edges, and exchange the retained
original pair $C_iD_i$ for $C_0D_0$. This gives another neutral core
of the same size. Let $U$ be the actual
set of noninsertable pairs, of mass $u$. Let $a_U$ count missing
$AD$ edges from initial core $A$ to $D_U$, and $c_U$ missing $CC$
edges between $C_U$ and initial core $C$. Failure at every index gives
\[
 ru\le a_U+c_U,
 \qquad u\le\frac{a+c}{r}\le9d/40<h.
\]
The other $CD$ indices are \emph{eligible}; call their set $V$, of mass
$q-u$. Its internal missing-edge counts $a_V$ (all missing $AD$ with eligible
$D$) and $c_V$ (missing $CC$ with both indices eligible) satisfy
\[
 a_U+a_V\le a,\qquad c_U+c_V\le c.
\]
Inserting any eligible pair and applying the outward switches proves
that its $D$ has outward label 4 and its $C$ has outward labels at
least 3. The initial retained $B$ set does not change, so its good
$PQ$ orientation still gives $QD=4$ and $QC\ge3$ for eligible pairs.

\subsection{Transporting the initial core deficit}
Let $I,J$ be the initial and rebuilt retained $B$ sets, of masses
$r,s$. For a subset $W$ of either actual core, let $H(W)$ count
its label-3 contacts to old $X_3$ and set $h(W)=|W|z-H(W)$.
We have $h(W)\ge-o(1)$. Indeed each core $B$ set is a label-4
clique and can be re-paired arbitrarily. Distinct label-3 neighbors
$B,B'$ of the two endpoints of an old $PQ(3)$ would allow
$BB'(4),PQ(3)\to BP(3),B'Q(3)$, reducing primary weight.
Thus all such contacts use one endpoint of $PQ$, or there are at
most two contacts. This proves the claim for every subset of size
at least two; a singleton costs only $O(M)$ unnormalized.
Additivity therefore gives
\[
 h(J)=h(I)-h(I\setminus J)+h(J\setminus I)
 \ge h_3-z(d-s)-o(1).
\]
If $\overline R(s)$ is \eqref{eq:rawcore} without its $h_3$ term,
and $\kappa=1-y/z$, then
\begin{equation}\label{eq:transport}
 C_s\le\overline R(s)-\kappa h_3+(z-y)(d-s)+o(1).
\end{equation}
The two cores may have different matchings and different good-pair
orientations; their union need not be a core.

\subsection{Completing the target without a repair loss}
Put $T=h-u>0$, so there are $d+T$ eligible indices in normalized
units. On these indices define a graph $H$ by
\[
 ij\in E(H)\quad\Longleftrightarrow\quad
 C_iC_j\text{ is blue and }D_iD_j\text{ has label 3}.
\]
A blue $CC$ pair cannot have its $DD$ mate at label at most 2,
because that would reduce the primary weight of two old $CD(2)$
edges. Let a maximum matching of $H$ cover mass $k$.
If $k\ge T$, use $T$ of its endpoints as the target, pairing $C$
blue and $D$ at 3 along that matching.

If $k<T$, retain all its $k$ endpoints. Among its unmatched indices,
whose mass is $d+(T-k)$, a blue $CC$ matching covers at least $T-k$.
Otherwise the unmatched vertices of a maximum blue matching would
have mass at least $d$, forming a blue-independent set and requiring
at least $d^2/2-o(1)$ missing pairs, contrary to $c\le9d^2/50$.
Choose $T-k$ such endpoints and add them to the target. Their $DD$
mate edges have label 4, since unmatched vertices of $H$ are
independent in $H$. Thus the entire target has a blue $CC$ perfect
matching, with $D$ birth 3 on the first part and 4 on the rest.
No random pairing or target repair is necessary.

In the second case only the last $T-k$ target $D$ vertices can
create new label-3 $DD$ contacts. Each matched edge of $H$ has at
most $T-k+o(1)$ total $H$ contacts to this unmatched target: two
contacts at distinct unmatched endpoints would augment the maximum
matching by one edge. Hence the new $H$ contacts number at most
\[
 \frac{k(T-k)}2\le\frac{T^2}{8}.
\]
Any other eligible label-3 $DD$ contact is charged to a missing $CC$
mate edge. Label-2 $DD$ contacts also have missing $CC$ mates, and
these two label categories are disjoint. Their combined allowance
is therefore at most $c_V$, not twice $c_V$. Contacts to noneligible $D$
are bounded separately by $uT$.

\subsection{Counting the new matching and allocating missing edges}
Rebuild a separate neutral core on the eligible complement of the
target, which has mass exactly $d$. Let its size be $s$. Use its
neutral replacement, the $CC$ and $DD$ edges just constructed on the
target, and all unchanged original matching edges elsewhere. The
chosen sets are disjoint, so this is an $M$-edge matching; call its
normalized critical count $C_D$. Comparing
the target matching to this core gives
\begin{align}
 C_D\le{}&\overline R(s)-\kappa h_3+(z-y)(d-s)
       +T(q-2s)+uT-\tfrac38T^2 \notag\\
 &+j+(1+T/r)a_V+2c_V+e_{12}+e_{23}
       +(2T/r)h_3+o(1).\label{eq:full-raw}
\end{align}
Here target $D$--$C$ contacts cost at most $Tq$, demoted $C$ removes
$2Ts+T^2/2$ blue contacts, and the preceding matching argument
returns at most $T^2/8$ label-3 $DD$ contacts. The $X_1$ and good
$PQ$ half bounds give $e_{12},e_{23}$; bad pairs cost $2Th_3/r$.
The outside-$B$ allowance $(T/r)a_V$ uses missing $AD$ into the
initial retained $D$, all of which are eligible.

The missing-edge terms can be allocated more precisely. Write $a_J$ for missing $AD$
into complement $D$, and $c_J$ for missing $CC$ entirely inside the
complement. The raw $+a_V$ in \eqref{eq:full-raw} is actually supported
on target $D$ columns, disjoint from $a_J$. Both raw $c$ charges are
supported on pairs incident to target indices, disjoint from $c_J$.
The two $c$ charges may overlap each other, so retain coefficient 2
on their common resource.

Let $v=h/d$ and set
\[
 P_0=\frac{10}{9}(53/10-v),\qquad
 P(T)=P_0+\frac{20T}{9d}.
\]
The packing derivative, including \eqref{eq:transport}, is bounded by
\[
 (6d-x-z+3y)_++z-y+2T
 =\max(4d-h+2y,z-y)+2T\le\frac9{10}dP(T).
\]
The last inequality uses $y\le13d/20$, $z\le3d$, and $v\le5/4$.
The balanced case of \eqref{eq:split-packing} gives
$s^2\ge d^2-2(a_J+c_J)-o(1)$ and $s\ge4d/5-o(1)$.
Dividing $d^2-s^2$ by $d+s$ therefore gives
$d-s\le10(a_J+c_J)/(9d)+o(1)$.
Since $P(T)\ge9/2>2$, disjoint allocation proves
\[
 P(T)a_J+a_{\rm target}\le P(T)a_V,\qquad
 P(T)c_J+2c_{\rm incident}\le P(T)c_V.
\]
Thus after replacing $s$ by $d$, the two eligible defect coefficients
are only $P(T)+T/r$ and $P(T)$.

\subsection{Accounting for the noneligible pairs}
Normalize lengths by $d$ and defects by $d^2$. Write
$v=h/d$, $\rho=r/d$, $\sigma=u/d$, and $l=T/d=v-\sigma$.
The main target polynomial is
\[
 f(l)=l(2v-1)-\frac{11}{8}l^2,
 \qquad \frac{df}{d\sigma}=1-2v+\frac{11}{4}l\le31/16.
\]
The eligible coefficients $P_0+20l/9+l/\rho$ and $P_0+20l/9$
both decrease with $\sigma$. Their minimum is at least $P_0\ge9/2$.
Increasing $\sigma$ removes at least $\rho\,d\sigma$ eligible
missing-edge resource; its count cost is at least $18/5$ per unit.
All target $h_3$ coefficients also decrease. The resource envelope
therefore has derivative at most
\[
 31/16-18/5=-133/80<0.
\]
This holds at resource-allocation kinks by comparing optimal
allocations at two nearby values of $\sigma$. Consequently the
actual count is bounded by the formula evaluated at $u=0$, $T=h$.
This is a comparison of count bounds; the actual construction still
uses $T=h-u$.

Put $P_h=\frac{10}{9}(53/10+h/d)$. After discarding favorable cross
terms on the stated domain, the resulting inequality is
\begin{equation}\label{eq:full-target}
 \begin{split}
 C_D\le{}&B-b^2+d(x+z-3y)-3d^2-dh+\tfrac58h^2\\
 &+(P_h+h/r)a+P_hc+j+e_{12}+\tfrac38e_{23}
       +(2h/r-\tfrac58)h_3+o(1).
 \end{split}
\end{equation}
The certificate in Section~\ref{sec:certificates} uses these
coefficients. The allocation above is essential: the target and
complementary packing use disjoint parts of the same missing-edge
count.

\subsection{\texorpdfstring{Using $C$ vertices with several retained blue neighbors}{Using C vertices with several retained blue neighbors}}
To bound contacts with omitted $B$ vertices, call an original $CD$ index
rich if its $C$ vertex has at least four blue neighbors in the initial
retained $C$ set, and write $g$ for the rich mass. If an omitted
$A_0B_0$ has two blue $A_0D$ links to rich indices, then
$B_0D_*=4$ for every eligible $D_*$. To see this, insert $C_*D_*$
into the initial core. Choose a distinct rich neighbor of $A_0$ and
insert $A_0B_0$ through it, retaining the target slot. Four blue
neighbors suffice to avoid the removed vertex and the target's mate.
Re-pair the resulting $B$ clique through $B_0$ and the old mate $B_i$
of the target's $A_i$. The switch
$B_0B_i(4),A_iD_*(1)\to B_0D_*(\le3),A_iB_i(2)$
would reduce primary weight, a contradiction.
A row with only one rich neighbor has at most one exceptional target
contact. Charging zero- and one-neighbor rows to their missing rich
$AD$ links bounds the outside-$B$ term by $(T/g)a_{\rm out}+o(1)$.

If the nonrich mass is $b_C$, with $b_0$ of it initially retained,
then $c\ge rb_C-b_0^2/2-o(1)$. The bound $c\le9d^2/50$ first
implies $b_C<r+o(1)$, and then
\[
 b_C\le r-\sqrt{r^2-2c}+o(1)\le\frac{5c}{4r}+o(1),
 \qquad g\ge q-9d/32-o(1).
\]
The last estimate uses $r\ge4d/5$. The resource $a_{\rm out}$ uses
$A$ rows outside the initial core, whereas $a_U$ uses initial rows;
these resources are disjoint. Thus the preceding noneligible-pair
argument remains valid, with outside coefficient $T/g$.
More precisely, before substituting $r\ge4d/5$, the same argument
gives $g\ge q-9d^2/(40r)-o(1)$. On a box with
$v=h/d\in[v_0,v_1]$ and $r/d\ge\rho_0$, the $a$ coefficient in
\eqref{eq:full-target} can consequently be replaced by
\[
 A_D=\frac{10}{9}(53/10+v_1)
       +\frac{v_1}{1+v_1-9/(40\rho_0)},
 \qquad \rho_0\le r/d.
\]
Also retain the exact deficit term
$-(1-y/z)h_3+2hh_3/r$, rather than its constant envelope.
These coefficients and the unrounded $h_3$ term are the ones used
for this orientation in Section~\ref{sec:certificates}.

\section{Auxiliary matchings through good label-3 pairs}\label{sec:auxiliary-matchings}
This section concerns the orientation $d\ge q$. We construct a
bipartite matching that uses both blue $AD$ edges and certain edges
from $A$ to the $P$ endpoints of good label-3 pairs. Either this
matching has a prescribed size, giving a direct comparison, or its
minimum vertex cover yields another counting inequality. Put
$\kappa=1-y/z$ and $I_3=z^2/2-C_{33}\ge0$. The original, core, and reservoir
counts all retain an additional $-I_3$. The original and core matchings
leave the original label-3 edges unchanged; the joint reservoir may
rematch exceptional pairs, but their births only decrease, so the
original internal-count deficit is still available. Let $Z=z-h_3/r+o(1)$ be a chosen
mass of good pairs, discarding surplus good pairs when necessary.
We use the global internal estimate $E_{PP}\le I_3+o(1)$ proved in
\eqref{eq:PP-deficit}, and the retained-$C$ resource
\eqref{eq:TB-core}.

Call an original $A$ strong if it has at least two blue neighbors
among the initial retained $D$. Their mass is at least $d-a/r-o(1)$.
Any two strong rows can be placed in distinct $AD$ slots; keeping
the original $CC$ links gives an actual neutral core containing both
of their $B$ endpoints.
Build a bipartite graph from all $A$ to the retained $D$ and good $P$.
Allow every blue $AD$ edge; allow $AP$ precisely when $A$ is strong,
$AP=1$, and its corresponding $AQ=2$. Start with the actual initial
$AD$ matching and augment. Every initially covered $A$ and every retained
$D$ stays covered. A matching with $r+t$ edges consists of $r$ new
$AD$ links and $t$ compatible $AP$ links.

Keep the original blue $CC$ matching. Pair the new core's $B$ vertices
at label 4, and match the selected $B$ to the corresponding good $Q$
at label 4. The latter endpoints have exact outward label 4. Every new
core $A$ is insertable into the initial core, so its $B$ satisfies
$PB\ge3$ and $QB=4$ against the original good orientation. No core
vertices have been deleted.

Any two vertices in the union of new-core and selected $B$ can coexist
in a neutral core. Within either group this is established as before.
For a cross pair, insert the strong selected $A$ while avoiding the
other vertex's $D$ slot. Consequently every subset of this union has
nonnegative label-3 deficit, up to $o(1)$. The union contains every
initial $B$. If $h_{\rm new}$ and $h_{\rm sel}$ are the new-core and
selected deficits, then
\[
 h_{\rm new}+h_{\rm sel}\ge h_3-o(1).
\]
The selected $B$ gain is exactly $tz-h_{\rm sel}$. Thus
$-\kappa h_{\rm new}-h_{\rm sel}\le-\kappa h_3+o(1)$.

Write $R(r)$ for the right side of \eqref{eq:rawcore} without its
$-\kappa h_3$, and with $-I_3$ retained. The contact comparison gives
\begin{align}
 C_{AP}\le{}&R(r)+t(2z+d+2q-6r)-2t^2
 +E_{AA}+j+a+e_{12}+e_{13}+e_{23}+I_3\notag\\
 &+\frac{3t}{r}a+(t/r-\kappa)h_3+o(1).
 \label{eq:jointAP}
\end{align}
Here compatibility $AP=1,AQ=2$ is useful in the omitted $CD$ pairs:
$PD=1$ forces $BC=4$, and $PC=1$ forces $BD=4$, by replacing the
three original $AB,CD,PQ$ edges. Hence their total contribution is at
most $2t(q-r)+e_{23}$, with no missing-$CC$ charge. Selected $PP$
losses use $E_{PP}\le I_3$. The $X_1$ half bounds supply $e_{12}+e_{13}$;
the remaining bad-pair allowance is $th_3/r$. These give
\eqref{eq:jointAP} with all contacts outside the matching controlled
by the exact outward caps.

\subsection{The saturated alternative}
Set $H=d-r$ and $\tau=(H-a/r)_+$. If the joint matching reaches $\tau$,
stop an augmentation sequence there. Concavity of
$f(t)=t(2z+d+2q-6r)-2t^2$ gives
\[
 f(\tau)\le f(H)+\frac{a}{r}(3d-2q+2r-2z)_+.
\]
This includes $\tau=0$, when the unchanged core is used. Thus
\eqref{eq:jointAP} yields the global cap inequality
\begin{align}
 C_{AP}\le{}&R(r)+f_A+E_{AA}+j+e_{12}+e_{13}+e_{23}+I_3
       +A_{AP}a+(H/r-\kappa)h_3+o(1),\notag\\
 f_A={}&(d-r)(2z-d+2q-4r),\notag\\
 A_{AP}={}&1+3H/r+\frac1r(3d-2q+2r-2z)_+.
 \label{eq:APcap}
\end{align}
There is no loss from rebuilding a smaller core.

\subsection{The deficient alternative}
Otherwise take a minimum vertex cover $A_0,D_0,P_0$ of the joint
bipartite graph, of total mass $r+t<r+\tau$. Put $k=r-|D_0|$.
Write $\eta=a/r$ and note $0\le k\le r$. If $k>\eta$, the empty
$AD$ rectangle and $t<H-\eta$ would give
\[
 a\ge(d-|A_0|)k\ge(d-t-k)k>(r+\eta-k)k
   =r\eta+(k-\eta)(r-k)\ge a,
\]
a contradiction. Therefore $k\le\eta$.
Thus $A_0\cup P_0$ covers the ordinary compatible $AP$ graph with
size $t+k<H$. If $W$ is the label-2 density between all $A$ and good
$P$, its nonedge rectangle implies
\begin{equation}\label{eq:APcover}
 W+e_{23}+\frac{Z}{r}a\ge rZ-H(d-Z)_+.
\end{equation}
The last allowance accounts for the nonstrong rows. The two-neighbor
lemma gives exactly the $Za/r$ allowance used here.

Let $v$ be the additional $P$ mass covered by a maximum blue matching
on retained $C$ and good $P$, starting from the original $CC$ matching.
Write $U_{PC},U_{PP}$ for its ambient blue densities, and $c_*$ for
missing blue pairs within retained $C$. On $v<r$, $Z\ge r+v$,
\begin{equation}\label{eq:jointPCPP}
 (r-v)\{U_{PC}+2(1-r/Z)U_{PP}-vZ\}\le4Zc_*+o(1).
\end{equation}
To prove this, take a maximum $PP$ matching covering mass $p\le v$,
then a maximum $PC$ matching of size $k$ after deleting those $P$.
The remaining $C$ graph and the matching bound $e(G)\le\nu(G)|V(G)|$
give $p+k\le v+4c_* /(r-v)+o(1)$. Also
$U_{PC}\le rp+k(Z-p)$ and $U_{PP}\le pZ/2+o(1)$.
Substitution gives \eqref{eq:jointPCPP}. All matchings used in this
argument are disjoint on their prescribed vertices.

For a second actual comparison, assign $r$ distinct good $PQ$ pairs
uniformly to the actual $AD$ links, and perform
$AD(1),PQ(3)\to AQ(2),DP(2)$ whenever compatible. Its expected failed
mass is at most $e_{23}/Z$: $PD=1$ would contradict primary minimality
when $AQ\le2$, and the other failures are old cross deficits. Reverting
a failed group raises only its $P,Q$ births from 2 to 3. The half
bounds charge at most $2x+2y+r$ label-2 contacts per failed pair.
The resulting actual matching therefore satisfies
\begin{align}
 C_{AD}-C_r\le{}&r(4y-d)-\frac rZ W+\frac rZ U_{PC}
       +\left(\frac rZ\right)^2(U_{PP}+I_3)\notag\\
 &+a+\frac{2x+2y+3r}{Z}e_{23}+o(1).
 \label{eq:ADcomparison}
\end{align}
In the formal count, core blue gains are $5r^2/2$, the retained
$PC,PD$ losses total $2r^2$, and selected $PP$ losses give $r^2/2$.
The $QA$ loss against all $A$ is $rd$; promotions against $X_1$ cost
at most $4ry$. This explains the main term and the three blue-density
corrections in \eqref{eq:ADcomparison}.

For the exact certificate, further retained domains are
$Z\ge3r/2$, $d\le23Z/20$, and $r\ge7q/8$; their exceptional regions
are excluded in Section~\ref{sec:certificates}. Choose
$0<\alpha\le1/2$ for each ratio box. If $v\ge\alpha r$, stop the
blue augmentation at $\alpha r$ and use the $CP$ comparison \eqref{eq:CPcomparison}, whose actual matching
and edge count are given in Section~\ref{sec:auxiliary-counts}.
If $v\le\alpha r$, combine \eqref{eq:APcover},
\eqref{eq:jointPCPP}, \eqref{eq:ADcomparison}, and
Lemma~\ref{lem:joint-packing-resource}.
Since $r/Z\le2/3$, the blue-density contribution is at most
$\alpha r^2+4c_* /(1-\alpha)$. The cover error obeys
\[
 \frac rZ H(d-Z)_+\le\frac3{20}r(d-r),
\]
since $d/Z\le23/20$. The jointly maximal core gives, on a box with
$r/q\in[\rho_0,\rho_1]$ and $h/q\in[v_0,v_1]$, the coefficients
\[
 K_C=\frac{4}{(1-\alpha)(5-4/\rho_0)},\qquad
 \beta_0=\frac1{1+v_0}.
\]
The small-$v$ count has main polynomial
\[
 f_R+r(4y-d-r)+\frac3{20}r(d-r)+\alpha r^2-K_CK,
 \qquad K=(q^2-r^2)/2,
\]
and coefficients at most $2+\beta_0K_C$ on $a$, $K_C$ on $c$,
$57/8$ on $e_{23}$, and $-5/8$ on $h_3$. To see the cross-deficit
constant explicitly, \eqref{eq:APcover} contributes $r/Z$ and
\eqref{eq:ADcomparison} contributes $(2x+2y+3r)/Z$; adding the
core coefficient $y/z-1$ gives at most $57/8$ on the retained
domains. All other unused terms are nonpositive. These are the
quadratic inequalities used in Section~\ref{sec:certificates}.

\subsection{Edge counts for the two auxiliary comparisons}\label{sec:auxiliary-counts}
We now construct and count the two matchings used in
Section~\ref{sec:auxiliary-matchings}. The first extends a blue
matching from retained $C$ to good $P$ vertices; the second replaces
an $AD$ edge together with a good $PQ$ edge. Both use the label
restriction \eqref{eq:Q-no-blue-X2}.

For the $CP$ construction, retain all actual $AD$ and $BB$ core edges.
Start with its blue $CC$ matching in the blue graph on retained $C$
and all good $P$, then augment to a maximum matching. Every retained
$C$ remains covered. If its additionally covered $P$ mass is $v$,
the blue matching covers $r+v$ vertices. Replace the old $CC$ edges
and these $vM$ original $PQ$ edges by this blue matching and an
internal label-4 matching on their $Q$ mates. The finite integer
$vM$ is even, since $rM$ and $rM+vM$ are even. All unselected $PQ$
edges remain. Edge counts agree:
$(r+v)M/2+vM/2=rM/2+vM$. Primary weight also agrees, since the new
$QQ$ edges have total weight $2vM$, the same as the removed label-3
edges. Thus this is an actual primary-neutral matching with the
same covered vertices; in particular it has no outward critical edges.

In the $CP$ construction only selected $P$ births decrease from 3
to 1 and their $Q$ mates increase from 3 to 4. Retained $A,C,D$
give net change at most $-2rv$ plus their portion of $e_{23}$:
the three $P$ losses total $3rv$ up to this deficit, and only the
$Q$--$C$ label-3 gain, at most $rv$, can offset them.
An insertable omitted $AB$ pair has $QB=4$ and $PB\ge3$ and costs
only its cross deficit. Noninsertable rows have mass at most $a/r$,
so they cost at most $2va/r$. An eligible omitted $CD$ pair costs
at most $v$; noneligible pairs have mass at most $(a+c)/r$ and
cost at most one further contact each. These terms total
$v(q-r)+v(a+c)/r$.

Inside $X_3$, selected $Q$ can gain at most $vZ$ contacts with good
$P$ and $2v(z-Z)$ with exceptional endpoints. Selected $P$ loses at
least $v^2/2-I_3$ internal contacts, using $E_{PP}\le I_3$.
Thus this part is at most
$vz-v^2/2+I_3+v(z-Z)$.
The $X_1$ contribution is at most $e_{13}$ by comparing its old
half bound with the at most two contacts from each selected $Q$.
All uses of $e_{23}$ here are on disjoint old pair rectangles.
Their sum gives
\begin{equation}\label{eq:CPcomparison}
 C_{CP}-C_r\le v(z+q-3r)-v^2/2+e_{13}+e_{23}+I_3
       +(v/r)h_3+(3v/r)a+(v/r)c+o(1).
\end{equation}

For $AD/PQ$, let $\pi=r/Z$ and first perform the formal birth change
on every assigned group, before repairing incompatible assignments.
Only retained $A,D$ promote from 1 to 2; selected $P,Q$ demote
from 3 to 2. Promotions cost at most $4ry$ against $X_1$ and
$5r^2/2$ inside the retained core: the latter consists of $AA,AC,AD$.
The expected $PA(2)$ loss is $\pi W$. The $PC(2),PD(2)$ losses
are at least $2r^2-\pi U_{PC}$, except for their cross deficits and
blue $PD$ edges. A blue $PD$ edge forces its current $AD$ partner
$A$ to have $AQ>2$, since otherwise $AD(1),PQ(3)$ could be replaced
at smaller primary cost. These failures are charged to the same
$AB$--$PQ$ cross deficit used below.

The $QA(2)$ loss is at least $rd-a$ up to its cross deficit: the
preliminary exclusion rules out blue $QA$, every insertable row
has $QB=4,PB\ge3$, and noninsertable rows have mass at most $a/r$.
The combined two uses of the $AB$ cross deficit and the one use
of the $CD$ cross deficit cost at most $2\pi e_{23}$.
Selected $PP(2)$ loses at least
$r^2/2-\pi^2(U_{PP}+I_3)+o(1)$ in expectation. All other contact
changes are nonpositive. Summation gives the formal bound
\[
 r(4y-d)-\pi W+\pi U_{PC}+\pi^2(U_{PP}+I_3)
       +a+2\pi e_{23}+o(1).
\]

The expected failed assignment mass is at most $e_{23}/Z$.
Restoring a failed group decreases its $A,D$ births and raises only
its $P,Q$ births from 2 to 3. The latter creates only label-2
contacts. The old per-pair half bounds give at most $2x+2y$
contacts to $X_1\cup X_2$, and good-$Q$ low-label exclusion leaves
at most $r$ further contacts to selected $P$ endpoints.
Thus repair costs at most $(2x+2y+r)e_{23}/Z$, proving the stated
coefficient $(2x+2y+3r)/Z$. Every repaired assignment is an actual
primary-neutral matching. The formal assignment is also outward-safe:
$A,D$ never exceed their original birth 2, and $P,Q$ only demote.
Consequently no error depends on the number of uncovered vertices.

\section{Enlarging the retained sets by re-pairing}
\label{sec:swapped-reservoir}
We work in the case $d\ge q$. The purpose of this section is to
enlarge the sets of $C$ and $D$ vertices available for the reservoir
matching. The enlargement must preserve the label restrictions that
make changes of matching safe at uncovered vertices.

Index the original $CD$ matching edges as $C_iD_i$. An index is
\emph{retained} if its pair belongs to the neutral core, and
\emph{omitted} otherwise. For a retained index $i$, write $A_i$ for
the vertex joined to $D_i$ by the core's blue $AD$ matching. The
retained and omitted index sets have masses $r$ and
$\delta=q-r$, respectively. Put $H=h_3$, and define
\[
 B_0=B-b^2,\qquad
 F(R)=4qR-\frac{23}{8}R^2-Rz+2Ry-q^2.
\]
Here $b=|d-q|/2$ is the imbalance parameter; $b_3$ below denotes
the mass of exceptional label-3 pairs. The comparisons in this
section are conditional on
\begin{equation}\label{eq:swap-domains}
 r\ge7q/8,\quad q\le2w,\quad z\le3q,\quad r+z\le6w,
 \quad Z=z-H/r\ge3r/2.
\end{equation}
Section~\ref{sec:certificates} proves that the complementary cases
already satisfy the asserted upper bound, using comparisons that do
not assume these conditions. All statements here concern finite
matchings. Harmless parity adjustments and the bounded-degree discarded blue edges cost
$O(M)$, with constants uniform in $N\ge2M$.

Let $C_{\rm ret}$ and $C_{\rm out}$ denote the retained and omitted
$C$ sets. Write
\[
 U=\operatorname{blue}(C_{\rm ret},C_{\rm out}),
\]
where $\operatorname{blue}(U_1,U_2)$ denotes the number of blue edges
between the indicated disjoint sets, divided by $M^2$. Joint
maximality of the core gives
\begin{equation}\label{eq:swap-U}
 U\le\frac rd a+L(c-K+\beta a)+o(1),\qquad
 L=\frac{4(q-r)}{5r-4q},\quad K=\frac{q^2-r^2}{2},\quad
 \beta=\frac qd.
\end{equation}
This follows from Lemma~\ref{lem:joint-packing-resource} by dropping
its favorable $-a^2/(2d^2)$ term. The complete bracket is nonnegative.
The following arguments keep $U$ explicit until the final optimization.

\subsection{A comparison with specified unmatched mass}
Choose a maximum label-3 matching from the initial retained $C$ to
the original label-4 vertices $X_4$. Its even target mass $t$ satisfies
\[
 t\ge r-e_{24}/(2w)-o(1).
\]
On the corresponding target $D$ vertices together with all endpoints
of the exceptional old label-3 pairs, start with the exceptional
matching edges and augment to a maximum matching of labels at most
3. Every exceptional endpoint remains covered. Let $s$ be the mass
of target $D$ vertices covered by this low-label matching; its
unmatched set has mass $t-s$ and is contained in $D$. Pair that set
at label 4. Put $\sigma=s/r\in[0,1]$.

The reservoir counts bound possible gains by counting eligible
pairs of vertices. Some of those pairs cannot actually produce a
gain. For a covered target index $i$ and an omitted index $o$,
record the following two failures:
\begin{enumerate}
\item $C_iC_o$ is nonblue but does not have label 2;
\item $C_iC_o$ is nonblue and $D_iD_o$ does not have label 2.
\end{enumerate}
Let $\xi$ be the sum of their counts divided by $M^2$. A pair
satisfying both conditions contributes twice, because it removes
one possible gain from each of two separate edge counts.
Also let
\[
 \zeta=\frac1{M^2}\#\{(i,o):i\in S,\ C_iD_o\ge3\}
       +\frac1{M^2}\#\{(i,o):i\in S,\ D_iC_o\ge3\},
 \qquad V=\xi+\zeta,
\]
where $S$ is the set of covered target-$D$ indices, and an expression
such as $C_iD_o\ge3$ abbreviates $\lambda(C_iD_o)\ge3$. These
failures remove possible direct $CD$ gains: $C_i$ has birth three,
and $D_i$ has birth at most three, while omitted vertices retain
birth two. The corrections $\xi$ and $\zeta$ apply to disjoint types
of edges, namely $CC,DD$ and $CD,DC$, respectively. The discarded
blue $CD$ incidences contribute only $O(M)$.

\begin{lemma}\label{lem:profile-reservoir}
Some actual matching satisfies
\begin{align}
 C_I\le{}&B_0+F(r)-\frac12(s-r/2)^2+(2-\sigma)H-V\notag\\
 &+\left(2+\frac{2\delta}{d}\right)a+c-E_{AA}+U
 +4e_{24}-e_{13}-e_{14}-I_3+o(1).
 \label{eq:profile-reservoir}
\end{align}
\end{lemma}
\begin{proof}
Let $b_3\le H/r+o(1)$ be the exceptional pair mass. The low-label
matching covers $s+2b_3$ vertices. The three-edge augmentation
obstruction therefore bounds the combined internal $DD(3)$ and
$D$--exceptional label-3 gains by $(t-s)(s/2+b_3)+o(1)$.
The remaining outside-target label-3 gains with blue $CC$ mates cost
at most $(t-s)(r-t)+U$. Nonblue-mate gains share the single $DD$
missing-edge allowance, as in the disjoint reservoir argument.

The direct $CD$ gain is at most $2tq-t^2$. The top losses to retained
$C$ and good $P$ are at least $tr-e_{24}$ and
$t(z-b_3)-e_{34}$. The $X_1$ comparison costs at most
$2ty+e_{12}$; good-$P$ failures cost at most $e_{23}$.
After separating the missing-edge terms, the target-dependent
polynomial is
\[
 G(t)=t(2q-r-z+b_3+2y)-t^2
       +(t-s)(r-t+s/2+b_3).
\]
Keeping $s,b_3$ fixed, its derivative is
\[
 G'(t)=2q-z+2b_3+2y-4t+3s/2\ge-2r-z.
\]
Replacing $t$ by $r$ consequently costs at most
$(2r+z)e_{24}/(2w)\le4e_{24}$.
At $t=r$, the last term together with the good-$P$ loss is
\[
 \frac{r^2}{8}-\frac12(s-r/2)^2+(2r-s)b_3.
\]
Use $(2r-s)b_3\le(2-\sigma)H+o(1)$.

The direct $A,B$ allowances are
$2a+j+(t/r)a$. Both positive $CC$ charges exclude pairs entirely
outside the initial retained $C$, whose missing density is at least
$\delta^2/2-a\delta/d-o(1)$. Add the initial matching count and
subtract the two corrections defining $V$. The $e_{12},e_{23},e_{34}$ terms
cancel, the $a$ coefficient is at most $2+2\delta/d$, and the main
polynomial becomes $F(r)$. This proves the claim.
\end{proof}

\subsection{Two ways to re-pair a retained and an omitted pair}
On the covered target indices and omitted indices permit either of the
links
\begin{equation}\label{eq:swap-link}
\begin{array}{c|c|c}
 &\text{required contacts}&\text{replacement label-two pairs}\\\hline
\text{straight}&C_iC_o=D_iD_o=2,\quad A_iC_o=1&C_iC_o,\ D_iD_o\\
\text{crossed}&C_iD_o=D_iC_o=2,\quad A_iD_o=1&C_iD_o,\ D_iC_o.
\end{array}
\end{equation}
A pair lacking a straight link is charged to $\xi$, $U$, or a missing
$AC$ contact. A pair lacking a crossed link is charged to $\zeta$,
a missing $AD$ contact, or a discarded blue $CD$ incidence. A pair
lacking both must be charged in both lists. Thus the density of
missing links in their union is at most
$(V+U+a+j)/2+o(1)$. The rectangular vertex-cover bound gives a
matching of $kM+O(1)$ links with
\begin{equation}\label{eq:swap-coverage}
 k\ge\min(s,\delta)-\frac{V+U+a+j}{2\max(s,\delta)}-o(1).
\end{equation}
If both sides have zero mass, take $k=0$. When $s\ge\delta>0$,
this reduces to $k\ge\delta-(V+U+a+j)/(2s)-o(1)$. The same
inequality also permits enlargement when $s<\delta$.
For each link use one available orientation. The disjoint label-two
replacements preserve the entire formal weight vector, every original
vertex birth, the old critical count, and all cross-class deficits.
For a straight link add $D_o$ to the eligible $C$ pool and $C_o$ to
the eligible $D$ pool; for a crossed link add $C_o$ to the $C$ pool
and $D_o$ to the $D$ pool. Denote the resulting pools by $C^*$ and $D^*$. Both contain their
original retained sets and have mass $R=r+k$. The replacement
label-2 pairs match the two pools.

\begin{lemma}\label{lem:swap-caps}
Every vertex of $D^*$ has exact outward and top label 4, and label 4
to every good $Q$. Every vertex of $C^*$ has outward and top labels
at least 3, and labels at least 3 to every good $Q$.
\end{lemma}
\begin{proof}
The assertions for initially retained vertices were already proved.
For a straight selected pair, the actual core replacement
\[
 A_iD_i(1),C_oD_o(2)\longrightarrow A_iC_o(1),D_iD_o(2)
\]
is primary-neutral and preserves all initial $CC$ and $BB$ links.
It places $C_o$ in an $AD$ role. The usual switches with a $BB(4)$
edge prove its outward, top, and good-$Q$ label-4 caps.

For $D_o$, the link $C_oC_i=2$ proves the outward cap by mate release.
If $D_ou\le2$ for an originally uncovered $u$, replacing
$C_oD_o(2)$ by $D_ou(2)$ would preserve primary weight and leave
$C_o$ uncovered, contradicting the retained $C_i$ cap. A label-1
edge is already a primary improvement.
For the top cap, let $C_iC_j(1)$ be its retained $CC$ link, let
$A_jD_j(1)$ be the corresponding $AD$ link, and pair the old mate
$B_j$ of $A_j$ with another initial $B'$ at label 4. A putative
$D_oT\le2$ permits
\[
 \begin{split}
 &B_jB'(4),C_iC_j(1),A_jD_j(1),C_oD_o(2),TT'(4)\\
 &\qquad\longrightarrow
 D_oT(\le2),C_oC_i(2),C_jD_j(2),A_jB_j(2),B'T'(\le4),
 \end{split}
\]
reducing primary cost from 9 to at most 8. For a good pair $PQ$,
replace $TT'(4)$ by $PQ(3)$ and choose $B'$ with $PB'=3$.
The same switch would reduce cost from 7 to at most 6 if $D_oQ\le2$.
The fixed threshold of four neighbors makes all choices disjoint.
\end{proof}

\paragraph{Explicit caps for a crossed link.}
Assume $C_iD_o=D_iC_o=2$ and $A_iD_o=1$, where
$A_iD_i=1$ belongs to the old neutral core and $A_iB_i=2$ was
an original red pair. The primary-neutral replacement
\[
 A_iD_i(1),C_oD_o(2)\longrightarrow A_iD_o(1),D_iC_o(2)
\]
keeps all old $CC$ and $BB$ core edges. Thus $D_o$ becomes an $AD$
endpoint in an actual primary-minimal matching, and $C_o$ has
remaining birth two.

The following switches prove that $D_o$ has label four to an
originally uncovered vertex $u$, an old top vertex $T$, and every
good $Q$, respectively. Choose the auxiliary $B'$ distinct from
$B_i$; in the last line choose it among the retained label-three
neighbors of $P$:
\[
\begin{aligned}
 B_iB'(4),A_iD_o(1)
   &\longrightarrow A_iB_i(2),D_ou(\le3),\\
 B_iB'(4),A_iD_o(1),TT'(4)
   &\longrightarrow A_iB_i(2),D_oT(\le3),B'T'(\le4),\\
 B_iB'(4),A_iD_o(1),PQ(3)
   &\longrightarrow A_iB_i(2),D_oQ(\le3),PB'(3).
\end{aligned}
\]
Their primary costs decrease from $4,8,6$ to at most $3,7,5$.
The first switch leaves $B'$ uncovered instead of $u$.

For $C_o$, use the original matching and $A_iD_i=1$. A putative
outward or top label at most two gives
\[
\begin{aligned}
 A_iB_i(2),C_iD_i(2),C_oD_o(2)
   &\longrightarrow A_iD_i(1),C_iD_o(2),C_ou(\le2),\\
 A_iB_i(2),C_iD_i(2),C_oD_o(2),TT'(4)
   &\longrightarrow A_iD_i(1),C_iD_o(2),C_oT(\le2),B_iT'(\le4).
\end{aligned}
\]
The costs decrease from $3,7$ to at most $2,6$. For the good-$Q$
cap, let $C_iC_j=1$ be the old core edge and let $A_jD_j=1$ be the
core link at its other endpoint. Choose a core $B'$ with $PB'=3$
and re-pair $B_jB'$ at label four. Then
\[
\begin{split}
 &B_jB'(4),C_iC_j(1),A_jD_j(1),C_oD_o(2),PQ(3)\\
 &\quad\longrightarrow
 C_oQ(\le2),D_oC_i(2),C_jD_j(2),A_jB_j(2),B'P(3)
\end{split}
\]
decreases primary cost from $7$ to at most $6$.
The fixed good-pair threshold supplies disjoint auxiliary choices.
These switches prove all the claimed label restrictions for the
crossed orientation. Each restriction follows from the existence of
the stated edges and the minimality of the initial matching.

An original $B$ vertex whose mate $A_0$ has two blue neighbors among the initial
retained $D$ sees every $D^*$ vertex at label 4, except for $O(M)$
own-slot incidences. For a selected new $D$ endpoint, first make its single
core exchange in the preceding proof, then insert $A_0$ at a different
original $D$ slot. The usual $BB(4),AD(1)$ switch applies. These are
individual witnesses; the inserted rows need not all coexist in one
core. The remaining weak rows have mass at most $a/r+o(1)$.

\subsection{The enlarged reservoir count}
\begin{lemma}\label{lem:extended-reservoir}
For every $R=r+k$ supplied by \eqref{eq:swap-coverage}, there is an
actual matching satisfying
\begin{align}
 C_E\le{}&B_0+F(R)+c-E_{AA}
 +\left(1+\frac Rr+\frac{2\delta}{d}\right)a+j+2U\notag\\
 &+\frac{R}{2r}H+\frac{H^2}{2r^2}
 +\frac{35}{4}e_{24}-e_{13}-e_{14}-I_3+o(1).
 \label{eq:extended-reservoir}
\end{align}
\end{lemma}
\begin{proof}
Uniformly sample $RM$ old top vertices and match $C^*$ to them at
label 3. By Lemma~\ref{lem:swap-caps} and the unchanged original
cross half bounds, the total missing $C^*$--top label-3 density is
at most $e_{24}$. The actual target mass $t'$ therefore satisfies
$\mathbb E(R-t')\le e_{24}/(2w)+o(1)$.
Use the joint low-label matching on its $D^*$ mates and all exceptional
old label-3 endpoints. All exceptional births only decrease; every
promoted vertex has the exact outward cap proved above.

Orient all $CD$ pairs after the swaps as $C_{\rm new},D_{\rm new}$.
Their missing $A$-edge densities obey $a_{\rm new}+j_{\rm new}=a+j$.
The direct gains involving $A,B$ cost at most
$2a_{\rm new}+j_{\rm new}+(t'/r)a$.
Indeed a new $C$--$B$ label-2 edge forces its complementary $AD$
link to be missing; new $D$--$A$ and $C$--$A$ gains require missing
$AD$ and $AC$ links, respectively. The last term is the weak-row
allowance just proved. After subtracting the old $a+j$ this is at
most $(1+R/r)a+j$.

Partition the originally omitted indices into straight-selected
$O_s$, crossed-selected $O_c$, and unselected $O_0$. Only $O_s$
exchanges its old $C,D$ memberships. Let $e_{\rm out}$ count all old
blue pairs inside the omitted $C$ set, and let subscripts indicate
their support. Up to discarded $O(M)$ incidences,
\[
 c_{\rm new}=c+U_{O_s}+e_{\rm out,incident\ O_s}.
\]
Both positive missing-$CC$ charges exclude pairs entirely outside the
expanded $C$ pool, whose density is
$(q-R)^2/2-e_{{\rm out},O_0O_0}+o(1)$. The remaining disjoint $DD$
blue-mate allowance is at most
$U_{O_0}+e_{{\rm out},O_cO_0}+o(1)$. Hence, including the old $-c$,
their sum is bounded by
\[
\begin{aligned}
 c-(q-R)^2+2U_{O_s}+U_{O_0}
 &+2e_{\rm out,incident\ O_s}
 +2e_{{\rm out},O_0O_0}+e_{{\rm out},O_cO_0}\\
 &\le c-(q-R)^2+2U+2e_{\rm out}\\
 &\le c-(q-R)^2+2U+2a\delta/d+o(1).
\end{aligned}
\]
The three outside-edge supports on the first line are disjoint.
This proves that mixing the two orientations introduces no additional
resource charge. In particular, this estimate is valid when links of both
orientations are selected in the same matching.

The direct $CD$ gain is $2t'q-t'^2$. The joint internal-$DD$ and
exceptional-pair allowance is
$(R-t'/2+b_3)^2/2$, in addition to the missing-edge charges just
handled. Random top demotion loses at least $R^2-R\mathbb E(R-t')
-Re_{24}/(2w)$ contacts to $C^*$ and
$Rz-2z\mathbb E(R-t')-Re_{34}/(2w)$ to old $X_3$.
The target polynomial before these losses has derivative at least
$-R/4-b_3/2$. At $t'=R$ its exceptional contribution is
$Rb_3/2+b_3^2/2\le RH/(2r)+H^2/(2r^2)+o(1)$.
The complete $e_{24}$ coefficient is
\[
 \frac{9R/4+2z+b_3/2}{2w}-1\le\frac{35}{4},
\]
using $R\le q\le2w$, $z\le3q$, and $b_3\le z$.
The $e_{34}$ coefficient is $R/(2w)-1\le0$.
The $X_1$ half bound costs $2Ry+e_{12}$, and the good-$P$ failure
allowance is $e_{23}$; both deficits cancel their old terms.
Collecting the main terms gives $F(R)$ and proves the claim.
\end{proof}

\subsection{An optimized tangent envelope}
For $0\le\varepsilon\le1$, concavity of $F$ gives the tangent bound
\[
 F(R)\le F(q)+\frac{23}{8}\varepsilon^2q^2
 +\left[\left(\frac74-\frac{23}4\varepsilon\right)q+z-2y\right](q-R).
\]
It is the tangent at $R=(1-\varepsilon)q$. Replacing the bracket by
its positive part remains valid because $R\le q$.
If $\sigma=s/r\ge1/7$, then $s\ge\delta$, so put
\[
 J_\varepsilon=
 \frac{[(7/4-23\varepsilon/4)q+z-2y]_+}{2\sigma r}.
\]
The doubled denominator records the availability of both orientations.
Substituting \eqref{eq:swap-coverage} in the extended count yields
\begin{align}
 C_E\le{}&B_0+F(q)+\tfrac{23}{8}\varepsilon^2q^2+c-E_{AA}\notag\\
 &+\left(1+\frac qr+\frac{2\delta}{d}+J_\varepsilon\right)a
 +(1+J_\varepsilon)j+(2+J_\varepsilon)U+J_\varepsilon V\notag\\
 &+\frac q{2r}H+\frac{H^2}{2r^2}
 +\frac{35}{4}e_{24}-e_{13}-e_{14}-I_3+o(1).
 \label{eq:extended-envelope}
\end{align}
The comparison \eqref{eq:profile-reservoir} has coefficient $-1$
on $V$. Thus a convex combination eliminates the positive $V$ term
in \eqref{eq:extended-envelope} whenever the weight on
\eqref{eq:profile-reservoir} is at least $J_\varepsilon$ times the
weight on \eqref{eq:extended-envelope}. Equation~\eqref{eq:swap-U}
and the split packing inequality then control the other missing-edge
terms. On parameter intervals where this enlargement is not used,
\eqref{eq:profile-reservoir} remains available with its negative
square term.

The choice $\varepsilon=0$ gives the endpoint tangent. Choosing
$\varepsilon$ closer to the actual fractional enlargement retains
more of the concave polynomial. Every value of $\varepsilon$ gives a valid bound throughout the
stated domain; the choice only changes its strength.

\subsection{The two reservoir matchings share a cardinality constraint}
\label{sec:reservoir-rank-coupling}
The initial and enlarged reservoir constructions use related auxiliary
graphs. Comparing their maximum matching sizes yields an additional
constraint. Write $R=r+k$ for the enlarged eligible-pool mass,
$t\le r$ for the initial target mass, and $t'\le R$ for the enlarged target
mass. Let $b_3$ be the exceptional label-three pair mass. Both auxiliary
graphs include all $2b_3$ exceptional endpoints and start from their
old matching. The old maximum low-label matching covers $s$ target
$D$ vertices, and the enlarged one covers $s'$ target $D^*$ vertices.

Put $\delta_0=r-t$ and $\delta_1=R-t'$. The corresponding target
sets $I,I'$ satisfy
\[
 |I'\setminus I|/M\le k+\delta_0+o(1).
\]
Deleting the edges incident to these added vertices from the new
maximum matching leaves a matching in the old auxiliary graph.
Each deleted vertex destroys at most one matching edge. Because both
maximum matchings preserve every exceptional endpoint, this yields
\begin{equation}
 \frac{s'+2b_3}{2}\le\frac{s+2b_3}{2}+k+\delta_0+o(1),
 \qquad s'\le s+2k+2\delta_0+o(1).
 \label{eq:reservoir-rank-monotonicity}
\end{equation}
This argument compares ordinary maximum matching cardinalities; it
does not assume that the new matching contains the old matching's
edges. Starting with the exceptional pairs and augmenting guarantees
that a maximum matching preserving their covered vertices exists in
each graph.

The unmatched new target mass is $u'=t'-s'$. Before maximizing over
$u'$, the contribution of the low-label matching to the enlarged
critical-edge count is
\[
 u'\bigl(R-t'/2+b_3\bigr)-\frac{(u')^2}{2}.
\]
The unconstrained upper bound is $(R-t'/2+b_3)^2/2$. Completing the
square and using \eqref{eq:reservoir-rank-monotonicity} gives
an additional loss at least
\begin{equation}
 \frac12\left(\frac r2-s-\frac{3k}{2}-b_3
                   -2\delta_0-\frac32\delta_1\right)_+^2.
 \label{eq:reservoir-rank-loss-finite}
\end{equation}
Indeed $u'\ge t'-s-2k-2\delta_0$, and the unconstrained maximizing
value is $R-t'/2+b_3$; their difference is the expression inside the
positive part. All other terms in the enlarged count bound are
unchanged.

Condition on the old target and the selected swap links, so that
$r,s,k,\delta_0$ are fixed during the new top sampling. We have
\[
 \delta_0\le\frac{e_{24}}{2w}+o(1),\qquad
 \mathbb E\delta_1\le\frac{e_{24}}{2w}+o(1),\qquad
 b_3\le H/r+o(1).
\]
The function $x\mapsto(x_+)^2/2$ is convex. Jensen's inequality
applied to \eqref{eq:reservoir-rank-loss-finite} therefore proves that
one may subtract
\begin{equation}\label{eq:reservoir-rank-loss}
 \frac12\left(\frac r2-s-\frac{3k}{2}-\frac Hr
                         -\frac{7e_{24}}{4w}\right)_+^2
\end{equation}
from the right side of the enlarged-reservoir bound \eqref{eq:extended-reservoir}. The
coefficient $7/(4w)$ is the sum of the old-target contribution
$2/(2w)$ and the new-target contribution $(3/2)/(2w)$.
The bounds on the positive terms due to unused top vertices remain
valid, so they require no additional error term in
\eqref{eq:reservoir-rank-loss}. All errors are uniform in $N\ge2M$,
as both auxiliary graphs have only $O(M)$ vertices.

\paragraph{Quadratic forms for exact certificates.}
Let $g=r/2-s-3k/2=2r-s-3R/2$. The inequality
\[
 -\tfrac12(x_+)^2\le\tfrac12\tau^2-\tau x
 \qquad(\tau\ge0)
\]
provides useful rational quadratic bounds. Choosing $\tau=\eta r$
for any fixed rational $\eta\ge0$ adds to the right side of \eqref{eq:extended-reservoir}
\begin{equation}\label{eq:rank-tangent-r}
 \eta r(s-r/2+3k/2)+\frac{\eta^2r^2}{2}
       +\eta H+\frac{7\eta r}{4w}e_{24}.
\end{equation}
The last coefficient is at most $7\eta/2$ on $r\le2w$.
Writing the enlarged polynomial as $F(R)$, its modified part is
$F(R)+(3\eta/2)rR$. First taking the tangent at $R=q$, thus using
$\varepsilon=0$ in the preceding subsection, the two-orientation swap envelope uses
\[
 J_\eta=\frac{(7q/4+z-2y-3\eta r/2)_+}{2\sigma r},
 \qquad\sigma=s/r,
\]
and its main polynomial is
\[
 F(q)+\eta r\bigl(s-r/2+3(q-r)/2\bigr)+\eta^2r^2/2.
\]
Its $H$ coefficient increases by $\eta$, and its $e_{24}$ coefficient
increases by at most $7\eta/2$; the usual two-orientation defect
coefficients use $J_\eta$ in place of $J$.

Alternatively choose $\tau=\lambda q$ with fixed rational
$\lambda\ge0$. Using $q/r\le8/7$ and $q\le2w$, the new defect
costs are at most
\[
 \frac{8\lambda}{7}H+\frac{7\lambda}{2}e_{24}.
\]
In the envelope, the main polynomial changes by
\[
 \left(\frac{\lambda^2}{2}+\frac{3\lambda}{2}\right)q^2
       -\lambda(2-\sigma)qr,
\]
and
\[
 J_\lambda=
 \frac{((7/4-3\lambda/2)q+z-2y)_+}{2\sigma r}.
\]
These formulas introduce no new optimization coordinate: a rational
$\eta$ or $\lambda$ may be chosen separately on each ratio box.

A coarser consequence, useful when fixed coefficients on the deficits
are preferred, is the additional term
\[
 -\frac12g_+^2+\frac H2+\frac74e_{24}.
\]
To verify it, note that $g_+\le r/2$ and
$\tfrac12g_+^2-\tfrac12(g-D)_+^2\le(r/2)D$ for $D\ge0$.
Take $D=b_3+2\delta_0+3\delta_1/2$, average, and use
$r\le2w$. The certificate below uses the tangent form
\eqref{eq:rank-tangent-r}.

\paragraph{The envelope when the covered side is smaller.}
The full rectangular bound \eqref{eq:swap-coverage} gives
\[
 q-R\le(\delta-s)_++\frac{V+U+a+j}{2\max(s,\delta)}+o(1).
\]
After the rank tangent with parameter $\eta$ and the reservoir tangent
at $R=(1-\varepsilon)q$, the coefficient of $q-R$ is bounded by
\[
 \left[(7/4-23\varepsilon/4)q+z-2y-3\eta r/2\right]_+.
\]
To make this bound uniform on a parameter box, suppose
\[
 \sigma_0\le s/r\le\sigma_1,\qquad
 \rho_0\le r/q\le\rho_1,\qquad
 \zeta_0\le z/q\le\zeta_1,\qquad
 \upsilon_0\le y/q\le\upsilon_1.
\]
Put
\[
 D_{\rm box}=\max\{\sigma_0\rho_0,1-\rho_1\},\qquad
 A_{\rm box}=
 [7/4-23\varepsilon/4+\zeta_1-2\upsilon_0-3\eta\rho_0/2]_+.
\]
If $D_{\rm box}>0$, use
\begin{equation}\label{eq:partial-swap-envelope}
 J=\frac{A_{\rm box}}{2D_{\rm box}},\qquad
 E_{\rm box}=A_{\rm box}[1-(1+\sigma_0)\rho_0]_+.
\end{equation}
The resulting enlarged column has the same resource coefficients as
before, with this $J$, and the additional main term $E_{\rm box}q^2$.
Indeed the slope is at most $A_{\rm box}q$,
$\max(s,\delta)\ge D_{\rm box}q$, and
$(\delta-s)_+\le[1-(1+\sigma_0)\rho_0]_+q$.
If $D_{\rm box}=0$, give this comparison zero weight.
On a box satisfying $\sigma_0\rho_0\ge1-\rho_0$, the additional
term vanishes and the formula agrees with the envelope for complete
enlargement. Otherwise it accounts explicitly for the part of the
omitted set that the matching cannot absorb.

\section{The supply of label-4 vertices and the imbalance of the two families}
\label{sec:top-capacity}
The reservoir construction matches retained $C$ vertices to the
original label-4 vertex set, whose mass is $2w$. When that set is
smaller than the retained set, a comparison that simply replaces
the matched mass by $r$ is not applicable. We first give a bound
that treats both possible relative sizes. It will also exclude
small values of $|d-q|$ before any lower bound on that imbalance
is assumed.

Write $H=h_3$ and $B_0=B-b^2$. The following comparison applies in
either orientation and uses only $r\le q$, which every neutral core
satisfies. It assumes neither $q\le2w$ nor a lower bound on the
mass of good $P$ vertices.
Put
\[
 h_0=\min(r,2w),\qquad D_0=\max(r,2w),
\]
and define the quadratic polynomial, separately on its two capacity
regions,
\[
 g(h_0)=h_0(3q/2-r-z+2y)-7h_0^2/8+q^2/2.
\]
A maximum label-3 matching between retained $C$ and the original
label-4 vertices covers target mass
\[
 t\ge h_0-e_{24}/D_0-o(1).
\]
This is the rectangular vertex-cover bound and applies regardless of
which side is larger. The exact outward caps of retained $C,D$ were
proved independently of top capacity.

The direct reservoir count, with the matched mass $t$ left
unspecified, gives
\[
\begin{split}
 C_T-C_0\le{}&t(3q/2-r-z+2y+3H/r)-7t^2/8+q^2/2\\
 &+2c+j+(2+t/r)a+e_{12}+e_{23}+e_{24}+e_{34}+o(1).
\end{split}
\]
For $0\le t\le r\le q$, the derivative of its part independent of
$H$ is at least $-5r/4-z$. Also $3tH/r\le3H$ and $t/r\le1$.
Adding the initial count and using this bound on the number of
unmatched target vertices proves
\begin{equation}\label{eq:top-limited-raw-reservoir}
\begin{split}
 C_T\le{}&B_0+g(h_0)+3H+2a+c-E_{AA}-e_{13}-e_{14}\\
 &+\frac{5r/4+z}{D_0}e_{24}+o(1).
\end{split}
\end{equation}
No $Z\ge3r/2$ hypothesis enters this comparison.

On the domain $r,w\ge1/10$ established from the initial quadratic
certificate, the coefficient of $e_{24}$ is at most $33/8$, and in particular at most $5$.
Indeed $x\ge2r$ and $x+y+z+w=1$ imply
$5r/4+z\le1-3r/4-w$. If $r\le2w$, the ratio is at most
$33/8$ by $r,w\ge1/10$; if $r\ge2w$, it is at most $15/4$.
The core estimate \eqref{eq:rawcore} is also valid here. On $y\le3z/8$ and $y\le w$
it is enough to retain its $-5H/8$ and to bound its possibly positive
$e_{14}$ coefficient by
\[
 (r/(2w)-1)_+\le3/2,
\]
using $r\le\min(d,q)\le1/2$ and $w\ge1/10$.

Let $p,b_R,b_T$ be nonnegative weights, summing to one, for the
initial count, the core count, and
\eqref{eq:top-limited-raw-reservoir}, respectively. It suffices to impose
\[
 \frac58b_R\ge3b_T,\qquad p\ge5b_T,\qquad
 p\ge2b_T,\qquad p+b_T\ge\frac32b_R.
\]
These absorb respectively $H,e_{24}$, the positive $a,c$ terms, and
$e_{14}$; all remaining cross-defect terms are nonpositive.
Writing $m=\min(d,q)$ and $K=(m^2-r^2)/2$, the packing estimate $E\ge K-o(1)$
then yields
\[
 C\le B_0+b_Rf_R+b_Tg(h_0)-(p-2b_T)K+o(1).
\]
This is a rational quadratic expression on each of the regions
$r\le2w$ and $r\ge2w$.

\paragraph{Small imbalance.}
Apply the same comparison to $0\le h\le3m/10$, where $h=|d-q|$.
Keep the actual $CD$ mass $q$ in $g(h_0)$, but use
$m=\min(d,q)$ in the packing term $K$. There are four cases: the
two orientations, each with $r\le2w$ or $r\ge2w$. In the former
case use $h_0=r$; in the latter use $h_0=2w$. Retain the same
conservative $3e_{14}/2$ core coefficient and the same defect budgets.
Four rational positive-definite matrices certify
\[
 \gamma(4)\le433403/1000000=0.433403
 \qquad(0\le h\le3m/10).
\]
The checker explicitly requires all four orientation/capacity cases.
It assumes neither $m\le2w$ nor $h\ge3m/10$. We therefore first
dispose of the small-imbalance region. The
comparison for $q\ge d\ge2w$ below can then use $h\ge3m/10$.
This order is essential because that comparison depends on a
positive lower bound for $h/m$.

In the case $d\ge q$, the two matrices in
\path{ab-boundary-certificate.json} prove
\[
 \gamma(4)\le433/1000
 \quad\text{when }d\ge q\ge2w
\]
on the shared localized domain. Its checker verifies the defect budgets,
positive definiteness by rational $LDL^T$, and the presence of both
capacity regions. This includes both relative sizes of $r$ and
$2w$ whenever
$q\ge2w$.

\paragraph{The larger-$CD$ orientation.}
The full surplus-target construction uses no top vertices. Its
assumption $d\le2w$ is needed only when discarding the rebuilt-core
term $(s/(2w)-1)e_{14}$ and the analogous initial-core term.
Since $s,r\le d\le1/2$ and $w\ge1/10$, retain at most
$3e_{14}/2$ in each core or full-target comparison. Bound this term
before the packing replacement $s\to d$; then every derivative and
resource-allocation argument for that replacement is unchanged.
All eligibility, matching-intersection, unsafe-vertex, and rich-row
arguments are independent of top capacity. Consequently the
full-target comparison is valid on $d\ge2w$
provided that its convex-combination weights obey the additional
inequality $p\ge3(b_R+b_D)/2$, where $p,b_R,b_D$ are the weights
of the initial, core, and full-target counts. The rational
eight-variable certificate in \path{cd-boundary-certificate.json}
gives
$\gamma(4)\le0.43301$ on this region. Together with the larger-$AB$
bound $0.433$, this excludes $m\ge2w$ in both orientations;
since $r\le m$, it also excludes $r\ge2w$.

\section{Combining the matching comparisons}\label{sec:certificates}
We now prove that the preceding inequalities cover every labelled
complete graph and imply $\gamma(4)\le\Gnew$. Throughout this
section, $h=|d-q|=2b$ and $m=\min(d,q)$. Numerical bounds on
$\gamma$ include the factor $1/2$ that converts counts divided by
$M^2$ to counts divided by $\binom{2M}{2}$.

\subsection{How the quadratic certificates prove an upper bound}
For a fixed labelled graph, let $C_0,C_1,\ldots$ denote the counts,
divided by $M^2$, of the actual matchings constructed above. For
nonnegative weights $\theta_j$ summing to one,
\[
 \min_j C_j\le\sum_j\theta_j C_j.
\]
We choose the weights so that the coefficients of all uncontrolled
nonnegative missing-edge counts on the right are nonpositive.
Packing inequalities remove the remaining such quantities. The
result is an upper bound $1-\Phi(V)+o(1)$, where $\Phi$ is a
homogeneous quadratic form in the remaining parameters $V$.

Write $\Lambda=x+y+z+w$, which equals one for the normalized
parameters. Suppose the parameter domain gives homogeneous
quadratic inequalities $g_i(V)\ge0$. A certificate consists of
nonnegative rational numbers $\mu_i$ such that
\[
 \Phi(V)-(1-2G)\Lambda^2-\sum_i\mu_i g_i(V)=V^TAV
\]
for a positive semidefinite rational matrix $A$. This identity
implies $\Phi(V)\ge1-2G$ on the domain, hence some matching has
count at most $2G+o(1)$, and the resulting bound is
$\gamma(4)\le G$. Equality constraints may be multiplied by
arbitrary rational numbers. The checkers reconstruct the identity
from the displayed comparisons and the certificate data. They verify
positive definiteness by an exact $LDL^T$ factorization, so no
floating-point eigenvalue calculation is used.

The case division proceeds as follows. The initial and core
comparisons first restrict the parameter domain. The bounds of
Section~\ref{sec:top-capacity} then dispose of small imbalance and
insufficient supply of label-4 vertices. We divide the remaining
cases into $d\ge q$ and $q\ge d$. In the first case the alternatives
in the $AP$ and $CP$ matching comparisons cover the domain; in the
second case the full-target comparison applies. Every restriction
below is established using comparisons valid before that restriction
is imposed.

\subsection{Common parameter restrictions}
The starting certificate and its entry conditions are proved in
Section~\ref{sec:base-certificate}.

The retained conditions are established in two ways. The starting
quadratic residual gives the desired bound whenever any of the
following inequalities fails:
\[
\begin{gathered}
 r,w\ge1/10,\quad z\ge1/5,\quad y\ge187m/1000,\quad
 y\le w,\quad 2y\le z,\\
 r+z\le6w,\quad h\le5m/4,\quad y\le m,\quad z\le3m.
\end{gathered}
\]
These conditions depend only on
$m=\min(d,q)$ and apply in both orientations.
The exact checker verifies that each residual count gap exceeds
$2(23/53-\Gnew)$.

The remaining boundary regions are optimized directly, using the initial
and core inequalities with weights $1-\beta,\beta$, where
$0\le\beta\le1/4$. The initial deficit coefficient $-1$ and core
coefficient at most $3$ are then absorbed. Nonnegative multiples of
\[
 (m-r)(2r-m),\quad \Lambda(m-r),\quad
 \Lambda(r-4m/5)
\]
and the relevant branch and violating-halfspace constraints are
subtracted from the quadratic form. Exact rational positive-definite
residuals give the following \emph{bounds on $\gamma$}, already divided
by two:
\begin{center}\small
\begin{tabular}{lc}
\toprule
Excluded region & Certified bound\\\midrule
$y\ge3z/8$, with $y\le z$ & $0.43324206$\\
$y\ge13m/20$ & $0.43335152$\\
$y\ge z$ & $0.42503599$\\
\bottomrule
\end{tabular}
\end{center}
Their rational weights and multipliers are in
\path{exclusion-certificate.json}. The checker reconstructs each
matrix independently. At this point the retained common conditions
include $y\le3z/8$, $y\le13m/20$, $z\le3m$, and $h\le5m/4$,
but no top-capacity condition or positive lower bound on $h/m$.

Section~\ref{sec:top-capacity} supplies the following additional
exceptions, in this order:
\begin{center}
\begin{tabular}{lrc}
\toprule
Region & Matrices & Bound on $\gamma$\\\midrule
$0\le h\le3m/10$, both orientations and capacity cases &4&$0.433403$\\
$d\ge q\ge2w$, both capacity cases &2&$0.433$\\
$q\ge d\ge2w$, with $h\ge3d/10$ &1&$0.43301$\\
\bottomrule
\end{tabular}
\end{center}
The first uses the raw reservoir with target $\min(r,2w)$ and assumes
no capacity bound. We may then retain $h\ge3m/10$. The next two
exclude $m\ge2w$ in the two orientations, and $r\le m$ also gives
$r\le2w$. This ordering is necessary: the surplus-target capacity
argument uses the positive imbalance established in the first step.
The exact checkers are \path{verify_small_imbalance.py},
\path{verify_ab_boundary.py}, and \path{verify_cd_boundary.py}.
Their domain forms, weights, and coverage checks are reconstructed
from the accompanying rational data. Here $h=2b$ in both orientations;
no condition $h\le r$ is used.

\subsection{\texorpdfstring{Parameter restrictions when $d\ge q$}{Parameter restrictions when d >=  q}}
In this orientation $q=m$, $d=q+h$. The original random-top
comparison and the starting packing inequality give the following
excluded-region bound:
\[
\begin{array}{c|c}
\text{region}&\text{bound on }\gamma\\\hline
r\le7q/8&0.43336741
\end{array}
\]
This bound is verified by \path{verify_ab_good_domains.py};
it uses neither a bound on the missing-edge density within the
retained $C$ set nor either alternative of the $AP$ comparison.
Here and below $Z=z-h_3/r$.

On $r\ge7q/8$, the joint-reservoir inequality gives
\[
 Z\le3r/2\quad\Longrightarrow\quad\gamma\le0.433392.
\]
Five rational seven-variable certificates use the violating form
$zu-rz+3r^2/2\ge0$, where $u=h_3/z$. Their ratio domain is
$h/q\in[3/10,5/4]$, $r/q\in[7/8,1]$, $z/q\in[2/5,3]$;
the last lower endpoint follows from $z\ge1/5$ and $q\le1/2$.
They use the weaker Tutte--Berge resource and impose no good-$P$
lower bound. The checker \path{verify_z_domain.py} verifies
the defect budgets, matrices, and full domain coverage from
\path{z-domain-certificate.json}.

After excluding $r<7q/8$, split according to $c\ge q^2/8$.
In that case the initial and core bounds have the majorants
$B_0-q^2/8$ and $B_0+f_R$. Put
$F=x^2/4+y^2+z^2/2+w^2+b^2$, so $B_0=1-F$.
Take core weight $135283/10^6$ and initial weight its complement.
The corresponding loss form is
\[
 F+\frac{864717}{10^6}\frac{q^2}{8}
 -\frac{135283}{10^6}f_R
 -\frac{69682}{10^6}\Lambda(r-7q/8)
 -\frac{21247}{10^6}(r-7q/8)(q-r).
\]
Here $\Lambda=x+y+z+w$. Subtracting
$(1-2\cdot0.43321)\Lambda^2$ gives a positive-definite rational
six-variable form, checked by \path{verify_high_c.py}.
Thus this case satisfies $\gamma\le0.43321$.
On its complement Lemma~\ref{lem:dense-tutte} applies.

After also excluding $Z<3r/2$, a further two-matrix certificate gives
\[
 d\ge23Z/20\quad\Longrightarrow\quad\gamma\le0.433378.
\]
It combines the initial, core, and joint-reservoir bounds and subtracts a
nonnegative multiple of
\[
 h_3-rz+20rd/23=zu-rz+20rd/23\ge0,
 \qquad u=h_3/z.
\]
The data are in \path{good-domain-new-certificate.json}; its
checker verifies the resource budgets, both ratio boxes, and rational
positive definiteness. It uses the Tutte--Berge inequality
\eqref{eq:TB-core}, without
the additional dense-case estimate.

Both orientations also retain $y\ge187m/1000$. The exact count loss
for its violating halfspace is $23138190/20583940031$, larger than
$2(23/53-\Gnew)$. This localization uses only the starting certificate.
The surviving larger-$AB$ domain is consequently
\[
\begin{gathered}
3/10\le h/q\le5/4,\quad7/8\le r/q\le1,\quad
21/16\le z/q\le3,\quad187/1000\le y/q\le13/20,\\
Z\ge3r/2,\quad d\le23Z/20,\quad c\le q^2/8,
\end{gathered}
\]
together with the common conditions already stated.

\subsection{\texorpdfstring{Three exhaustive alternatives on the larger-$AB$ domain}{Three exhaustive alternatives on the larger-AB domain}}
All three alternatives now use seven coordinates
$V=(x,y,z,w,b,r,u)$, where $u=h_3/z$. In particular, the exact core
loss $(1-y/z)h_3$ is $(z-y)u$, a quadratic form. The ratio coordinates are
\[
(v,\rho,\zeta,\sigma,\upsilon)
=(h/q,r/q,z/q,s/r,y/q)
\]
and their common root box is
\begin{equation}\label{eq:final-root-box}
[3/10,5/4]\times[7/8,1]\times[21/16,3]
\times[0,1]\times[187/1000,13/20].
\end{equation}
Here $s$ is the covered target-$D$ mass in
Section~\ref{sec:swapped-reservoir}. It is not an independent coordinate
of the quadratic form: each box encloses its actual ratio $s/r$.
The $AP$ lemma gives either its saturated comparison or its deficient
comparison. In the latter case use the two $CP$ alternatives with the
single fixed threshold $\alpha=179/1000$. Each of these three cases is
certified on a separate complete partition of \eqref{eq:final-root-box}.

On a box with endpoints $v_i,\rho_i,\zeta_i,\sigma_i,\upsilon_i$,
$i=0,1$, put
\[
 L=\frac{4(1-\rho_0)}{5\rho_0-4},\qquad
 \beta=\alpha_0=\frac1{1+v_0},\qquad K=\frac{q^2-r^2}{2},
\]
\[
 A_T=2+\frac{2-\rho_0}{1+v_0}+L\beta,\quad C_T=1+L,
 \qquad T_0=f_T-\frac{q(q-r)}2-LK.
\]
These coefficients use the globally maximal joint-core resource
\eqref{eq:joint-packing-resource}, dropping its favorable quadratic
term in $a$. This substitution preserves the negative term $-LK$, which is
needed in the quadratic comparison.
For the two-orientation swap comparison choose the tangent parameters
$\epsilon_*=5/64$ and $\eta_{\rm rk}=1/10$ in all three alternatives.
The second parameter uses the cardinality constraint of
Section~\ref{sec:reservoir-rank-coupling}. Put
\[
 g=\tfrac12\operatorname{dist}([\sigma_0,\sigma_1],1/2)^2,\qquad
 A_{\rm box}=[7/4-23\epsilon_*/4+\zeta_1-2\upsilon_0
                         -3\eta_{\rm rk}\rho_0/2]_+.
\]
For saturated $AP$, use the full rectangular swap bound, setting
\[
 D_{\rm box}=\max\{\sigma_0\rho_0,1-\rho_1\},\qquad
 J=\frac{A_{\rm box}}{2D_{\rm box}},\qquad
 E_{\rm box}=A_{\rm box}[1-(1+\sigma_0)\rho_0]_+
\]
when $D_{\rm box}>0$. If $D_{\rm box}=0$, assign the enlarged
comparison zero weight and set $J=E_{\rm box}=0$.
For the two deficient alternatives, use the enlarged comparison only
on boxes satisfying $\sigma_0\rho_0\ge1-\rho_0$, and set
$J=A_{\rm box}/(2\sigma_0\rho_0)$ and $E_{\rm box}=0$ there.
On their other boxes its weight is zero and $J=E_{\rm box}=0$.
These formulas are proved in \eqref{eq:partial-swap-envelope} and
include boxes where only part of the omitted mass can be absorbed.
All conditions are checked exactly, with no division by zero.

After removing the common $B_0=1-F$, the core, joint-reservoir,
profiled initial-reservoir, and enlarged-reservoir columns are
\begin{align*}
 P_R&=f_R-(z-y)u,\\
 P_T&=T_0+zu/2+(\zeta_1/\rho_0)^2u^2/2,\\
 P_D&=T_0-gr^2+(2-\sigma_0)zu-V_{\rm fail},\\
 P_X&=q^2/8-qz+2qy+(\tfrac{23}{8}\epsilon_*^2+E_{\rm box})q^2-(2+J)LK\\
    &\hspace{16mm}+zu/(2\rho_0)+(\zeta_1/\rho_0)^2u^2/2
                      +JV_{\rm fail}\\
    &\hspace{16mm}+\eta_{\rm rk}(\sigma_1-2+\eta_{\rm rk}/2)r^2
                  +\tfrac32\eta_{\rm rk}qr+\eta_{\rm rk}zu.
\end{align*}
The additional terms in $P_X$ follow by applying the tangent
\eqref{eq:rank-tangent-r} and then taking the tangent of
$F(R)+(3\eta_{\rm rk}/2)rR$ at $R=(1-\epsilon_*)q$.
The $s=\sigma r$ term uses the upper endpoint $\sigma_1$.
Here $V_{\rm fail}=\xi+\zeta$ is the unused-charge resource from
Section~\ref{sec:swapped-reservoir}; the letter $\zeta$ in that resource
is unrelated to the ratio coordinate $z/q$.
The enlarged column has coefficients
\[
 A_X=1+\frac1{\rho_0}+\frac{2(1-\rho_0)}{1+v_0}+J
       +(2+J)\left(\frac{\rho_1}{1+v_0}+L\beta\right),
 \qquad C_X=1+(2+J)L
\]
on $a,c$, and coefficient $1+J$ on $j=E_{AC}$.

The remaining auxiliary column depends on the alternative. For
saturated $AP$, put
\[
 \eta=\frac{1+v_1}{\rho_0}-1,\qquad
 A_{AP}=\max\left\{-2+\frac{3(1+v_1)}{\rho_0},
                  \frac{4+6v_1-2\zeta_0}{\rho_0}\right\}.
\]
Then
\[
 P_A=f_R+f_A-(z-y)u+\eta zu,
 \qquad (A_A,C_A,j_A,e_A)=(A_{AP},0,1,3/8).
\]
The last four entries bound its positive coefficients on
$(a,c,j,e_{23})$. For the deficient $AP$ case, define
\[
 K_C=\frac4{(1-\alpha)(5-4/\rho_0)},\qquad \alpha=179/1000.
\]
The large-$CP$ alternative has
\[
\begin{split}
 P_A&=f_R+\alpha r(z+q-3r)-\alpha^2r^2/2
                    +(\alpha-5/8)zu,\\
 (A_A,C_A,j_A,e_A)&=(3\alpha,\alpha,0,3/8).
\end{split}
\]
The small-$CP$ alternative has
\[
\begin{split}
 P_A&=f_R+r(4y-d-r)+\tfrac3{20}r(d-r)+\alpha r^2-K_CK-5zu/8,\\
 (A_A,C_A,j_A,e_A)&=(2+\beta K_C,K_C,0,57/8).
\end{split}
\]
Here the $3/20$ coefficient follows from $d\le23Z/20$, and
$K_C$ follows from the retained-core part of the joint-packing lemma.

Let $p,b_R,b_T,b_A,b_D,b_X$ be the initial and five comparison weights,
nonnegative and summing to one. A nonnegative split-packing multiplier
$\mu$ uses $\alpha_0a+c\ge K$. The exact resource budgets are
\[
\begin{aligned}
p&\ge A_T(b_T+b_D)+A_A b_A+A_Xb_X+\alpha_0\mu,\\
p&\ge C_T(b_T+b_D)+C_A b_A+C_Xb_X+\mu,\\
p&\ge j_A b_A+(1+J)b_X,\\
p&\ge13b_T/2+4b_D+(35/4+7\eta_{\rm rk}/2)b_X,\\
p&\ge e_A b_A,\qquad b_D\ge Jb_X.
\end{aligned}
\]
The last inequality absorbs $V_{\rm fail}$. For saturated $AP$, the
$e_{23}$ inequality follows already from the $j$ inequality. The
remaining $AP$ allowances on $e_{12}$ and $E_{AA}$ are also absorbed;
all other omitted resource coefficients are nonpositive. Thus no
unused-charge resource is treated as a free parameter after combination.

\subsection{Rational matrices and exhaustive coverage}
For clarity we specify the domain multipliers. Let $\mathcal L$
contain the six box faces for $v,\rho,\zeta$, the two faces for
$\upsilon$, and
\[
\begin{gathered}
3z/8-y,\quad13q/20-y,\quad2w-q,\quad6w-r-z,\\
z-(\zeta_0/\rho_1)u-3r/2,\qquad
23[z-(\zeta_0/\rho_1)u]/20-d,\\
x,y,z,w,q,h,d-r,w-y.
\end{gathered}
\]
The good-$P$ forms are valid because
$Z=z-(z/r)u\le z-(\zeta_0/\rho_1)u$; one must not substitute $z-u$
for $Z$. With $\Lambda=x+y+z+w$, subtract the certificate's nonnegative
multiples of $\Lambda L,uL$ for
$L\in\mathcal L$, of $u(r-u)$ and $\Lambda u$, of products of opposite
box faces, and of $q$ times those faces. After adding the split-packing
loss $+\mu K$ and subtracting $(1-2\Gnew)\Lambda^2$, all reconstructed
rational residual matrices have strictly positive $LDL^T$ pivots.

The complete active partitions are
\begin{center}
\begin{tabular}{lrl}
\toprule
Alternative & Matrices & Checker\\\midrule
Saturated $AP$ &1629&\path{verify_swap_cap.py}\\
Deficient $AP$, large $CP$ &36&\path{verify_cp_large.py}\\
Deficient $AP$, small $CP$ &38&\path{verify_cp_small.py}\\
\bottomrule
\end{tabular}
\end{center}
Each checker reads its corresponding JSON certificate, reconstructs
the forms from the displayed scalars, checks every resource budget,
and verifies root-box containment, disjoint interiors, and exact total
five-dimensional volume. The partitions for the two $CP$ alternatives
need not agree: their shared threshold $\alpha$ is fixed globally,
and each partition covers the entire root domain. All three alternatives
therefore give $\gamma\le\Gnew$.

\subsection{\texorpdfstring{The case $q\ge d$}{The case q >=  d}}
Use eight coordinates $(x,y,z,w,b,r,u,t)$ with
$u=h_3/z$, $t=h_3/r$, so $zu=rt$. Set
\[
 d=x/2-b,\quad q=x/2+b,\quad h=2b,\qquad
 K=(d^2-r^2)/2,\quad J_C=q(d-r)/2,
\]
\[
 f_D=d(x+z-3y)-3d^2-dh+5h^2/8.
\]
The 31 boxes in \path{cd-domain-certificate.json} partition
$(h/d,r/d)\in[3/10,5/4]\times[4/5,1]$. On a box put
\[
 P=\frac{10}{9}(53/10+v_1),\qquad
 A_D=P+\frac{v_1}{1+v_1-9/(40\rho_0)},\qquad
 \alpha_0=\frac1{1+v_0},\quad\beta_0=\frac1{9(1+v_0)}.
\]
The initial, core, and full-target weights $p,b_1,c_1$ sum to one and obey
\[
 p\ge c_1,\qquad
 \alpha_0\mu+\nu\le p-A_Dc_1,\qquad
 \mu+\beta_0\nu\le p-Pc_1.
\]
These absorb defects using $K\le\alpha_0a+c$ and
$J_C\le a+\beta_0c$. The resulting loss form is
\[
 F-b_1f_R-c_1f_D+\mu K+\nu J_C
 +(b_1+c_1)(z-y)u-2c_1ht.
\]
The valid linear forms are the four ratio-box faces and
\[
\begin{gathered}
3z/8-y,\quad13d/20-y,\quad3d-z,\quad2w-d,\quad6w-r-z,\\
w-y,\quad y-187d/1000,\quad r-u,\quad z-t,
\quad u,t,x,y,z,w,d,h.
\end{gathered}
\]
Subtract nonnegative multiples of $\Lambda,u,t$ times every listed form,
of opposite box-face products, and of $d$ times the box faces.
Add the certificate's unrestricted multiple of $zu-rt=0$.
In particular, the terms $\Lambda(r-u)$ and $\Lambda(z-t)$ use
the bound $h_3\le rz$, expressed as the linear inequalities
$u\le r$ and $t\le z$.
The exact checker reconstructs the matrices and all budgets and
coverage tests. After subtracting $(1-2\Gnew)\Lambda^2$, all
rational $LDL^T$ pivots are positive. Thus this orientation gives
$\gamma\le\Gnew$ without any of the larger-$AB$ assumptions.

Taking the maximum over both orientations and all exceptional cases
proves
\[
 \boxed{\gamma(4)\le\Gfrac=\Gnew.}
\]

\section{\texorpdfstring{Upper bounds from alternating paths for general $\ell$}{Upper bounds from alternating paths for general ell}}
\label{sec:general-path-packing}

In this section and the next two sections, $\ell\ge5$. The argument
uses a matching that minimizes the polynomial weight order of
Cs\'oka and Pongr\'acz~\cite{CP}, followed by a second matching
obtained by exchanging edges along disjoint alternating paths.
The formal edge weights are
\[
 w_1(\varepsilon)=0,\qquad
 w_t(\varepsilon)=\sum_{j=0}^{t-2}2^{t-2-j}\varepsilon^j
 \quad(2\le t\le\ell).
\]
Coefficients are compared starting at the constant term. The
\emph{primary weight} is the constant coefficient, so its values
are $0,1,2,4,\ldots,2^{\ell-2}$. Fix a matching $\M_0$ of size $M$
that minimizes this order. Let $X_t$ be the set of endpoints of its
label-$t$ edges, and write $x_t=|X_t|/(2M)$, so $\sum_t x_t=1$.
Put
\[
 k=2^{\ell-2},\qquad S=3k-2\ell+4,\qquad
 c_1=c_\ell=1,\quad c_2=k,\quad
 c_t=2^{\ell-t+1}-2\ (3\le t<\ell).
\]
Here and below, an endpoint mass is divided by $M$, whereas an edge
count is divided by $M^2$. Thus $x_t$ is also the number of label-$t$
matching edges divided by $M$. Write $C_0=C_\lambda(\M_0)/M^2$.
No critical edge joins a covered vertex to an uncovered vertex:
replacing the incident matching edge by such an edge would decrease
the primary weight. Between distinct classes $X_i,X_j$, the
complementary-pair argument of Section~\ref{sec:foundations} gives
at most $2x_ix_jM^2$ critical edges. Denote the difference between
this upper bound and the actual count, divided by $M^2$, by
$e_{ij}\ge0$. Put $x=x_2$ and
\[
 Q=\sum_{t=1}^{\ell}\frac{(x_t-c_t/S)^2}{c_t}.
\]
Color the matching edges inside $X_2$ red and its label-1 edges blue.
An alternating path alternates red and blue edges; it is
\emph{red-ended} if its first and last edges are red. There is no
alternating cycle, and no red-ended alternating path with $k$ blue
edges, since either would give a matching of smaller primary weight.
We use the following consequence of the alternating-path lemma
of~\cite{CP}: a graph on $v$ disjoint red pairs with no
alternating cycle and no red-ended alternating path containing $b$
blue edges has at most $(1-1/b)v^2+O_b(v)$ blue edges. When the
forbidden number $k$ is even, the peeling proof also partitions the
red pairs into $p=k/2$ layers. After deleting $O_\ell(M)$ blue
edges, each pair in layer $i$ can be oriented as $L_iR_i$ so that
all remaining blue edges belong to left--left pairs or to $L_iR_j$
with $i<j$. The mass $a_i$ of layer $i$ is its number of red pairs
divided by $M$; hence $\sum_i a_i=x$. This set of permitted pairs is
the \emph{blue template}. Let $E$ be the number of its missing blue
edges divided by $M^2$, and put
\[
 R=\frac12\sum_{i=1}^{p}(a_i-2x/k)^2.
\]
The cross-class bounds just described give
$2x_ix_j$ for each $i<j$. The internal critical count in class $t$ is
at most $(1-1/c_t)x_t^2+o_\ell(1)$, by the alternating-path bound
of~\cite{CP}; for $t=1,\ell$ it is zero. The actual
$X_2$ template has density
\[
 x^2-\frac12\sum_i a_i^2=x^2-x^2/k-R,
\]
so its missing blue density gives the further loss $E$. Since
$\sum_t c_t=S$ and $\sum_t x_t=1$, completing squares gives
$\sum_t x_t^2/c_t=1/S+Q$.
Combining these estimates gives a nonnegative deficit $D$ such that
\begin{equation}\label{eq:general-deficit}
 C_0\le 1-\frac1S-D+o_\ell(1),\qquad
 Q+R+E+\sum_{i<j}e_{ij}\le D+o_\ell(1).
\end{equation}
One can make $D$ literally nonnegative at finite $M$ by adding a fixed
$O_\ell(1/M)$ allowance to its definition. Every error below involves
only the original $2M$ covered vertices and is independent of $N$.

\subsection{A constraint from a maximal collection of disjoint paths}
Choose an integer $b$ with $k/2\le b<k$, and put $L=b+1$.
Pack vertex-disjoint red-ended alternating paths in $X_2$, each with
$b$ blue edges and $L$ original red edges, until no further path can be
added. Let $\mu$ be the mass of original red edges in this packing.
There are $\mu M/L$ paths, up to rounding.

The graph on the remaining $(x-\mu)M$ red pairs has no alternating cycle
and no alternating path with $b$ blue edges. Lemma~2.6 of
Cs\'oka--Pongr\'acz therefore bounds its blue density by
$(1-1/b)(x-\mu)^2+o_\ell(1)$. If $a_i'$ are the remaining layer masses,
the template gives the lower bound
\[
 (x-\mu)^2-\frac12\sum_i(a_i')^2-E-o_\ell(1).
\]
Since $0\le a_i'\le a_i$ and
$\frac12\sum_i a_i^2=x^2/k+R$, we obtain
\begin{equation}\label{eq:general-path-resource}
 R+E\ge\frac{(x-\mu)^2}{b}-\frac{x^2}{k}-o_\ell(1).
\end{equation}
The mass constraint in $Q$ implies
\[
 Q\ge\frac{S}{k(S-k)}(x-k/S)^2.
\]
Minimizing the sum of this quadratic and the right side of
\eqref{eq:general-path-resource} over $x\in\mathbb R$ proves
\begin{equation}\label{eq:general-dmu}
 D\ge d_b(\mu)-o_\ell(1),\qquad
 d_b(\mu)=
 \frac{(k-b)/S-2\mu+\mu^2}{S-k+b}
 =\frac{(1-\mu)^2}{S-k+b}-\frac1S.
\end{equation}
The unconstrained minimizer is
$x=[b+(S-k)\mu]/(S-k+b)$; in particular this minimization is just
completion of a square.

\subsection{Constructing the comparison matching}
The closing edge of each packed path has label $\ell$. Indeed, if its
label were smaller, replacing the $L>k/2$ red edges by the $b$ blue
edges and the closing edge would lower primary cost from $L$ to at
most $k/2$. Exactly the same argument proves that \emph{each endpoint
has label $\ell$ to every originally uncovered vertex}: close the path
to that vertex instead, leaving its other endpoint uncovered. Matching
cardinality is unchanged in this switch.

Replace each path by its blue edges and its label-$\ell$ closing edge.
All path-internal vertices now have matching label 1; its two endpoints
have label $\ell$. We call these changes a demotion and a promotion,
respectively. Every promoted endpoint has only label-$\ell$ edges
to originally uncovered vertices, as just proved. No new outward
critical edge is therefore created. This conclusion holds for
arbitrary $N\ge2M$ and does not require the comparison matching to
minimize primary weight.

Every original red pair has one original left endpoint. Among the
$\mu M$ left endpoints of packed pairs, at most $2\mu M/L$ are path
endpoints. Thus at least $(1-2/L)\mu M$ original left vertices are
demoted to label 1. Their blue pairs become noncritical, giving a loss
of at least
\[
 \frac12(1-2/L)^2\mu^2M^2-EM^2-O_\ell(M).
\]
Only the $2\mu M/L$ promoted endpoints can create new critical pairs.
There are at most $4\mu M^2/L$ such pairs with original covered
vertices, and none with original uncovered vertices. Hence
\[
 C_{\rm path}-C_0
 \le E+\frac{4\mu}{L}-\frac12(1-2/L)^2\mu^2+o_\ell(1).
\]
The $E$ allowance is already present in $D$, so
\begin{equation}\label{eq:general-hmu}
 C_{\rm path}\le1-\frac1S-h_b(\mu)+o_\ell(1),\qquad
 h_b(\mu)=\frac12(1-2/L)^2\mu^2-\frac{4\mu}{L}.
\end{equation}
We may stop the packing at any smaller prescribed mass, with an
$O_\ell(1/M)$ rounding error.

\begin{theorem}\label{thm:general-path-bound}
For every integer $b$ with $k/2\le b<k$ and every $0<u<1$,
\[
 \gamma(\ell)\le
 \frac12-\frac1{2S}
 -\frac12\min\{d_b(u),h_b(u)\}.
\]
In particular one may maximize the last minimum over $u$ and over the
allowed integers $b$, and combine this with any other valid bound.
\end{theorem}
\begin{proof}
If $D\ge d_b(u)-o_\ell(1)$, use the original matching. Otherwise,
\eqref{eq:general-dmu} and the strict decrease of $d_b$ on $[0,1)$
force the maximal path packing to cover at least mass $u-o_\ell(1)$.
Stop at that mass and use \eqref{eq:general-hmu}. Dividing the count
bound by $2$ proves the assertion. Strict inequalities can first be
used with an arbitrarily small fixed margin, followed by passage to
the limit, so boundary cases are included.
\end{proof}

\subsection{Exact optimization and asymptotics}
Set $b=k/2$, $L=k/2+1$, $T=2S-k$, and
\[
 A=\frac12(1-2/L)^2-\frac2T,\quad
 B=\frac4T-\frac4L,\quad d_0=\frac{k}{ST}.
\]
Whenever $A>0$, the positive solution of $h_b(u)=d_b(u)$ is
\begin{equation}\label{eq:general-optimum-root}
 u_* =\frac{-B+\sqrt{B^2+4Ad_0}}{2A},\qquad
 \delta_k=\frac{k/S-4u_*+2u_*^2}{T}.
\end{equation}
If $0<u_*<1$ and $\delta_k>0$, this is the optimum of the one-variable
comparison: $d_b$ is decreasing, while $h_b$ is increasing on its
positive branch. Therefore
\begin{equation}\label{eq:general-explicit-radical}
 \gamma(\ell)\le\frac12-\frac1{2S}-\frac{\delta_k}{2}.
\end{equation}
The hypotheses hold for every $\ell\ge10$. Indeed $k\ge256$ and
$L\ge129$, so the positive zero
$8L/(L-2)^2$ of $h_b$ is less than $1/12$, whereas
$d_b(1/12)>0$ follows from $k/S>1/3$.
Also $A>0$, since
$A\ge\tfrac12(127/129)^2-1/384>0$.
Therefore the decreasing curve $d_b$ meets the positive increasing
branch of $h_b$ before the positive zero of $d_b$.

This choice of path length is optimal within the whole family of
Theorem~\ref{thm:general-path-bound} when $\ell\ge10$, not merely
within the $\mu$ optimization. To prove this, temporarily allow real
$b\in[k/2,k)$ and put $T_b=S-k+b$, $L=b+1$, and $a=1-2/L$.
At any positive intersection $h_b(u)=d_b(u)>0$, we have
$h_u=a^2u-4/L>a^2u/2$ and $d_u=-2(1-u)/T_b<0$.
The intersection value is strictly decreasing with $b$ if
\[
 (1-u)h_u>(4au^2+8u)T_b/L^2.
\]
This follows by implicit differentiation, using
$\partial_b d_b=-(1-u)^2/T_b^2$ and
$\partial_b h_b=(2au^2+4u)/L^2$.
For $\ell\ge10$, $S\ge14k/5$; positivity of $d_b(u)$ then gives
$(1-u)^2>23/28>81/100$, so $u<1/10$.
Since $a\ge127/129$ and $T_b/L^2\le12/k$, the left side is greater
than
\[
 \frac9{20}(127/129)^2u,
\]
while the right side is at most
$(42/5)(12/256)u=(63/160)u$.
The former constant is strictly larger. This proves monotonicity on
every positive branch. A nonpositive comparison cannot improve a
positive one, so the best allowed integer path length is $b=k/2$.
The rational comparisons and root brackets are also verified by
\path{general-certificate/verify_general.py}.

As $\ell\to\infty$, we have $S=3k+O(\log k)$,
$A=1/2+O(k^{-1})$, $B=O(k^{-1})$, and
$d_0=1/(15k)+O((\log k)/k^2)$. Thus
\[
 u_* =\sqrt{\frac{2}{15k}}+O(k^{-1}),\qquad
 \delta_k=\frac{k}{S(2S-k)}+O(k^{-3/2}).
\]
Combining the two principal terms in
\eqref{eq:general-explicit-radical} gives
\begin{equation}\label{eq:general-asymptotic}
 \boxed{\gamma(\ell)\le
 \frac12-\frac1{2S-k}+O(k^{-3/2})
 =\frac12-\frac1{5k}+O(k^{-3/2}).}
\end{equation}
The leading gap in the upper bound of~\cite{CP} is $1/(6k)$, whereas
the leading gap in \eqref{eq:general-asymptotic} is $1/(5k)$, larger
by a factor $6/5$. The treatment of uncovered vertices follows from
the label restriction proved for path endpoints, and is therefore
uniform in the number of such vertices.

\section{\texorpdfstring{An explicit upper bound for every $\ell\ge5$}{An explicit upper bound for every ell >= 5}}
\label{sec:general-shortened}
We continue with the notation and deficit decomposition of
Section~\ref{sec:general-path-packing}, and put $y=x_1$. Rather than
selecting paths one at a time, we now choose equally many red pairs
from several layers and rematch their endpoints simultaneously.
Choosing fewer than all $p=k/2$ layers permits larger errors in the
layer sizes and in the number of missing blue edges. The resulting
criterion yields an explicit improvement for each $\ell\ge5$,
including the values for which the asymptotic path estimate is weak.

\subsection{Selecting layers with few missing edges}
Fix an integer $j$ with $k/4<j\le p$, and put $n=p-j+1$.
The missing template degree of a vertex is the number of its permitted
blue neighbors in the template that are not actual blue neighbors.
Delete an original red pair if one of its endpoints has missing
template degree greater than $hM$, where $h=\theta/S$ and $\theta>0$.
At most $2EM/h+o(M)$ pairs are deleted. Among the surviving layers,
the $j$th largest mass is at least
\begin{equation}\label{eq:general-quantile}
 \frac{2x}{k}
 -\sqrt{\frac{2(j-1)}{pn}R}-\frac{2E}{nh}-o_\ell(1).
\end{equation}
Indeed for any $n$ original layers, the sum of their masses is at least
\[
 \frac{nx}{p}-\sqrt{2R\,\frac{n(p-n)}p}.
\]
This is Cauchy--Schwarz applied to the centered indicator of those
layers and the vector $(a_i-x/p)_i$. Apply it to the $n$ smallest
surviving layers and subtract the total deletion allowance.

The mass constraint improves the $x$ part of $Q$ to
\[
 |2x/k-2/S|\le
 2\sqrt{\frac{S-k}{kS}Q}.
\]
Consequently, with
\[
 \chi=\frac{4(S-k)}{kS}+\frac{2(j-1)}{pn}
       =\frac2n-\frac4S,\qquad
 B_c=\frac{2S}{n\theta},
\]
the $j$th largest surviving mass is at least
\[
 \frac2S-\sqrt{\chi(Q+R)}-B_cE-o_\ell(1).
\]
For $D\le\delta$, the joint budget $Q+R+E\le D+o(1)$ and a
completed square give the uniform lower bound
\begin{equation}\label{eq:general-clean-radius}
 r_0=\frac2S-\frac{\chi}{4B_c}-B_c\delta.
\end{equation}
Explicitly,
$\sqrt{\chi(\delta-E)}+B_cE
\le B_c\delta+\chi/(4B_c)$.
Choose the same even number $rM$ of surviving red pairs from each
of these $j$ layers, with $r=r_0-o(1)$. If
\begin{equation}\label{eq:general-clean-room}
 r_0>2\theta/S,
\end{equation}
every selected endpoint has fewer than $rM/2-O(1)$ missing template
neighbors. The selected layers inherit their original order.

\subsection{Rematching the selected vertices}
Number the selected layers $1,\ldots,j$ in their inherited order.
They support an alternating path with layer sequence
\[
 1,2,\ldots,j,j,j-1,\ldots,t
\]
and $2j-t+1$ red edges, with any prescribed distinct endpoints in
$R_1$ and $R_t$. To construct it, traverse the red pairs from layer
1 up to layer $j$, use a left--left blue edge between two pairs of
layer $j$, and return through the layers down to $t$. At the join
between the two traversals, an intermediate pair must satisfy at
most two prescribed blue adjacencies; all other choices require at
most one. The missing-degree bound excludes at most
$2hM+O_\ell(1)<rM$ choices, including pairs already used. Thus all
vertices can be chosen distinctly. Every selected $R_1$--$R_t$ pair
must consequently have label $\ell$ when
$2j-t+1>k/2$. In particular, $R_1$ is a label-$\ell$ clique, and
its vertices have exact outward label $\ell$: use a path with $2j$
red edges and replace its closing edge by an edge to an originally
uncovered vertex. A smaller label would decrease original primary
weight from $2j>k/2$ to at most $k/2$.

Make blue perfect matchings between $L_i$ and $R_{i+1}$, a blue
perfect matching inside $L_j$, and any perfect matching inside $R_1$.
The bipartite graphs in the first step have minimum degree greater
than half the part size, so Hall's theorem gives perfect matchings.
The graph on $L_j$ also has minimum degree at least half its even
order and hence has a perfect matching: otherwise two uncovered
vertices of a maximum matching would admit an augmenting path of
three edges. Only $R_1$ is promoted to matching label $\ell$; all
other selected vertices are demoted to matching label 1. The label
restriction to originally uncovered vertices proves that no outward
critical edge is created.

We also have a conditional cross half bound. Let $uv$ be an original
matching edge outside the selected layers, of label $t<\ell$.
If
\[
 2j+2^{t-2}>k\qquad(t\ge2),
\]
two complementary critical contacts from a new $R_1R_1$ pair to
$uv$ are impossible. Replace the $2j$ red edges of an alternating
path joining the $R_1$ endpoints and the old edge $uv$ by the path's
blue edges and these two contacts. The original primary cost is
strictly greater than $k$; the new cost is at most $k$.
Thus the new critical density to $X_t$ is at most $rx_t$ under
this condition and at most $2rx_t$ otherwise. This argument uses
the original matching; it does not assume primary minimality of
the new comparison matching.

Set
\[
 \eta=\begin{cases}1,&j=p,\\2,&j<p,\end{cases}\qquad
 \tau=2j-p,
\]
and for $3\le t<\ell$ set $\alpha_t=1$ if
$2^{t-2}>k-2j$, and $\alpha_t=2$ otherwise. The $X_1$ comparison is
sharper than a trivial bound: original cross half bounds show that
the selected pairs had at least $2jry-e_{12}$ critical contacts to
$X_1$, while the new matching has at most $2ry$.

The selected template originally has
$(j^2-j/2)r^2+O_\ell(1/M)$ blue density, with at most $E$ missing.
The critical count among selected vertices is at most
$(2j-\tau)r^2$: a critical edge must touch $R_1$, and all its edges
to $R_1,\ldots,R_\tau$ have label $\ell$. There are at most $jr^2$
possible critical pairs to the left sides and $(j-\tau)r^2$ to the
remaining right sides. Contacts to omitted
$X_2$ cost at most $\eta r(x-jr)$; contacts to $X_\ell$ cannot
change. Summing these statements gives
\begin{equation}\label{eq:general-short-ledger}
 C_j-C_0\le E+e_{12}+r\Lambda-Ar^2+o_\ell(1),
\end{equation}
where
\[
 A=j^2+(\eta-5/2)j+\tau,\qquad
 \Lambda=\eta x-2(j-1)y+\sum_{t=3}^{\ell-1}\alpha_tx_t.
\]
Write $\lambda_t$ for these coefficients of $x_t$, including
$\lambda_\ell=0$, and put
\[
 \Lambda_0=\frac1S\sum_tc_t\lambda_t,\qquad
 V=\sum_tc_t\lambda_t^2-
       \frac{(\sum_tc_t\lambda_t)^2}{S}.
\]
Weighted Cauchy--Schwarz on the mass hyperplane gives
$\Lambda\le\Lambda_0+\sqrt{VQ}\le\Lambda_0+\sqrt{V\delta}$.
Because $E+e_{12}\le D+o(1)$, these two terms are already included
in the deficit of the initial matching.

\begin{theorem}\label{thm:general-clean-criterion}
Let $\ell\ge5$. Choose $j,\theta,\delta$ as above and define $r_0$
by \eqref{eq:general-clean-radius}. If
\[
 r_0>2\theta/S,\qquad
 r_0\bigl(Ar_0-\Lambda_0-\sqrt{V\delta}\bigr)>\delta,
\]
then
\[
 \gamma(\ell)\le\frac12-\frac1{2S}-\frac\delta2.
\]
Nonstrict limiting choices are valid by approximation whenever the
inequalities hold for a sequence of positive smaller $\delta$.
\end{theorem}
\begin{proof}
If $D\ge\delta-o(1)$, the original matching suffices. Otherwise
construct the shortened layered matching. Equations
\eqref{eq:general-deficit} and \eqref{eq:general-short-ledger} give
$C_j\le1-1/S+r\Lambda-Ar^2+o(1)$. The hypotheses and
$r=r_0-o(1)$ give the claim. All comparisons concern actual finite
matchings and the errors are uniform in $N$.
\end{proof}

\subsection{An explicit bound for every finite number of labels}
\begin{corollary}\label{cor:general-uniform}
For every $\ell\ge5$,
\[
 \boxed{\gamma(\ell)\le\frac12-
 \frac1{3\cdot2^{\ell-1}-4\ell+8}
 -\frac1{162\cdot2^\ell}.}
\]
\end{corollary}
\begin{proof}
Take $j=3k/8+1$ and $\delta=1/(324k)$. For a convenient simple
uniform calculation, replace the coefficient $4(S-k)/(kS)$ in
the layer selection estimate by $4/k$; the total square-root coefficient
is then $\chi=16/k$. Use
\[
 \theta=\begin{cases}1/2,&k=8,\\2/3,&k=16,\\4/9,&k\ge32.
 \end{cases}
\]
The resulting guaranteed layer masses are
\[
 r_0=11/144\quad(k=8),\qquad
 r_0=37/1080\quad(k=16),\qquad
 r_0=\frac{17k^2-S^2}{9Sk^2}\quad(k\ge32).
\]
They strictly exceed $2\theta/S$. In the last case their difference
is $(9k^2-S^2)/(9Sk^2)>0$, since $S<3k$.

For $k=8$, use $A=14$, $\Lambda_0=5/9$, and the conservative
variance upper bound $V=52$. For $k\ge16$, suitable upper bounds are
\[
 A=\frac{9k^2}{64}+\frac{13k}{16}+\frac52,\qquad
 \Lambda_0=2-\frac{3k/4+12}{S},\qquad
 V=\frac{9k^2}{16}+4S-32.
\]
Here the variance bound drops the nonnegative subtracted term in
the formula for $V$. To verify the three smallest cases directly,
put $Z=Ar_0-\Lambda_0-\delta/r_0$. The following rational bounds
give $Z>0$ and $Z^2>V\delta$, which are equivalent to the second
inequality in Theorem~\ref{thm:general-clean-criterion}:
\[
\begin{array}{c|c|c|c}
k&r_0&\text{lower bound for }Z&\text{upper bound for }V\delta\\\hline
8&11/144&1/2&1/40\\
16&37/1080&1/3&1/16\\
32&2503/198144&1/2&1/9
\end{array}
\]
All inequalities in the last two columns are strict. They can be
checked by substitution and are also verified in
\path{general-certificate/verify_general.py}.

For $k\ge64$, use $r_0\ge8/(27k)$, $\Lambda_0\le2$, and
\[
 \sqrt{V\delta}\le\sqrt{k/576+1/27}\le k/144.
\]
The last inequality is equivalent to
$k^2-36k-768\ge0$, valid for $k\ge64$. Consequently
\[
 Ar_0-\Lambda_0-\sqrt{V\delta}
 \ge\frac{5k}{144}-\frac{95}{54}\ge\frac{25}{54}.
\]
Since $2\delta/r_0\le1/48<25/54$, the count criterion holds
even with $2\delta$ on its right side. This proves the corollary.
\end{proof}

For small fixed $\ell$ the full criterion is stronger than this
simple corollary. Rational choices of $(j,\theta,\delta)$ obtained
by optimizing the criterion are saved in
\path{general-certificate/cleanup-certificates.json}; their verification requires no
numerical solver and no floating-point computation.

\section{A weighted comparison of the path matchings}
\label{sec:general-path-full-budget}
The path comparison in Section~\ref{sec:general-path-packing} bounds
the initial matching and the matching obtained from disjoint paths
separately. Both bounds depend on the same deviations $Q,R$ of the
matching-class and layer masses. Keeping those common terms while
taking a weighted average gives a stronger estimate. Use the notation
of that section, including a maximal path packing of mass $\mu$, and
define
\[
 P(x,\mu)=\frac{(x-\mu)^2}{b}-\frac{x^2}{k},\qquad
 h(\mu)=c\mu^2-d\mu,\quad
 c=\frac12\left(1-\frac2{b+1}\right)^2,\quad d=\frac4{b+1}.
\]
The two actual matchings satisfy
\[
 C_0\le1-1/S-Q-R-E+o(1),\qquad
 C_{\rm path}\le1-1/S-Q-R-h(\mu)+o(1).
\]
Moreover $R+E\ge P(x,\mu)-o(1)$ by
\eqref{eq:general-path-resource}. For any $0\le\lambda\le1$, give
weight $\lambda$ to the original matching and $1-\lambda$ to the
path matching. Since $R\ge0$,
\[
 Q+R+\lambda E+(1-\lambda)h
 \ge Q+\lambda P+(1-\lambda)h-o(1).
\]
In particular, the terms $Q$ and $R$ are used only once in this
comparison.

Put
\[
 q_0=\frac{S}{k(S-k)},\qquad x_0=\frac{k}{S},\qquad
 K_0=\frac{k}{S(S-k)},
\]
and define the symmetric matrix and vector
\begin{equation}\label{eq:general-budget-matrix}
 M_\lambda=
 \begin{pmatrix}
 q_0+\lambda(1/b-1/k)&-\lambda/b\\
 -\lambda/b&\lambda/b+(1-\lambda)c
 \end{pmatrix},\qquad
 v_\lambda=
 \begin{pmatrix}1/(S-k)\\(1-\lambda)d/2\end{pmatrix}.
\end{equation}
Then the loss is at least
\[
 q_0(x-x_0)^2+\lambda P(x,\mu)+(1-\lambda)h(\mu)
 =\begin{pmatrix}x&\mu\end{pmatrix}M_\lambda
   \begin{pmatrix}x\\\mu\end{pmatrix}
 -2v_\lambda^T\begin{pmatrix}x\\\mu\end{pmatrix}+K_0.
\]
Both endpoint matrices are positive definite:
$M_0=\operatorname{diag}(q_0,c)$, and
$\det M_1=1/[b(S-k)]>0$.
Thus $M_\lambda\succ0$ throughout $[0,1]$.
Completing the square, without imposing additional restrictions on
$x$ or $\mu$, gives the following theorem.

\begin{theorem}\label{thm:general-full-budget}
For every integer $k/2\le b<k$ and every $\lambda\in[0,1]$, set
\[
 \Delta_b(\lambda)=K_0-v_\lambda^TM_\lambda^{-1}v_\lambda.
\]
Then
\[
 \boxed{\gamma(\ell)\le
 \frac12-\frac1{2S}-\frac12\Delta_b(\lambda).}
\]
All entries are rational when $\lambda$ is rational. The bound is
uniform in $N\ge2M$ and uses the original matching order.
\end{theorem}

For fixed $\ell$ and $b$, the best weight in this theorem can be
found by solving a polynomial of degree at most four. Write
\[
 D(\lambda)=\det M_\lambda,\qquad
 N(\lambda)=(M_\lambda)_{22}(v_\lambda)_1^2
 -2(M_\lambda)_{12}(v_\lambda)_1(v_\lambda)_2
 +(M_\lambda)_{11}(v_\lambda)_2^2.
\]
Here $D$ has degree at most two and $N$ degree at most three, and
\[
 \Delta_b(\lambda)=K_0-\frac{N(\lambda)}{D(\lambda)}.
\]
Its stationary equation is the explicit quartic
\begin{equation}\label{eq:general-budget-quartic}
 N(\lambda)D'(\lambda)-N'(\lambda)D(\lambda)=0.
\end{equation}
The function $\Delta_b$ is concave: before minimizing in $(x,\mu)$,
the displayed loss is affine in $\lambda$, and an infimum of affine
functions is concave. Thus an interior stationary point is a global
maximum. If the derivative has opposite signs at the endpoints,
the maximum is the unique stationary point; uniqueness follows also
from analyticity, since a nonconstant analytic concave function cannot
have an interval of maxima. Otherwise the appropriate endpoint is
used. This describes the optimum for each fixed $b$ exactly.

The accompanying checker sets $b=k/2$, reconstructs the quartic with
rational coefficients, isolates its maximizing root by exact rational
bisection, and verifies rational weights arbitrarily close to it.
The finite bounds in the introduction use these rational weights
when they improve the estimate from
Theorem~\ref{thm:general-clean-criterion}. The optimization concerns
only the weight of these two matching comparisons for the fixed
path length $b$.

The weighted comparison also determines the next term in an
asymptotic upper bound. Substitute $b=k/2$ and
$\lambda=1-\sqrt{8/k}$ into the rational formula. Expansion of its
two-by-two inverse gives
\[
 \Delta_{k/2}(\lambda)=\frac1{15k}
 -\frac{4\sqrt2}{25k^{3/2}}+O\!\left(\frac{\log k}{k^2}\right).
\]
Thus
\[
 \gamma(\ell)\le\frac12-\frac1{5k}
 +\frac{2\sqrt2}{25k^{3/2}}
 +O\!\left(\frac{\log k}{k^2}\right).
\]
For example, this expansion can be checked after writing
$\varepsilon=1-\lambda$: the first two losses below $1/(15k)$ are
$\varepsilon/(25k)$ and $8/(25\varepsilon k^2)$, whose sum is
minimized at $\varepsilon=\sqrt{8/k}$.
This expansion includes its correction terms; it does not assert
the finite inequality $\gamma(\ell)\le1/2-1/(5k)$.

\section{An algebraic six-block lower construction}
\label{sec:lower-exact}
For a symmetric matrix $L\in\{1,2,3,4\}^{s\times s}$ and a positive
mass vector $a\in\mathbb R^s$ with $\sum_i a_i=1$, partition the
vertex set into blocks of asymptotic proportions $a_i$ and give every
pair between blocks $i,j$ label $L_{ij}$. Diagonal entries specify
labels inside a block. These are finite-part labelings in the graph-limit formulation
of~\cite{CP}; see~\cite{Lovasz} for general background on graph limits.
In this section all vertices are matched, so
our construction gives a lower bound on $\gamma'(4)$ and hence on
$\gamma(4)$.

\subsection{Reducing the matching problem to a quadratic optimization}
For $i<j$, let $x_{ij}$ be the number of matching edges between the
blocks divided by the total number $N$ of vertices. Let $x_{ii}$ be
the proportion of vertices in block $i$ matched internally. Thus
\begin{equation}\label{eq:lower-flow-polytope}
 x_{ii}+\sum_{j\ne i}x_{ij}=a_i,\qquad x_{ij}\ge0.
\end{equation}
The convention on $x_{ii}$ is essential: an internal matching edge
accounts for two vertices. Write $\mathcal P(a)$ for this polytope.
For an edge type $e=ij$, let $V(e)=\{i,j\}$, with a singleton when
$i=j$, and let $L_e=L_{ij}$. Define the symmetric matrix
\[
 H_{ef}=\sum_{u\in V(e)}\sum_{v\in V(f)}
 \mathbf 1\{L_e\le L_{uv},\ L_f\le L_{uv}\}.
\]
The asymptotic proportion of noncritical pairs is
\begin{equation}\label{eq:lower-noncritical}
 Q(x)=x^THx.
\end{equation}
Indeed an endpoint born on an edge of label $b$ is noncritical to an
endpoint born at $c$ precisely when its ambient edge label is at least
both $b$ and $c$. Counting ordered pairs gives the displayed formula;
diagonals and matching edges contribute only $O(N)$ finite error.
Consequently the construction's minimum critical density is
$1-\max_{x\in\mathcal P(a)}Q(x)$.

A useful reduction removes every cross type $ij$ with
$L_{ij}\ge\max(L_{ii},L_{jj})$: replace its mass by the same amount
of internal vertex mass in each endpoint block. This preserves
\eqref{eq:lower-flow-polytope} and weakly decreases the birth label
at every affected endpoint. It therefore cannot decrease $Q$.
It is enough to maximize over the reduced flow polytope.

The maximum of a quadratic need not occur at a polytope vertex.
We will use a sufficient condition that controls the whole polytope.
If $v_1,\ldots,v_m$
are all reduced flow vertices and
\begin{equation}\label{eq:lower-gram-certificate}
 v_i^THv_j\le T\quad(1\le i,j\le m),
\end{equation}
then every convex combination $x=\sum_i\theta_i v_i$ satisfies
$Q(x)=\sum_{i,j}\theta_i\theta_jv_i^THv_j\le T$.
Thus it is enough to check the mixed bilinear values as well as the
values at the vertices. We refer to
\eqref{eq:lower-gram-certificate} as the bilinear certificate.

\subsection{The value and masses}
Let $\tau$ be the unique root in
$(0.359275945611134729,0.359275945611134730)$ of
\[
 P(t)=34006t^6-148176t^5+211627t^4-226450t^3
       +422009t^2-423516t+105476.
\]
Set $D(t)=694t^3-1512t^2+469t+285$ and
\[
 \alpha_L=
 \frac{-49\tau^4+3367\tau^3-7130\tau^2+2072\tau+1484}{12D(\tau)}.
\]
Then
\[
 \alpha_L=0.419772820486240077721086607635089744919175\ldots.
\]
Use blocks $A,B,C,D,E,F$ with label matrix
\[
 L=\begin{pmatrix}
1&2&1&1&1&1\\
2&4&3&4&4&1\\
1&3&1&2&2&1\\
1&4&2&3&3&1\\
1&4&2&3&4&1\\
1&1&1&1&1&1
\end{pmatrix}
\]
and masses $a^*=n(\tau)/(6D(\tau))$, where
\[
 n(t)=\begin{pmatrix}
-77t^3+312t^2-389t+226\\
1469t^3-2981t^2+675t+637\\
(t-1)(1337t^2-1993t-452)\\
222t^3-440t^2+154t+32\\
835t^3-1995t^2+886t+250\\
378t^3-638t^2-53t+113
\end{pmatrix}.
\]
The masses are approximately
\[
 (.0705314504,.3229020494,.3659074690,
 .0234231357,.2005210862,.0167148093).
\]

\begin{theorem}\label{thm:lower-exact}
The minimum asymptotic critical density of this construction is exactly
$\alpha_L$. In particular $\gamma(4)\ge\gamma'(4)\ge\alpha_L$.
\end{theorem}

\begin{proof}
We first exhibit three matching flows that attain the proposed value.
Write the six masses as $(p,b,z,d,e,f)$. The flows, numbered 1, 2,
and 3, have the following coordinates; all coordinates omitted from
the table are zero:
\[
\begin{array}{c|ccc}
 &1&2&3\\\hline
AB&p&0&p\\
AE&0&p&0\\
BC&b-p-f&0&z-d-e\\
BF&f&f&f\\
CD&0&d&d\\
CE&p-b+z+f&e-p&e\\
DE&d&0&0\\
BB&0&b-f&b-p-z+d+e-f\\
CC&0&p+z-d-e&0\\
EE&b-p-z-d+e-f&0&0
\end{array}
\]
The six nonzero coordinates in each flow are strictly positive at $a^*$.
Let $C_1,C_2,C_3$ be their noncritical quadratic matrices, obtained
by substituting this table in \eqref{eq:lower-noncritical}.
We call these flows \emph{active} because they attain the maximum
noncritical density at the chosen masses.
Put $K(t)=111t^3-220t^2+77t+16$ and
\[
 \lambda_1=\frac{(\tau-1)(7\tau^3-6\tau^2-32\tau-14)}{2K(\tau)},
 \quad\lambda_2=\tau,\quad\lambda_3=1-\lambda_1-\lambda_2.
\]
These weights are positive. Exact arithmetic modulo $P$ verifies
\[
 (a^*)^TC_k a^*=1-\alpha_L=:T\quad(k=1,2,3),
 \qquad \left(\sum_k\lambda_kC_k\right)a^*=T\mathbf1.
\]
Thus the active flows attain noncritical density $T$.

For the reverse inequality, the remaining cross types after the
reduction above are
\[
 AB,\ AD,\ AE,\ BC,\ BF,\ CD,\ CE,\ DE,\ DF,\ EF,
\]
together with the six internal types. Let $B$ be their $6\times16$
endpoint-incidence matrix: $B_{i,e}=1$ if type $e$ has an endpoint in
block $i$, and $0$ otherwise, with a single 1 for an internal type.
The reduced polytope is $Bx=a^*$, $x\ge0$. It is bounded, and $B$
has rank six. Its vertices can therefore be enumerated by choosing
six columns $J$, solving $B_Jx_J=a^*$ when $B_J$ is nonsingular,
and setting every other coordinate to zero.

Here are the exact checks used in that enumeration. Let $\bar a$ be
the rational vector
\[
 \begin{split}
 (&0.070531450396389,\ 0.322902049431553,\
   0.365907468971544,\\
  &0.023423135669300,\ 0.200521086237747,\
   0.016714809293466).
 \end{split}
\]
The exact algebraic vector $a^*$ lies in the coordinate box
$|a_i-\bar a_i|\le10^{-13}$. Among the column choices, 2880 are
nonsingular. Of these, exactly 240 have every coordinate of
$B_J^{-1}a$ strictly positive throughout the box; each of the others
has a coordinate strictly negative throughout the box. Thus this
procedure gives every vertex, with the same feasible column choices
throughout the box.
Of the $240\cdot241/2=28920$ unordered bilinear pairs in
\eqref{eq:lower-gram-certificate}, 28915 are strictly below $T$;
the five remaining pairs are identically equal to one of the three
active quadratic forms. The strict pairs have certified margin greater
than $0.000548643283$. These assertions are checked using rational
interval arithmetic, not floating-point tolerances. It follows that
all matching flows have noncritical density at most $T$.

The computational part of this proof consists of these finite
rational sign and polynomial-identity checks. The accompanying
\path{lower-certificate/verify_algebraic.py} checks normalization,
positivity, the three active equalities, and the stationarity identity
in $\mathbb Q[t]/(P)$, and isolates the specified root by Sturm
sequences. It then invokes \path{verify_flow_bound.py}, which
reconstructs $B$, $H$, every nonsingular column choice, and every
bilinear pair from the displayed label matrix and flow maps. The
interval box and the rational input data are included in
\path{lower-certificate/stationarity-input.json}. No optimization
routine is needed to verify the assertions.

Finally, approximate $a^*$ by rational mass vectors and take finite
blow-ups with even total order. Any sequence of their matching flows
has a convergent subsequence, and its limit belongs to
$\mathcal P(a^*)$. Continuity of $Q$ therefore preserves the lower
bound on critical density in the limit. Conversely, the displayed
active flows can be approximated by finite matchings, with only
$o(N)$ endpoints adjusted for integrality and parity. Their critical
counts change by $o(N^2)$. This proves both the finite realization
of the lower bound and the asserted asymptotic equality.
\end{proof}

The number $\alpha_L$ has degree six over $\mathbb Q$. Its primitive
integer minimal polynomial is
\begin{align*}
&5754135102948532776960X^6-13507216477071755171328X^5\\
&\quad+13208173323262094551248X^4-6886878440990980289832X^3\\
&\quad+2019436570431176007853X^2-315750351353916573206X
+20566231563858477973.
\end{align*}
Both this polynomial and $P$ are irreducible modulo 41. The designated
roots of $P$ and the displayed minimal polynomial lie in the isolating
interval stated for $\tau$ and, respectively,
\[
 (0.41977282048624007772,0.41977282048624007773).
\]
The polynomial relation and irreducibility checks are included in
the symbolic certificate.

\subsection{Deriving the algebraic parameters}
The degree-six equation follows by eliminating the stationarity
equations of the three active quadratic forms. Write $q=d+e$.
Among the three active noncritical forms only the first depends on
the split between $d$ and $e$ with $q$ fixed, and its stationary split
is
\[
 d=(b+q-p-z-f)/4.
\]
After substituting this expression, let $\widetilde C_1,
\widetilde C_2,\widetilde C_3$ be the quadratic matrices in
$(p,b,z,q,f)$. For weights $u,v,1-u-v$, put
$H(u,v)=u\widetilde C_1+v\widetilde C_2+(1-u-v)\widetilde C_3$.
Near the certified solution this matrix is positive definite, and
minimizing its quadratic on the mass hyperplane gives
\[
 T(u,v)=\frac1{\mathbf1^TH(u,v)^{-1}\mathbf1}
       =\frac{N(u,v)}{4S(u,v)},
\]
where
\begin{align*}
N={}&u^2(-20v^3+420v^2-224v-128)\\
 &+u(7v^4+559v^3-842v^2+164v+112)\\
 &+4v^4+156v^3-248v^2+52v+36,\\
S={}&u^2(156v^2-84v-56)
 +u(234v^3-344v^2+61v+49)\\
 &+v^4+65v^3-102v^2+20v+16.
\end{align*}
At the stationary solution $T=1-\alpha_L$ and $T_u=T_v=0$.
The polynomial $F=N-4(1-\alpha_L)S$ is quadratic in $u$, and its
discriminant factors as
\begin{align*}
\operatorname{disc}_u F={}&(v-1)
 (104\alpha_Lv^2-56\alpha_Lv-28\alpha_L+v^3-38v^2+20v+12)\\
 &\times\bigl(8328\alpha_Lv^3-18144\alpha_Lv^2
 +5628\alpha_Lv+3420\alpha_L\\
 &\hspace{22mm}+49v^4-3367v^3+7130v^2-2072v-1484\bigr).
\end{align*}
The first two factors do not vanish in the isolating box. The last
factor and its $v$ derivative vanish. Solving the last factor for
$\alpha_L$ yields its stated rational formula with $v=\tau$, and
\[
 \frac{d}{dt}
 \left(\frac{-49t^4+3367t^3-7130t^2+2072t+1484}{12D(t)}\right)
 =-\frac{P(t)}{12D(t)^2}.
\]
The double-root formula for $u$ gives $\lambda_1$, and the linear
stationarity equations give the cubic numerators of the masses.
Eliminating $t$ gives the degree-six polynomial for $\alpha_L$.
The checker
\path{lower-certificate/verify_elimination_independent.py}
reconstructs $N/(4S)$ from determinants of the active quadratic forms
and checks the entire displayed discriminant identity with exact
polynomial arithmetic.

\section{Exact verification and accompanying files}
\label{sec:reproducibility}
The computer-assisted claims are finite algebraic inequalities. Their
inputs are the matching comparisons and constructions proved in the
preceding sections. The verification programs reconstruct the relevant
quadratic forms and check the signs, identities, and parameter ranges
with integer and rational arithmetic. Numerical optimization is not
needed to run them. This use of exact certificates after numerical
exploration is related to the rational certification methods discussed
by Peyrl and Parrilo~\cite{PP}.

\subsection{Contents and commands}
The source archive contains \texttt{main.tex}, the included section
files, and an \path{anc/} directory containing all verification
programs and data. The bibliography is in \texttt{references.tex};
there is no external bibliography database or downloaded data set.
The root file \texttt{main.tex} compiles with PDFLaTeX. For a local
compilation, run it until the log no longer requests another pass:
\begin{verbatim}
pdflatex -interaction=nonstopmode -halt-on-error main.tex
pdflatex -interaction=nonstopmode -halt-on-error main.tex
pdflatex -interaction=nonstopmode -halt-on-error main.tex
\end{verbatim}
The source uses the standard packages \texttt{geometry},
\texttt{amsmath}, \texttt{amssymb}, \texttt{amsthm}, \texttt{mathtools},
\texttt{booktabs}, \texttt{microtype}, \texttt{xurl}, and \texttt{hyperref}.

For verification, use Python 3.9 or later with its standard library.
No additional Python packages, numerical solvers, network access, or
external research directories are required. From the root of the
extracted source archive, run
\begin{verbatim}
python3 anc/check_package.py
python3 anc/verify_all.py
\end{verbatim}
The first command checks the file inventory and SHA-256 hashes. The
second runs every mathematical certificate. Successful completion
has exit status zero and ends with
\begin{verbatim}
PASS: all exact certificates.
\end{verbatim}
Run Python normally: its \texttt{-O} option disables the assertions
used by the checkers and must not be used. The driver rejects such
an invocation. To run an individual checker, use the paths listed
below relative to \path{anc/}. The working directory does not
matter because paths to data are resolved relative to each script.

The programs print progress as each group of certificates passes.
They may take several minutes, particularly for the matching-flow
and stability calculations. Three deterministic summaries are
regenerated: \path{general-certificate/verified-general-table.json},
\path{general-certificate/path-budget-certificates.json}, and
\path{lower-certificate/neutral-pair-exact-results.json}. These are
included in the archive so that their contents can also be inspected
without running Python.

\subsection{What each computation verifies}
\begin{enumerate}
\item \path{verify_global.py} proves the algebraic part of the
four-label upper bound. It reconstructs the quadratic comparisons
from Sections~\ref{sec:neutral-core}--\ref{sec:certificates}, checks
the signs of their rational weights, verifies the matrix
factorizations, and checks that the parameter subregions cover the
entire required domain. The JSON files beside it contain the weights
and subdivisions. The helper modules in the same directory are
included in full.

\item \path{general-certificate/verify_general.py} checks the
explicit general-label upper bounds, the rational choices giving
the numerical table in the introduction, and the finite quadratic
formula in Theorem~\ref{thm:general-full-budget}. It also brackets
the optimizing weight for the fixed path-length choice. The
alternating-path counting arguments and the asymptotic expansion
are given in the text.

\item \path{lower-certificate/verify_algebraic.py} checks the
sextic polynomial, root isolation, mass normalization and positivity,
and the identities for the three matching flows in
Section~\ref{sec:lower-exact}. It then invokes
\path{lower-certificate/verify_flow_bound.py}, which enumerates the feasible
vertices of the reduced matching-flow polytope and checks all their
bilinear pairings. The latter step bounds every feasible flow, not
only the vertices. The separate script
\path{lower-certificate/verify_elimination_independent.py} checks the elimination
that produces the algebraic value.

\item \path{lower-certificate/verify_atom_stability.py},
\path{lower-certificate/check_neutral_pairs_exact.py}, and
\path{lower-certificate/verify_stationarity.py} check the finite profile and
matrix calculations used in Appendix~\ref{sec:lower-local-stability}.
The appendix states precisely which perturbations are covered.
\end{enumerate}

The general lower bound of Theorem~\ref{thm:general-lower} and its
weight-optimality statement have complete elementary proofs in
Section~\ref{sec:general-lower}; neither depends on a computation.

The verification programs check the finite algebra arising from the
proofs. The mathematical justification that each inequality applies
to actual matchings is provided in the preceding sections. Classical
matching theorems and the alternating-path bound of~\cite{CP} are
stated where used and cited to the literature. In particular,
computer verification is not being used to infer a universal
combinatorial assertion from a finite sample of graphs.

\appendix
\section{Local optimality under the addition of one or two blocks}
\label{sec:lower-local-stability}
We next ask whether the six-part construction can be improved by
adjoining parts of small positive mass. Throughout this section the
labels between its six existing parts remain fixed. The result is
local: neither a change to those labels nor a configuration far from
the specified mass vector is covered by the theorem.

\begin{theorem}\label{thm:lower-local-one-two}
There is a neighborhood of $(a^*,0,0)$ such that adjoining one or two
new blocks to the fixed matrix $L$, with arbitrary labels in
$\{1,2,3,4\}$, and choosing masses in that neighborhood cannot produce
a minimum critical density greater than $\alpha_L$. The six old masses
may vary simultaneously, and all masses sum to one. Zero masses for
one or both new blocks are allowed.
\end{theorem}

We use the notation $T=1-\alpha_L$ and $C_k,\lambda_k$ from
Section~\ref{sec:lower-exact}. To rule out a larger minimum critical
density, it suffices to exhibit a matching with noncritical density
at least $T$. A weighted average of the noncritical densities of
several feasible matchings is a lower bound for their maximum, so
the same conclusion follows from such an average being at least
$T$.

Write the three active flow maps from the table in the proof of
Theorem~\ref{thm:lower-exact} as $x=P_k a$, and put
$H_0=\sum_k\lambda_k C_k$. An interval $LDL^T$ calculation verifies
$H_0\succ0$. Together with $H_0a^*=T\mathbf1$, this gives
\begin{equation}\label{eq:lower-mixed-support}
 a^TH_0a\ge T\quad\text{whenever }\mathbf1^Ta=1.
\end{equation}
Indeed, writing $a=a^*+h$ with $\mathbf1^Th=0$ gives
$a^TH_0a=T+h^TH_0h$.
The flows defining this inequality remain feasible whenever their six
strictly positive basic coordinates remain positive; this holds in
an open neighborhood of $a^*$.

\subsection{One added block}
The \emph{label profile} of a new block $G$ is the tuple consisting
of its six labels to $A,B,C,D,E,F$ and its internal label $L_{GG}$.
For a block $G$ of mass $s$, an extension of flow $k$
chooses a partner $j\in\{A,B,C,D,E,F,G\}$. If $j\ne G$, match the
new mass to $j$ and apply the old flow map to $a-se_j$. If $j=G$,
match $G$ internally and apply the old map to $a$. These are feasible
for all sufficiently small $s$ and old masses near $a^*$. Let
$c_{k,j}$ be the derivative of their noncritical count with respect
to $s$, holding the old masses fixed at $a^*$. Since the old gradients
satisfy
\[
 \sum_k\lambda_k\nabla(a^TC_ka)|_{a=a^*}=2T\mathbf1,
\]
a selected set of partners gives a strictly positive first-order
increase in the weighted noncritical density, after accounting for
the mass removed from the six existing blocks, whenever
\begin{equation}\label{eq:lower-insertion-price}
 \sum_k\lambda_kc_{k,j_k}-2T>0.
\end{equation}
The subtraction of $2T$ accounts for the constraint that the total
mass remains one. The identity for the old gradients shows that
arbitrary simultaneous first-order variations of the six existing
masses have the same contribution.

It suffices to consider \emph{capped} profiles, meaning that
$L_{Gi}\le\max(L_{GG},L_{ii})$. Indeed lowering an uncapped contact
to that maximum weakly improves the construction: the affected
cross-matching type is dominated by its two internal types both
before and after the change, while the ambient edge label decreases.
There are exactly
\[
48+384+1296+4096=5824
\]
capped profiles. The checker supplies explicit partners for each.
For 5801 profiles, the left side of
\eqref{eq:lower-insertion-price} is strictly greater than $19/1000$.
The smallest certified lower endpoint exceeds $0.0190748046715198$.
For the remaining 23 profiles, the weighted first-order expression
vanishes; call these profiles \emph{neutral}. They fall into the
following classes. The first column specifies a part with which the
new mass will be combined in the quadratic identity below; profile
entries are ordered $A,B,C,D,E,F$.
\[
\begin{array}{c|c|c|c}
\text{old role}&(L_{GA},L_{GB},L_{GC},L_{GD},L_{GE},L_{GF})
 &L_{GG}&\text{number}\\\hline
A&(1,2,1,1,1,1)&1,2,3,4&4\\
B&(2,4,3,4,4,1)&4&1\\
C&(1,3,1,2,2,1)&1,2,3,4&4\\
D&(1,4,2,3,3,1)&3,4&2\\
E&(1,4,2,3,4,1)&4&1\\
F&(1,1,1,1,1,k)&\delta, 1\le k\le\delta\le4&10\\
D&(1,4,2,4,3,1)&4&1
\end{array}
\]
For each neutral profile there are explicit partners such that its
extended quadratic in strategy $k$ is exactly
\begin{equation}\label{eq:lower-neutral-merge}
 Q_k^{\rm ext}(a,s)=Q_k(a+se_{\rm role})+\kappa_k s^2,
 \qquad\kappa_k\ge0.
\end{equation}
These are identities of rational quadratic matrices. Thus every
neutral one-block extension is excluded exactly by
\eqref{eq:lower-mixed-support}, not merely to first order.
For a nonneutral profile, positive definiteness on the old mass
coordinates and its positive linear $s$ term imply
$\sum_k\lambda_kQ_k^{\rm ext}(a,s)\ge T$ in a sufficiently small
neighborhood. Cross terms are absorbed by the positive old quadratic
and the linear $s$ margin. This proves the one-block assertion.

\subsection{Two added blocks}
For two neutral profiles of masses $s,t$, extend the same three flows
by their designated partners independently. Their mixed quadratic is
\[
 Q_0(a+se_i+te_j)+\kappa s^2+\kappa't^2+2Kst,
 \qquad Q_0(x)=x^TH_0x,\quad\kappa,\kappa'\ge0.
\]
There are 979 unordered neutral-profile/contact-label cases after
capping the new mutual contact. Exact checks find 453 cases with
$K=0$, 469 with $K>0$, and 57 with $K<0$. The first two classes
are excluded by \eqref{eq:lower-mixed-support}. In every negative
case, at least one active flow admits a strictly positive
first-order increase in noncritical density: match equal portions of the two new blocks
to each other instead of their designated old partners. Its weighted
first-order gain is greater than $19/500$ per unit of this matched
mass, verified by rational intervals. At old masses near $a^*$,
this remains a positive margin. Taking a portion of size
$\min(s,t)$ gains a positive constant times $\min(s,t)$, while
$|2Kst|\le2|K|(s+t)\min(s,t)$ and all quadratic changes of the
response have the same smaller order. This excludes an improvement
for sufficiently small $s+t$.

If at least one new profile is nonneutral, its positive linear mass
term similarly absorbs all mixed terms involving it. A neutral
profile's remaining contribution is controlled by
\eqref{eq:lower-neutral-merge}. Since the profile lists are finite,
a single sufficiently small neighborhood works for all cases.
This completes the proof of Theorem~\ref{thm:lower-local-one-two}.

The exact checks for this section are
\path{verify_atom_stability.py} and
\path{check_neutral_pairs_exact.py}, with data in
\path{atom-certificate.json}, all in the
\texttt{lower-certificate} directory. They reconstruct the selected flow
extensions directly from $L$ and $P_k$, check all quadratic identities,
and use the exact algebraic root intervals for every strict sign.
The theorem allows new labels and simultaneous old-mass changes, but
keeps all old label cells fixed and is local in the added mass.
It does not exclude improvements from larger changes in the masses
or from changes to labels between the six existing parts.

\subsection{Fixed directions with more added blocks and uncovered vertices}
For any fixed finite number of added blocks, a related statement
holds along each direction in which their masses tend to zero at
positive relative rates. We also allow a small excess of vertices
over those covered by the required matching. The threshold for the
added mass may depend on the direction; thus this statement differs
from the neighborhood valid for all one- and two-block extensions
in Theorem~\ref{thm:lower-local-one-two}.

\begin{theorem}\label{thm:lower-directional-surplus}
Keep the old six-by-six label matrix fixed and add a fixed finite collection of
blocks with fixed labels. Measure masses per $2M$, where the required
matching has $M$ edges. Suppose the new masses are
$u\alpha_s+o(u)$, with every $\alpha_s>0$ and $\sum_s\alpha_s=1$,
and the old masses are $a^*+uh+o(u)$. Assume the total mass is at least
one and $\sum_i h_i\ge-1$. For each sufficiently small fixed positive
$u$, the minimum critical-edge count divided by $\binom{2M}{2}$ is
at most $\alpha_L+o_M(1)$ in the associated finite blow-ups.
\end{theorem}

\begin{proof}
First consider total mass one. Use the active flow maps, weights,
and $T=1-\alpha_L$ from Section~\ref{sec:lower-exact}. As in the
preceding section, an increase in noncritical density provides a
matching that prevents an improvement of the lower construction.
The check allowing profiles without the capping restriction enumerates
all $4^7=16384$ new-block profiles. Of these, 16354 have the strictly
positive insertion-price margin $>19/1000$. The remaining thirty
profiles each have a \emph{parent}, namely an existing part $i$
whose incident labels are no larger than the corresponding labels
of the new part, including its internal label. The two label profiles
agree on every matching type used by each of the three active flows.
These are finite comparisons of integer labels. The identities giving the
zero weighted first-order price are checked as linear forms in the
old masses.

If a profile with positive first-order noncritical gain has positive
relative mass, that gain dominates all quadratic errors.
Suppose therefore all profiles are neutral. If a pair of new blocks
with parents $i,j$ has mutual label $k<L_{ij}$, matching equal portions
to each other instead of their designated old partners produces a
strict first-order noncritical gain in at least one active strategy.
The exact checker examines all 81 such profile-pair/label cases and
proves an unweighted gain greater than $9/100$ in an active strategy.
The strategy weight is strictly positive, as are both relative block
masses. This again prevents an improvement for small $u$.

It remains to treat neutral profiles whose mutual labels are all at
least the corresponding parent labels. Aggregate their masses with
their parents, obtaining $s$ with $\sum_i s_i=1$. Let $\beta_i$ be
the fraction of aggregate class $i$ lying in added parts. For small
$u$, all $\beta_i<1/2$ and the old active flows $P_ks$ remain feasible.
Lift each such flow so each added part inherits its parent's matching-label
distribution, using only new--old and old--old matching edges. For a
cross flow $t_{ij}$, route $\beta_it_{ij}$ from new $i$ to old $j$,
$\beta_jt_{ij}$ from old $i$ to new $j$, and
$(1-\beta_i-\beta_j)t_{ij}$ between old endpoints. For an internal
endpoint flow $t_{ii}$, match $\beta_it_{ii}$ new endpoints to the
same mass of old endpoints, and match the remaining
$(1-2\beta_i)t_{ii}$ old endpoints internally. Divide every new quota
among added parts with the same parent in proportion to their masses.
All matching-edge labels
are the same as in the parent flow. Ambient labels can only increase,
so the lifted noncritical density is at least $Q_k(s)$. Thus
\[
 Q_{\max}\ge\sum_k\lambda_kQ_k(s)=s^TH_0s\ge T.
\]
This is exact, and resolves the remaining directions at every order.

Now allow total mass larger than one. The old $B$ column is an
entrywise maximum of each old row:
\[
 L_{iB}\ge L_{ij}\qquad\text{for every old }i,j.
\]
Leave the entire surplus, of mass $u(1+\sum_i h_i)+o(u)$, uncovered
inside old block $B$. This is possible for small $u$ because $a_B^*>0$.
The remaining covered set has total mass exactly one, and the preceding
perfect-matching insertion argument applies to it.

For a strict first-order case, the old--old matching endpoints have
no critical edges to the uncovered $B$ set by the displayed
maximum-column property. Only the $O(u)$ new endpoints and the
$O(u)$ old endpoints now matched to them can contribute outward
critical edges. The uncovered set also has mass $O(u)$; hence this
extra contribution is $O(u^2)$ and cannot cancel the strict linear
improvement in the covered-set count.

In the residual neutral case, the proportional lift has no outward
critical edges at all. Every lifted old endpoint has a parent birth
at most its label to $B$. A new part with parent $i$ inherits the
parent's birth distribution and has label to $B$ at least $L_{iB}$.
Thus the exact covered-set bound remains valid after reinstating the
uncovered vertices. The normalization is unchanged because all masses
were measured per $2M$.
\end{proof}

The certificate \path{lower-certificate/verify_stationarity.py} checks
the 16384 profiles, parent domination, active-edge agreement, and all
81 strict pair responses. Its stationary root lies in the same
rational box as the exact algebraic construction of
Theorem~\ref{thm:lower-exact}. This result is directional: it does not
assert one radius uniform over varying numbers of added blocks or
relative masses tending to zero. It also keeps all labels between
the six existing parts fixed and does not concern configurations a
fixed positive distance away.

\section*{Acknowledgment}
The author was supported by the NRDI grant KKP~138270.

\end{document}